\documentclass[10pt,a4paper,oneside]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[left=25mm,right=25mm,top=24mm,bottom=24mm,headheight=14pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,microtype}
\usepackage{aliascnt,array,booktabs,longtable,enumitem,caption}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,calc}
\usepackage[hidelinks,bookmarksnumbered=true,pdfauthor={},
  pdftitle={Resolution of Vizing's planar graph conjecture}]{hyperref}
\usepackage[capitalise,noabbrev]{cleveref}
\setlist{topsep=3pt,itemsep=2pt,parsep=0pt}
\newtheorem{theorem}{Theorem}[section]
\newcommand{\sharedtheorem}[2]{\newaliascnt{#1}{theorem}\newtheorem{#1}[#1]{#2}\aliascntresetthe{#1}}
\sharedtheorem{lemma}{Lemma}
\sharedtheorem{corollary}{Corollary}
\sharedtheorem{claim}{Claim}
\sharedtheorem{proposition}{Proposition}
\crefname{theorem}{Theorem}{Theorems}
\crefname{lemma}{Lemma}{Lemmas}
\crefname{corollary}{Corollary}{Corollaries}
\crefname{claim}{Claim}{Claims}
\crefname{proposition}{Proposition}{Propositions}

\crefname{equation}{}{}
\creflabelformat{equation}{#2(#1)#3}
\crefname{subsection}{Section}{Sections}
\crefname{subsubsection}{Section}{Sections}

\newcounter{config}
\renewcommand{\theconfig}{C\arabic{config}}
\newenvironment{config}[1]{\par\addvspace{4pt}\noindent\refstepcounter{config}\label{cfg:#1}%
  \hangindent=3.3em\hangafter=1\makebox[3.3em][l]{\textbf{(\theconfig)}}\setlist*{beginpenalty=10000}\ignorespaces}{\par\addvspace{4pt}}
\crefformat{config}{#2\textup{(#1)}#3}\Crefformat{config}{#2\textup{(#1)}#3}
\crefrangeformat{config}{#3\textup{(#1)}#4--#5\textup{(#2)}#6}\Crefrangeformat{config}{#3\textup{(#1)}#4--#5\textup{(#2)}#6}
\crefmultiformat{config}{#2\textup{(#1)}#3}{ and~#2\textup{(#1)}#3}{, #2\textup{(#1)}#3}{, and~#2\textup{(#1)}#3}
\Crefmultiformat{config}{#2\textup{(#1)}#3}{ and~#2\textup{(#1)}#3}{, #2\textup{(#1)}#3}{, and~#2\textup{(#1)}#3}
\newcommand{\cfgp}[2]{\hyperref[cfg:#1]{\textup{(\ref*{cfg:#1}#2)}}}

\newcounter{payrule}
\renewcommand{\thepayrule}{R\arabic{payrule}}
\newenvironment{payrule}[2]{\par\addvspace{6pt}\noindent\refstepcounter{payrule}\label{rule:#1}%
  \textbf{(\thepayrule) #2.}\enspace\setlist*{beginpenalty=10000}\ignorespaces}{\par\addvspace{4pt}}
\crefformat{payrule}{#2\textup{(#1)}#3}\Crefformat{payrule}{#2\textup{(#1)}#3}
\crefrangeformat{payrule}{#3\textup{(#1)}#4--#5\textup{(#2)}#6}
\crefmultiformat{payrule}{#2\textup{(#1)}#3}{ and~#2\textup{(#1)}#3}{, #2\textup{(#1)}#3}{, and~#2\textup{(#1)}#3}
\Crefmultiformat{payrule}{#2\textup{(#1)}#3}{ and~#2\textup{(#1)}#3}{, #2\textup{(#1)}#3}{, and~#2\textup{(#1)}#3}
\newcommand{\rulep}[2]{\hyperref[rule:#1]{\textup{(\ref*{rule:#1}#2)}}}

\DeclareMathOperator{\df}{df}
\DeclareMathOperator{\odd}{odd}
\DeclareMathOperator{\dist}{dist}
\newcommand{\Gred}{\mathring{G}}
\newcommand{\dred}{\mathring{d}}
\DeclareMathOperator{\ch}{ch}

\newcommand{\test}[1]{\texttt{#1}}

\definecolor{inkedge}{HTML}{273C47}
\definecolor{pool}{HTML}{12676A}
\tikzset{
 graph/.style={x=1cm,y=1cm,line cap=round,line join=round,draw=inkedge,line width=.65pt,font=\small,
    every node/.style={draw=none,inner sep=2pt,text=inkedge}},
 dot/.style={circle,draw=inkedge,fill=inkedge,inner sep=0pt,minimum size=4pt},
 open/.style={circle,draw=pool,fill=white,line width=1pt,inner sep=0pt,minimum size=5.6pt},
 new/.style={draw=pool,dash pattern=on 3pt off 2pt,line width=1pt},
 pay/.style={draw=pool,line width=1pt,-{Stealth[length=5pt,width=4.2pt]}}}

\usetikzlibrary{patterns.meta}
\tikzset{
 face/.style={pattern={Lines[angle=45,distance=2.4pt,line width=.25pt]},pattern color=inkedge!45},
 inside/.style={fill=white,inner sep=.2pt},
 facelabel/.style={font=\scriptsize,inside}}
 
\newcommand{\ptv}[3]{\node[dot] at (#1) {};\node[#2,outer sep=2.2pt] at (#1) {$#3$};}
\newcommand{\ptx}[3]{\node[open] at (#1) {};\node[#2,outer sep=3pt] at (#1) {$#3$};}

\title{A proof of Vizing's planar graph conjecture}
\author{
Ilkyoo Choi\thanks{Department of Mathematics, Hankuk University of Foreign Studies, Yongin-si, Gyeonggi-do, Republic of Korea.
 E-mail: \texttt {ilkyoo@hufs.ac.kr},
  Discrete Mathematics Group, Institute for Basic Science (IBS), Daejeon, Republic of Korea, and Center for AI and
Natural Sciences, Korea Institute for Advanced Study (KIAS), Seoul, Republic of Korea.
Supported by the Hankuk University of Foreign Studies Research Fund, the National Research Foundation of Korea
(NRF) grant funded by the Korea government (MSIT) (RS-2025-23324220), Institute for Basic Science (IBS-R029-C1), and the Korea Institute for Advanced Study (KIAS) grant funded by the Korea government.
}
\and
Kamil Sieniawski\thanks{Independent researcher, Pozna\'n, Poland.  E-mail: \texttt{research@sieniawski.dev}}
}
\date{December 30, 2026}

\begin{document}
\maketitle
\begin{abstract}
Vizing proved that every graph $G$ has a proper edge-coloring with $\Delta(G)+1$ colors, where $\Delta(G)$ denotes the maximum degree of $G$.
In 1965, Vizing conjectured that every planar graph $G$ has a proper edge-coloring with $\Delta(G)$ colors, provided that $\Delta(G)\geq6$; 
the bound on $\Delta(G)$ is best possible. 
Results by Vizing, Gr\"unewald, Sanders and Zhao, and Zhang confirmed the conjecture for every planar graph $G$ with $\Delta(G)\geq 7$, so the only open case was when $\Delta(G)=6$. 
In this paper, we prove the last open case, resolving Vizing's planar graph conjecture. 
As a corollary, we settle the  $\Delta(G)\geq 6$ case for the following conjecture by Gr\"otzsch and Seymour: every  planar graph $G$ satisfies $\chi'(G)=\Delta(G)$, unless $G$ contains an overfull subgraph $H$ with $\Delta(H)=\Delta(G)$. 

Our proof uses the discharging method.
% The main new tool is the upper bound $4$ for the sum of $6-d(v)$ over any connected set, however large, of vertices that lie only on faces of length 3 in a minimal counterexample. 
The reducibility of many configurations is proved using Kempe chains and extensive computer-assisted case analysis.
Our entire proof for $\Delta(G)=6$ has been formalized in Lean 4.
% This bound and the reducibility of further configurations are proved by local replacements and interchanges on Kempe chains, with an extensive case analysis by computer.
\end{abstract}
\section{Introduction}\label{sec:intro}

Graphs in this paper are finite and simple. 
Multigraphs are finite and may have parallel edges, but no loops. 
Given a (multi)graph $G$, let $V(G), E(G), \Delta(G)$ denote its vertex set, edge set, maximum degree, respectively.
If $G$ is a plane graph, then let $F(G)$ denote the set of faces of $G$. 
A \emph{proper $k$-edge-coloring} of a (multi)graph $G$ is a function $\varphi:E(G)\to\{1, \ldots, k\}$ that assigns distinct colors to edges that share an end. 
Given a graph $G$, the \emph{chromatic index} $\chi'(G)$ of $G$ is the minimum $k$ for which $G$ has a proper $k$-edge-coloring. 
All edges incident with a single vertex must receive distinct colors, so  $\chi'(G)\geq \Delta(G)$.
A classic result by Vizing~\cite{V64} states that  $\chi'(G)\leq \Delta(G)+1$ for every graph $G$. 
Thus, $\chi'(G)\in\{\Delta(G), \Delta(G)+1\}$. 
Nonetheless, determining which of the two values is attained is a difficult problem: Holyer~\cite{Ho} showed that it is NP-complete even for cubic graphs.

For planar graphs this problem is closely related to the Four Color Theorem~\cite{AH,AHK,RSST}. Already in 1880, Tait~\cite{Ta} observed that the Four Color Theorem is equivalent to the statement that every bridgeless cubic planar graph has a proper $3$-edge-coloring. 
Seymour~\cite{Se} conjectured a generalization: a $d$-regular planar multigraph has a proper $d$-edge-coloring  if every vertex set of odd size is joined to its complement by at least $d$ edges. 
For $d=3$ this is the Four Color Theorem.
The cases $d\in\{4, \ldots, 8\}$ were proved in~\cite{Gu,DKK,CEKS,CES}.
Recently, proofs for all $d$ were announced~\cite{JMS,Na}.

% For simple planar graphs Vizing discovered that no such condition is needed if the maximum degree is large. 
In 1965, Vizing~\cite{V65,V68} asked whether every planar graph $G$ with  $\Delta(G)\ge6$  satisfies $\chi'(G)=\Delta(G)$; this is known as Vizing's planar graph conjecture. 
The threshold on the maximum degree would be best possible: subdividing one edge of $K_4$, the octahedron, or the icosahedron yields a planar graph $G$ with $\Delta(G)=3$, $4$, or $5$, respectively, where $\chi'(G)=\Delta(G)+1$. 
% For example, the subdivided icosahedron has $13$ vertices and $31$ edges, so every color class has at most six edges, and five colors do not suffice.

Vizing~\cite{V65} proved his conjecture for every planar graph $G$ with $\Delta(G)\ge8$.
The case $\Delta(G)=7$ was settled more than thirty years later, independently by Gr\"unewald~\cite{Gr}, by Zhang~\cite{Z}, and by Sanders and Zhao~\cite{SZ}. The last case, $\Delta(G)=6$, remained  open for about sixty years, and  became a  well-known open problem on edge-coloring. Vizing's planar graph conjecture is Problem~12.7 in the book of Jensen and Toft~\cite{JT}, Problem~5.8 in Borodin's survey~\cite{Bo}, and Conjecture~5.1 in the survey  by Cranston and West~\cite{CW}.
The case $\Delta(G)=6$ also appears in dual form in the survey of Czap and Jendrol'~\cite[Conjecture~5]{CJ}. 

There are several partial results for $\Delta(G)=6$. The conjecture holds for planar graphs without cycles of length $k$, for some fixed $k\in\{3,\dots,8\}$~\cite{Zhou,BW,HW,Zh}, and for planar graphs in which cycles of certain lengths have no chords~\cite{BW,WC}. 
It also holds if every cycle of length $3$ has a vertex that lies on no other cycle of length $3$~\cite{LS}, or if every vertex lies on at most three cycles of length $3$~\cite{WX,JKS2}. 
It was also known that the faces of a smallest counterexample have average length at most $\frac{10}3$~\cite{JKS}. 

In this paper, we settle the case $\Delta(G)=6$.

\begin{theorem}\label{thm:main}
Every planar graph $G$ with $\Delta(G)\ge6$ satisfies $\chi'(G)=\Delta(G)$.
\end{theorem}

This completes the proof of Vizing's planar graph conjecture.
By duality, \cref{thm:main} also settles Conjecture~5 in the survey of Czap and Jendro\v{l}~\cite{CJ}:
the edges of every $3$-edge-connected plane graph whose longest faces have length $6$ can be colored with six colors such that no color occurs twice on the boundary of a face.
% By duality, the edges of every $3$-edge-connected plane graph whose longest faces have length $6$ can be colored with six colors so that no color appears twice on the boundary of a face.
% Indeed, the dual graph is simple, since a loop or two parallel edges in it would correspond to an edge cut with at most two edges.

For $\Delta(G)\geq 6$, \cref{thm:main} is equivalent to the restriction of a conjecture by Gr\"otzsch and Seymour (see~\cite[Problem~12.16]{JT}).
Their conjecture asserts that every planar graph $G$ satisfies
$\chi'(G)=\Delta(G)$, unless $G$ contains an overfull subgraph $H$
with $\Delta(H)=\Delta(G)$; a graph $H$ is \emph{overfull} if 
$|E(H)|>\Delta(H)\lfloor \frac{|V(H)|}2\rfloor$.
An overfull graph $H$ must have odd order, since
$|E(H)|\leq\Delta(H)\frac{|V(H)|}2$.
If $\Delta(G)\geq 6$, then $G$ has no  overfull subgraph $H$ with $\Delta(H)=\Delta(G)$, since
$|E(H)|\leq 3|V(H)|-6
  <6\lfloor \frac{|V(H)|}2\rfloor  \leq\Delta(H)\lfloor \frac{|V(H)|}{2}\rfloor
$
for odd $|V(H)|\geq 3$.
Thus, \cref{thm:main} confirms the conjecture for $\Delta(G)\geq 6$.
To the best of our knowledge, the conjecture remains open
for each $\Delta(G)\in\{3,4,5\}$.

% The results on regular multigraphs quoted above do not yield \cref{thm:main} directly, since a planar graph with maximum degree $6$ need not be contained in a $6$-regular planar multigraph. For example, add a vertex in each face of the dodecahedron and join it to the five vertices of this face. This yields a triangulation in which the new vertices have degree $5$ and the others degree $6$. If a $6$-regular planar multigraph contained it, then the sixth edge at a new vertex $u$ would lead to a vertex inside a face $uab$ of the triangulation, since $a$ and $b$ already have degree $6$. For the same reason no other edge would leave the set of the vertices inside this face. So this edge would be a bridge, but a multigraph in which all degrees are even has no bridge.

The case $\Delta(G)=6$ of Vizing's conjecture is harder than the others for the following reason. The average degree of a planar graph is less than $6$, so there are always vertices of degree at most $5$. If $\Delta(G)\ge7$, then there are also vertices of degree greater than $6$, and in the discharging method they help to pay for the vertices of small degree. If $\Delta(G)=6$, then only the faces of length at least $4$ can help. These faces may be far away, since a part of the graph in which all faces have length $3$ can be arbitrarily large, and such a part has almost nothing to spare. So we have to bound the number of vertices of small degree in such a part independently of its size.

\paragraph{About the proof.} Our proof uses the discharging method: we show that ten families of configurations do not appear in a minimum counterexample $G$ of maximum degree $6$, and then we obtain a contradiction by discharging. 
Some aspects of the proof are worth a remark.

First, some of our reducible configurations can be arbitrarily large. 
Let $d(v)$ be the degree of a vertex $v$. By Euler's formula, $\sum_{v\in V(G)}(6-d(v))\geq12$.
The key idea is to prove that  every connected set $U$ of vertices that lie only on faces of length $3$ satisfies $\sum_{v\in U}(6-d(v))\leq 4$, no matter how large $U$ is. 
To exclude a set with a larger sum, we remove all edges at its vertices, color the rest in a suitable way, and put the edges back one vertex after another, so that each step is a finite problem. 
We use Kempe chains, as in the proofs of the Four Color Theorem, and computer programs to check all cases, whose number is large, but finite. 
All computations were verified by two sets of programs that share no code.

Second, we use discharging only in a certain region of the graph, which is bounded by a cycle of length $3$. 
We obtain a contradiction to the existence of $G$ by using the value of the constant in Euler's formula.
The sum of the initial charges is $-40$, but the bounding cycle, the outer face, and the faces of length at least $4$ together have final charge at least $-39$; everything else together has charge at least $0$.

Third, the discharging rules are local, but the counting is not. Each rule moves charge only over a short distance. In the end, however, we do not  show that each individual vertex or face has nonnegative charge. 
Instead, we count the charges of certain connected sets of vertices and faces together, and these sets can be arbitrarily large. 
% The bound $4$ limits how much charge such a set requires.

Since we use computer programs to confirm reducible configurations, we decided to formalize the proof in Lean~4 to ensure there are no mistakes.  
We formalized not only the reducible configurations, but also our entire proof. 
The formal proof does not use our programs. 
It follows an earlier version of this paper, which we continued to revise and simplify after the formalization\footnote{\url{https://github.com/formal-proofs/vizing-planar-edge-coloring-maximum-degree-six
}} was complete.
% Add here where the Lean files are available.

\paragraph{Organization of the paper.} \Cref{sec:preliminaries} contains basic groundwork such as notation and definitions, the choice of the minimum counterexample $G$, Vizing's Adjacency Lemma, and a more detailed outline of the proof. 
In \cref{sec:reducible} we prove the bound above and show that ten (families of) configurations do not occur in $G$. 
In \cref{sec:discharging} we complete the proof by discharging. \Cref{app:programs} describes the computer programs, which are supplementary files of this paper.

\section{Preliminaries}\label{sec:preliminaries}

For brevity, a \emph{coloring} refers to a proper $6$-edge-coloring with colors from a fixed set $\mathcal C$; we usually use greek letters such as $\alpha, \beta, \gamma, \delta, \varepsilon$ for the colors.  
A color $\alpha$ is \emph{missing} at a vertex $v$ if no edge incident with $v$ has color $\alpha$. 

Let $v$ be a vertex and let $U$ be a set of vertices. 
The neighborhood and degree of $v$ are denoted by $N(v)$ and $d(v)$, respectively. 
The set of the vertices outside $U$ that have a neighbor in $U$ is denoted by $N(U)$, and let $N[U]=U\cup N(U)$. 
A \emph{$k$-vertex}, a \emph{$k^+$-vertex}, a \emph{$k^-$-vertex} is a vertex of degree $k$, at least $k$, at most $k$, respectively.
A \emph{$k$-neighbor} is a neighbor with degree $k$; \emph{$k^-$-neighbor} and \emph{$k^+$-neighbor} are defined similarly. 
An \emph{$\ell$-face} and an \emph{$\ell$-cycle} is a face and cycle, respectively, of length $\ell$; an \emph{$\ell^-$-face}, an \emph{$\ell^+$-face}, an \emph{$\ell^-$-cycle}, an \emph{$\ell^+$-cycle} are defined similarly. 
For a face $f$, let $|f|$ denote its length. 
For vertices $x$ and $y$ of $G$, let $\dist(x,y)$ be their distance in $G$. For nonempty sets $X$ and $Y$ of vertices, let $\dist(X,Y)$ be the minimum of $\dist(x,y)$ over all $x\in X$ and $y\in Y$, and let $\dist(x,Y)=\dist(\{x\},Y)$.
The \emph{deficiency} of a vertex $v$ is $\df(v)=6-d(v)$, and for a set $U$ of vertices the \emph{deficiency} of $U$ is $\df(U)=\sum_{u\in U}\df(u)$.
For a graph $H$, let $\df(H)=\df(V(H))$.

The following notions are used for a 2-connected plane graph. 
Note that in a 2-connected plane graph, every face is bounded by a cycle. 
The \emph{rotation} at $v$ is a cyclic sequence representing the order of the neighbors of $v$ in which they occur around $v$;  
 $v=(x_1,\dots,x_k)$ means that $x_1,\dots,x_k$ are the neighbors of $v$ in the order they occur around $v$, and we do not fix the orientation, so $v=(x_k,\dots,x_1)$ means the same. 
 The \emph{face at $v$ between $x_i$ and $x_{i+1}$} is the face that contains the consecutive edges $vx_i$ and $vx_{i+1}$. If $uvw$ is a 3-face, then the other face at the edge $uv$ is called the face \emph{across $uv$} from $uvw$ or from $w$, where we need not mention the 3-face if it is clear. 
 A 3-cycle is \emph{separating} if there are vertices on both the interior and exterior of the $3$-cycle. 
 Since the graph is simple, a 3-cycle bounds a face if and only if it is not separating. A vertex is \emph{facial} if it lies on no separating 3-cycle. Thus two neighbors of a facial $3^+$-vertex $v$ are adjacent if and only if they are consecutive in the rotation at $v$ and the face between them is a 3-face.

A 3-vertex is a \emph{center} if it lies only on 3-faces. A center is facial, and its three neighbors form a 3-cycle, which is the \emph{rim} of the center. 
% The center is the only vertex on one side of the rim, so the rim is separating if the graph has more than four vertices. 
The vertices and edges of the rim are \emph{rim vertices} and \emph{rim edges}, respectively. 

\subsection{The minimum counterexample \texorpdfstring{$G$}{G}}\label{sec:minimality}

We prove \cref{thm:main} for planar graphs of maximum degree 6. 
Suppose to the contrary that there are planar graphs of maximum degree at most 6 without a coloring. 
Among them choose one  graph $G$ that, in this order of priority, minimizes the number of vertices, minimizes the number of  edges, maximizes the number of  2-vertices, and maximizes the number of 3-vertices. 
We fix $G$ for the rest of the paper. 
% Every planar graph of maximum degree at most 6 that precedes $G$ in this order has a coloring. 

We remark that $G$ is 2-connected. 
Otherwise $G$ is the union of two proper subgraphs $G_1, G_2$ that have at most one vertex $v$ in common. 
By the minimality of $G$, both $G_1, G_2$ have a coloring, and we can permute the colors in one of $G_1, G_2$ such that no color occurs at $v$ in both. 
This gives a coloring of $G$, a contradiction.

Note that the maximum degree of $G$ is exactly 6, because graphs of maximum degree at most 5 have a coloring.
So $G$ is \emph{$6$-critical}, that is, it has maximum degree $6$ and chromatic index $7$, and all  proper subgraphs have a coloring. 
We recall Vizing's Adjacency Lemma~\cite{V65} and its consequences, rewritten in the form we use it. 

\begin{lemma}[Vizing's Adjacency Lemma~\cite{V65}]\label{lem:adjacency}
Let $xy$ be an edge of a $6$-critical graph, and let $k$ be the number of $5^-$-neighbors of $x$ different from $y$. Then $\df(x)+\df(y)+k\le4$. In particular, the following statements hold in $G$.
\begin{enumerate}[label=\textup{(\alph*)}]
\item All vertices are $2^+$-vertices, and $d(x)+d(y)\ge8$ for every edge $xy$.
\item If $x$ is a $2$-vertex, then every vertex $y\ne x$ with $\dist(x,y)\le2$ is a $6$-vertex.
\end{enumerate}
\end{lemma}

\cref{lem:adjacency} says that $x$ has at least $d(x)-1-k\geq 7-d(y)$ $6$-neighbors different from $y$. 
% This is the same, since $x$ has exactly $d(x)-1-k$ such neighbors. 
As $G$ is connected, every vertex lies on an edge, and (a) follows. In (b) we have $\df(x)=4$. So the inequality yields $\df(y)=0$ for every neighbor $y$ of $x$, and with $x$ and $y$ interchanged it shows that all other neighbors of $y$ have degree $6$.

\paragraph{The embedding.} 
We fix a plane embedding of $G$ in which every $3$-cycle with a $2$-vertex becomes a face. 
Namely, if the neighbors $a$ and $b$ of a 2-vertex $x$ are adjacent, then  move $x$ and draw it next to the edge $ab$, so that $xab$ is a face. 
We can do this for all such 2-vertices at the same time, since different 2-vertices have no common neighbors by \cref{lem:adjacency}(b). 
Since $G$ is 2-connected, all faces are bounded by cycles. 
Only in \cref{sec:discharging} does it matter which face is the outer one, and we choose this face there.

\subsection{Restorable sets and linked sets}\label{sec:defrestorable}

Suppose that we remove all edges incident with a set $U$ of vertices, color the rest, and want to put these edges back. The following notions describe when this is possible.

To \emph{cut} an edge $xy$ means to replace it by two pendant edges, one at $x$ and one at $y$, which we call the \emph{halves} of $xy$. 
If $xy$ has a color $\alpha$, then both halves receive $\alpha$. 
Conversely, if two pendant edges at distinct vertices $x$ and $y$ have the same color $\alpha$, then we can \emph{glue} them, that is, remove the two pendant edges and add an edge $xy$ of  color $\alpha$. 
For a set $T$ of edges of a colored multigraph, let $\odd(T)$ be the set of colors that occur on an odd number of edges in $T$.

Let $U$ be a set of vertices of $G$. 
The \emph{graph cut at $U$}, denoted by $G^\times(U)$, is the multigraph obtained from $G$ by adding $\df(v)$ pendant edges at each vertex $v$ and by cutting all edges of $G$ with at least one end in $U$, see \cref{fig:link}(a). The added pendant edges are called \emph{free}. The other pendant edges are the halves of the edges with an end in $U$, and their set is denoted by $\partial U$. So there are $d(u)$ halves in $\partial U$ at each $u\in U$ and $|N(v)\cap U|$ at each vertex $v\notin U$ of $G$.

In $G^\times(U)$ every vertex of $G$ has degree 6, and all others are $1$-vertices. So a coloring of $G$ yields a coloring of $G^\times(U)$ in which the free edges at each vertex of $G$ have the colors that are missing there.

\paragraph{Restorable sets.} Let $U$ be a set of $3^+$-vertices. Apart from the free edges, $G^\times(U)$ arises from $G$ by cutting the edges at $U$. So if a coloring of $G^\times(U)$ gives the two halves of every edge at $U$ the same color, then we can glue them and obtain a coloring of $G$. In this case every color occurs an even number of times in $\partial U$. We call a coloring of $G^\times(U)$ \emph{admissible} if it has this weaker property, that is, if $\odd(\partial U)=\emptyset$.

We call $U$ \emph{restorable} if the following holds: if $G^\times(U)$ has an admissible coloring, then $G$ has a coloring. 
In other words, whenever every color occurs an even number of times in $\partial U$, we can put back the edges at $U$, but we may first have to recolor $G^\times(U)$ so
that the two halves of each edge have the same color.
Since $G$ has no coloring, $U$ is restorable if and only if $G^\times(U)$ has no admissible coloring. 
% This is how we shall use the definition.

For example, every single $3^+$-vertex $u$ is restorable. Indeed, in an admissible coloring of $G^\times(\{u\})$ the $d(u)$ halves at $u$ have different colors. So each of these colors occurs on exactly one of the other $d(u)$ halves in $\partial\{u\}$, and we can permute the colors at $u$ such that the two halves of each edge have the same color. For a larger set $U$ it is not enough to permute the colors at its vertices, and we may first have to change the coloring outside $U$ by interchanging two colors on Kempe chains.

\paragraph{Linked sets.} 
% Most restorable sets in this paper arise from a single vertex by appending one vertex after the other. We shall see that this is possible along certain edges near which all faces are $4^-$-faces. 
Let $uv$ be an edge of $G$ that lies on two 3-faces $uva$ and $uvb$. We call $uv$ a \emph{link} if $a$ and $b$ are $3^+$-vertices, the four faces across $ua$, $ub$, $va$, and $vb$ from these 3-faces are $4^-$-faces, and, with at most one exception, each 4-face among them contains a 2-vertex that is adjacent to neither $u$ nor $v$. 
See \cref{fig:link}(b).
The two faces at $uv$ and the four other faces are called the \emph{faces of the link}.
% 
% Different faces of $G$ have different boundaries, 
Since $G$ is a simple graph that is not a cycle, no 2-vertex lies on two 3-faces and $a\ne b$.
Moreover, each of the four faces contains only one of $u$ and $v$. 
% Indeed, the edge $uv$ does not lie on it, and if it contained both $u$ and $v$, then $a$ or $b$ would be a 2-vertex.

A \emph{linked set} is a nonempty set $U$ of $3^+$-vertices such that the graph formed by $U$ and the links with both ends in $U$ is connected, see \cref{fig:link}(c). In particular, every single $3^+$-vertex is linked, and so is every connected set of vertices that lie only on 3-faces, since every edge between two such vertices is a link.
% (In \cref{thm:lists} we prove that all linked sets are restorable.)

\begin{figure}[ht]
\centering
\newcommand{\panelname}[1]{\node[anchor=base] at (0,-2.18) {(#1)};}
\newcommand{\cutpoints}{%
 \fill[pool!16,rounded corners=5pt] (-.24,-.24) rectangle (1.44,1.29);\node at (.38,.36) {$U$};
 \coordinate (A) at (0,0);\coordinate (B) at (1.2,0);\coordinate (C) at (1.2,1.05);
 \coordinate (D) at (0,1.05);\coordinate (E) at (0,2.1);\coordinate (F) at (1.2,2.1);}
\newcommand{\cutdots}{\foreach \p in {A,B,C,D,E,F} \node[dot] at (\p) {};}
\begin{tikzpicture}[graph,half/.style={line cap=butt,dash pattern=on 2.6pt off 1.5pt},free/.style={draw=pool,line cap=round,line width=1.7pt,dash pattern=on 0pt off 2.9pt},
 rest/.style={line cap=butt,dash pattern=on 1.6pt off 2pt}]
% (a) a part of G
\begin{scope}[yshift=-.85cm]
\cutpoints
\draw (A)--(B) (B)--(C) (C)--(D) (D)--(A) (B)--(D) (D)--(E) (D)--(F) (C)--(F) (E)--(F);
\draw (A)--+(198:.42) (A)--+(252:.42) (B)--+(22:.42) (B)--+(315:.42) (B)--+(248:.42)
 (C)--+(45:.42) (C)--+(0:.42) (C)--+(315:.42) (D)--+(180:.42)
 (E)--+(54:.42) (E)--+(108:.42) (E)--+(216:.42) (F)--+(112:.42) (F)--+(45:.42) (F)--+(338:.42);
\cutdots
\node[anchor=base] at (.6,-.85) {$G$};
\end{scope}
% (a) the same part of the graph cut at U
\begin{scope}[xshift=2.75cm,yshift=-.85cm]
\cutpoints
\foreach \p/\q in {A/B,B/C,C/D,D/A,B/D,D/E,D/F,C/F} \draw[half] (\p)--($(\p)!.36!(\q)$) (\q)--($(\q)!.36!(\p)$);
\draw (E)--(F);
\draw[half] (A)--+(198:.42) (A)--+(252:.42) (B)--+(22:.42) (B)--+(315:.42) (B)--+(248:.42)
 (C)--+(45:.42) (C)--+(0:.42) (C)--+(315:.42) (D)--+(180:.42);
\draw (E)--+(54:.42) (E)--+(108:.42) (E)--+(216:.42) (F)--+(112:.42) (F)--+(45:.42) (F)--+(338:.42);
\draw[free] (A)--+(144:15.2pt) (A)--+(306:15.2pt) (E)--+(162:15.2pt);
\cutdots
\node[anchor=base] at (.6,-.85) {$G^{\times}(U)$};
\end{scope}
\begin{scope}[xshift=1.975cm]\panelname{a}\end{scope}
% (b) a link
\begin{scope}[xshift=7.4cm]
\begin{scope}[scale=.72]
\coordinate (u) at (-1.1,0);\coordinate (v) at (1.1,0);\coordinate (a) at (0,1.3);\coordinate (b) at (0,-1.3);
\path[face] (u) to[bend left=80,looseness=2.6] (a) to[bend left=80,looseness=2.6] (v) to[bend left=80,looseness=2.6] (b) to[bend left=80,looseness=2.6] cycle;
\draw (u)--(a)--(v)--(b)--cycle;
\draw[rest] (u) to[bend left=80,looseness=2.6] (a) to[bend left=80,looseness=2.6] (v) to[bend left=80,looseness=2.6] (b) to[bend left=80,looseness=2.6] (u);
\draw[line width=1.6pt] (u)--(v);
\foreach \i/\j in {1/1,1/-1,-1/1,-1/-1} \node[facelabel] at (1.09*\i,1.14*\j) {$4^-$};
\end{scope}
\ptv{u}{left}{u}\ptv{v}{right}{v}\ptv{a}{above}{a}\ptv{b}{below}{b}
\panelname{b}
\end{scope}
% (c) a linked set
\begin{scope}[xshift=12.45cm]
\begin{scope}[scale=.9]
\coordinate (w) at (0,0);\coordinate (s) at (-.87,.5);\coordinate (t) at (-.87,-.5);
\coordinate (n) at (.87,.5);\coordinate (m) at (.87,-.5);
\coordinate (l) at (0,1);\coordinate (k) at (0,-1);\coordinate (o) at (1.73,0);
\coordinate (n1) at (1.73,1);\coordinate (n2) at (.87,1.5);\coordinate (m1) at (1.73,-1);\coordinate (m2) at (.87,-1.5);
\coordinate (j) at (-.87,-1.5);\coordinate (h) at (-.38,1.52);\coordinate (g) at (-1.2,1.28);
\coordinate (r) at (-1.98,.5);\coordinate (q) at (-1.98,-.5);
\draw[draw=pool!16,fill=pool!16,line width=12pt] (w)--(n)--(m)--cycle;
\draw[draw=pool!16,line width=12pt,line cap=round,line join=round] (s)--(w)--(t);
\path[face] (l)--(n2)--(n1)--(o)--(m1)--(m2)--(k)--(j)--(t)--(q)--(r)--(s)--(g)--(h)--cycle;
\draw (s)--(t) (w)--(l) (w)--(k) (s)--(l) (l)--(n) (t)--(k) (k)--(m) (n)--(o) (o)--(m)
 (l)--(n2) (n2)--(n) (n)--(n1) (n2)--(n1) (n1)--(o) (o)--(m1) (m1)--(m) (m)--(m2) (m2)--(m1) (m2)--(k)
 (t)--(j) (j)--(k) (l)--(h) (h)--(g) (g)--(s) (s)--(r) (r)--(q) (q)--(t);
\draw[line width=1.6pt] (w)--(s) (w)--(t) (w)--(n) (w)--(m) (n)--(m);
\draw (s)--+(147:.42) (t)--+(225:.42) (k)--+(270:.32) (l)--+(78:.32)
 (g)--+(72:.32) (g)--+(127:.32) (g)--+(182:.32) (g)--+(237:.32)
 (r)--+(54:.32) (r)--+(108:.32) (r)--+(162:.32) (r)--+(216:.32)
 (q)--+(306:.32) (q)--+(252:.32) (q)--+(198:.32) (q)--+(144:.32)
 (j)--+(150:.32) (j)--+(210:.32) (j)--+(270:.32) (j)--+(330:.32)
 (m2)--+(210:.32) (m2)--+(270:.32) (m2)--+(330:.32) (m1)--+(270:.32) (m1)--+(330:.32) (m1)--+(30:.32)
 (o)--+(30:.32) (o)--+(330:.32)
 (n1)--+(330:.32) (n1)--+(30:.32) (n1)--+(90:.32) (n2)--+(30:.32) (n2)--+(90:.32) (n2)--+(150:.32);
\end{scope}
\node[fill=pool!16,inner sep=.6pt] at (.55,0) {$U$};
\foreach \p in {w,n,m,l,k,o,n1,n2,m1,m2,j,g,r,q} \node[dot] at (\p) {};
\ptv{s}{below left,xshift=-1pt,yshift=-1pt,inside}{s}\ptv{t}{above left,xshift=-1pt,yshift=1pt,inside}{t}\ptv{h}{above}{h}
\panelname{c}
\end{scope}
\end{tikzpicture}
\caption{
(a) Edges of $G$ are drawn solid. 
The halves in $\partial U$ are dashed, and the free edges are dotted. 
% The $1$-vertices of degree 1 are not drawn. 
(b) A link $uv$.
(c) A linked set $U$ of five vertices. The links with both ends in $U$ are thick. The edge $st$ is not a link, since it lies on a 4-face. Note that $h$ is a $2$-vertex.}\label{fig:link}
\end{figure}

\subsection{Outline of the proof}\label{sec:outline}

In \cref{sec:reducible} we show that ten (families of) configurations do not occur in $G$. 
In \cref{sec:discharging} we show by discharging that one of these ten configurations must appear in $G$, a contradiction.

\paragraph{Reducible configurations.}
To exclude a configuration, we remove some vertices or edges from $G$, and sometimes we add new edges. 
By the choice of $G$ the resulting graph has a coloring, and we modify it by interchanging two colors on Kempe chains until we obtain a coloring of $G$, a contradiction. Only the colors at a few vertices matter for this, so it is a finite problem to decide whether suitable interchanges exist. In \cref{sec:tools} we describe a test for this purpose, which is carried out by a computer. Since some of the vertices in and near a configuration may coincide, the computer considers all possible identifications of these vertices. We use the computer only in \cref{sec:reducible}, and \cref{app:programs} says for which statements.

The first six configurations concern restorable and linked sets. In \cref{sec:nearset} we exclude three of them, which shows that there are only few $5^-$-vertices in and near a restorable set $U$. In particular, by \cref{cor:heavycut} we have
\begin{equation}\label{eq:inequality}
\df(U)+\sum_{v\notin U}\min\{\df(v),|N(v)\cap U|\}\le4 .
\end{equation}
Otherwise we color $G$ without one edge at $U$. Then the parity condition for $\partial U$ is violated only because of this edge, and enough colors are missing near $U$ to repair this by interchanges on Kempe chains. So $G^\times(U)$ has an admissible coloring, a contradiction. This is a finite problem even if $U$ is large: apart from the colors at a few vertices, we only need to know for each color whether it occurs an even or an odd number of times on the other edges in $\partial U$.

In \cref{sec:lists} we exclude three further configurations.
We also show that every linked set is restorable.
So \cref{eq:inequality} holds for every linked set, and in particular for every connected set of vertices that lie only on 3-faces. In contrast to the usual reducible configurations, such a set can be arbitrarily large. This is the main tool of our proof.
In \cref{sec:lowedges,sec:smallvertices} we exclude the last four configurations, which concern 3-, 4-, and 5-vertices and the lengths of the faces near them.

\paragraph{Discharging.} Euler's formula gives
$\displaystyle\sum_{v\in V(G)}\df(v)=12+2\sum_{f\in F(G)}(|f|-3)$,
so the total deficiency of $G$ is at least $12$, whereas the deficiency of a linked set is at most $4$ by \cref{eq:inequality}. In particular, $G$ is not a triangulation, since otherwise $V(G)$ would be a linked set of deficiency $12$. In general, we compare the deficiency with the lengths of the faces by discharging. In many discharging proofs only the sign of the constant in Euler's formula matters, but in our proof its value is important as well.

In \cref{sec:discharging} we construct the \emph{reduced graph}: delete the 2-vertices and add an edge between the two neighbors of each 2-vertex if they are not adjacent. Among all sides of 3-cycles of the reduced graph that contain at least two vertices, choose one with as few vertices as possible. The discharging takes place only in this region. By this choice, every other 3-cycle in the region bounds a face or surrounds a single vertex.

In \cref{sec:rules} we assign  every face $f$ of this part of the reduced graph an initial charge of $7|f|-20$ and every vertex an  initial charge of $3d-20$, where $d$ is its degree in this part. By Euler's formula the sum of the initial charges is $-40$. Then we move charge by four discharging rules, which preserves the sum. 

In the rest of \cref{sec:discharging} we show that nevertheless the sum is at least $-39$ in the end, a contradiction. This is where the value of the constant is used. We count certain vertices and faces together, and we make sure that we count each of them exactly once. The main reason why the sum is so large is \cref{eq:inequality}. Where all faces are 3-faces, there are about twice as many faces as vertices. Each of these faces has initial charge $1$, and each 6-vertex has initial charge $-2$. So the sum over such a part of the graph would be close to $0$ if all its vertices were 6-vertices. The additional charge required for the $5^-$-vertices is bounded by \cref{eq:inequality}, and it comes from the faces around this part.

We treat the neighbors of 2-vertices in \cref{sec:two}, the 3-, 4-, and 5-vertices in \cref{sec:small}, the connected sets of vertices that lie only on 3-faces in \cref{sec:components}, and certain linked sets of large deficiency, the \emph{heavy sets}, in \cref{sec:heavy}. In \cref{sec:end} we complete the proof.

\section{Reducible configurations}\label{sec:reducible}

A configuration is \emph{reducible} if it does not occur in $G$.
We first list the reducible configurations. 
In \cref{sec:tools} we introduce a testing method to obtain the reducible configurations, and in \cref{sec:schemes} we explain how a computer program uses such tests. 
The remaining subsections prove the following theorem. 

\begin{theorem}\label{thm:reducible}
The configurations \crefrange{cfg:heavycut}{cfg:threefive} below are reducible.
\end{theorem}

% We exclude them in the given order, and each proof uses only configurations that have been excluded before. After the list we comment on the configurations. 
In a configuration vertices with different names may coincide unless this is excluded. 
Most of the configurations are shown in \crefrange{fig:near}{fig:rims}.
The striped areas are faces, whereas a cycle without stripes need not bound a face. 
 
For a set $U$ of $3^+$-vertices and a vertex $v$ of $G$, let $\mu_U(v)$ be the minimum of $\df(v)$ and the number of halves at $v$ in $G^\times(U)$. So $\mu_U(v)=\min\{\df(v),|N(v)\cap U|\}$ for $v\notin U$, and $\mu_U(v)=\df(v)$ for $v\in U$, since there are $d(v)\ge3\ge\df(v)$ halves at $v$. In $G^\times(U)$ there are also $\df(v)$ free edges at $v$, and $\mu_U(v)$ of them can be paired with different halves at $v$. So $\mu_U(v)$ measures the freedom that $v$ gives when the edges at $U$ are colored.

\begin{config}{heavycut}
A restorable set $U$ and a vertex $z\in N[U]$ such that $\displaystyle\df(z)+\sum_{v\in V(G)\setminus\{z\}}\mu_U(v)\ge5$.
\end{config}

\begin{config}{neartwo}
A restorable set $U$ and a 2-vertex $x\notin U$ with one of the following properties.
\begin{enumerate}[label=\textup{(\alph*)}]
\item We have $\dist(x,U)\le2$ and $\df(U)\ge1$, or $\dist(x,U)\le3$ and $\df(U)\ge2$.
\item We have $x\in N(U)$, or $x$ lies on a 3-cycle and $\dist(x,U)\le2$. Moreover, another $5^-$-vertex $y$ belongs to $N(U)$, or another 2-vertex $y$ satisfies $\dist(y,U)\le2$.
\item The vertex $x$ lies on a 3-cycle $xab$ with $a,b\in N(U)$. Moreover, another 2-vertex $y$ satisfies $\dist(y,U)\le3$.
\end{enumerate}
\end{config}

\begin{config}{listnear}
A restorable set $U$ with $\df(U)\ge3$ and a path $usy$ with $u\in U$, $s,y\notin U$, and $d(y)\le4$ such that the edge $sy$ lies on a $4^-$-cycle or the edge $us$ lies on two 3-cycles.
\end{config}

\begin{figure}[ht]
\centering
\newcommand{\nearset}[1]{\fill[pool!16] (-#1,-1.05) rectangle (#1,-.6);\node at (0,-.83) {$U$};}
\newcommand{\nearname}[2]{\node[anchor=base] at (0,-1.55) {\footnotesize$#2$};\node[anchor=base] at (0,-2.35) {#1};}
\begin{tikzpicture}[graph,x=.78cm,y=.78cm,rest/.style={line cap=butt,dash pattern=on 1.6pt off 2pt}]
% neartwo (a), two steps
\begin{scope}
\nearset{.8}
\draw (0,-.6)--(0,.2)--(0,1.1)--(.45,1.5);
\ptv{0,.2}{left}{s}\ptv{0,1.1}{left}{x}
\nearname{\cfgp{neartwo}{a}}{\df(U)\ge1}
\end{scope}
% neartwo (a), three steps
\begin{scope}[xshift=2.05cm]
\nearset{.8}
\draw (-.2,-.6)--(-.2,.2)--(.2,.7)--(0,1.4)--(.45,1.75);
\ptv{-.2,.2}{left}{s}\ptv{.2,.7}{right}{p}\ptv{0,1.4}{left}{x}
\nearname{\cfgp{neartwo}{a}}{\df(U)\ge2}
\end{scope}
% neartwo (b), x in N(U)
\begin{scope}[xshift=4.45cm]
\nearset{1.2}
\draw (-.7,-.6)--(-.7,.2)--(-1.1,.7) (.6,-.6)--(.6,.2)--(.6,1.1);
\ptv{-.7,.2}{right}{x}\ptv{.6,.2}{left}{p}\ptv{.6,1.1}{above}{y}
\nearname{\cfgp{neartwo}{b}}{d(y)=2}
\end{scope}
% neartwo (b), 3-cycle, y at distance 2
\begin{scope}[xshift=7.3cm]
\nearset{1.2}
\draw (-.4,-.6)--(-.4,.2)--(-1.2,.35)--(-.95,1.15)--(-.4,.2) (.75,-.6)--(.75,.2)--(.75,1.1);
\ptv{-.4,.2}{right}{a}\ptv{-1.2,.35}{below}{b}\ptv{-.95,1.15}{above}{x}
\ptv{.75,.2}{right}{p}\ptv{.75,1.1}{above}{y}
\nearname{\cfgp{neartwo}{b}}{d(y)=2}
\end{scope}
% neartwo (b), 3-cycle, y in N(U)
\begin{scope}[xshift=10.15cm]
\nearset{1.2}
\draw (-.4,-.6)--(-.4,.2)--(-1.2,.35)--(-.95,1.15)--(-.4,.2) (.75,-.6)--(.75,.2);
\ptv{-.4,.2}{right}{a}\ptv{-1.2,.35}{below}{b}\ptv{-.95,1.15}{above}{x}\ptv{.75,.2}{above}{y}
\nearname{\cfgp{neartwo}{b}}{d(y)\le5}
\end{scope}
% neartwo (c)
\begin{scope}[xshift=13.3cm]
\nearset{1.6}
\draw (-1.35,-.6)--(-1.35,.2)--(-.85,1.1)--(-.35,.2)--(-.35,-.6) (-1.35,.2)--(-.35,.2);
\draw (.75,-.6)--(.75,.2)--(1.15,.7)--(.95,1.4)--(1.4,1.75);
\ptv{-1.35,.2}{left}{a}\ptv{-.85,1.1}{above}{x}\ptv{-.35,.2}{right}{b}
\ptv{.75,.2}{left}{p}\ptv{1.15,.7}{right}{q}\ptv{.95,1.4}{left}{y}
\nearname{\cfgp{neartwo}{c}}{d(y)=2}
\end{scope}
% listnear, a short cycle at sy
\begin{scope}[xshift=4.6cm,yshift=-4.1cm]
\nearset{1}
\draw (0,-.6)--(0,.2)--(0,1.1);
\draw[rest] (0,1.1) .. controls (1.15,1.5) and (1.15,-.2) .. (0,.2);
\ptv{0,.2}{left}{s}\ptv{0,1.1}{left}{y}\node[font=\scriptsize] at (.46,.66) {$4^-$};
\nearname{\cref{cfg:listnear}}{\df(U)\geq3,\ d(y)\le4}
\end{scope}
% listnear, two 3-cycles at us
\begin{scope}[xshift=9.2cm,yshift=-4.1cm]
\fill[pool!16] (-1.2,-1.05) rectangle (1.2,-.3);\node at (-.8,-.78) {$U$};
\draw (0,-.65)--(0,.4)--(0,1.2) (0,-.65)--(-.95,.1)--(0,.4)--(.95,.1)--cycle;
\ptv{0,-.65}{right,yshift=-1pt}{u}\ptv{0,.4}{above left}{s}\ptv{0,1.2}{left}{y}\ptv{-.95,.1}{left}{a}\ptv{.95,.1}{right}{b}
\nearname{\cref{cfg:listnear}}{\df(U)\geq3,\ d(y)\le4}
\end{scope}
\end{tikzpicture}
\caption{\Cref{cfg:neartwo,cfg:listnear}, where $x$ is a 2-vertex. In \cfgp{neartwo}{b} the vertex $b$ may also belong to $N(U)$. In the last figure $a$ and $b$ may belong to $U$.}\label{fig:near}
\end{figure}

\begin{config}{commoncontact}
Two disjoint linked sets $U_1$ and $U_2$ with $\df(U_1)\ge3$ and $\df(U_2)\ge3$, and a vertex $t\notin U_1\cup U_2$ that lies on 3-faces $tu_1s_1$ and $tu_2s_2$ with $u_1\in U_1$ and $u_2\in U_2$. No edge joins $U_1$ and $U_2$, and the graph formed by $U_1$ and those links with both ends in $U_1$ whose faces contain no vertex of $U_2$ is connected.
\end{config}

\begin{config}{listfive}
A restorable set that contains a 3-vertex and a facial 5-vertex on a $4^+$-face.
\end{config}

\begin{config}{listpair}
A restorable set $U$ with at least two $5^-$-vertices, but without 3-vertices, and two adjacent facial vertices $u_1$ and $u_2$ in $U$ such that $d(u_1)=6$, $d(u_2)\in\{4,5\}$, both faces at $u_1u_2$ are 3-faces, and one of the following statements holds.
\begin{enumerate}[label=\textup{(\alph*)}]
\item There is a 3-face $u_1u_2w$ such that $u_2w$ lies on a $4^+$-face.
\item The vertex $u_1=(u_2,a,p,q,r,b)$ has a neighbor $s\ne u_2$ in $U$ with $d(s)\le5$. If $d(u_2)=5$, then $s\ne q$.
\end{enumerate}
\end{config}

\begin{figure}[ht]
\centering
\newcommand{\compname}[2]{\node[anchor=base] at (0,-2.3) {\footnotesize$#2$};\node[anchor=base] at (0,-3.08) {#1};}
\begin{tikzpicture}[graph,x=.8cm,y=.8cm,rest/.style={line cap=butt,dash pattern=on 1.6pt off 2pt}]
% commoncontact
\begin{scope}
\fill[pool!16,rounded corners=5pt] (-1.75,-1.3) rectangle (-.35,-.35);
\fill[pool!16,rounded corners=5pt] (1.75,-1.3) rectangle (.35,-.35);
\node at (-1.35,-1) {$U_1$};\node at (1.35,-1) {$U_2$};
\coordinate (t) at (0,.75);\coordinate (u1) at (-.8,-.65);\coordinate (u2) at (.8,-.65);
\coordinate (s1) at (-1.45,.5);\coordinate (s2) at (1.45,.5);
\path[face] (t)--(u1)--(s1)--cycle (t)--(u2)--(s2)--cycle;
\draw (t)--(u1)--(s1)--cycle (t)--(u2)--(s2)--cycle;
\ptv{t}{above}{t}\ptv{u1}{below}{u_1}\ptv{u2}{below}{u_2}\ptv{s1}{above}{s_1}\ptv{s2}{above}{s_2}
\compname{\cref{cfg:commoncontact}}{\df(U_1)\ge3,\ \df(U_2)\ge3}
\end{scope}
% listfive
\begin{scope}[xshift=3.9cm]
\fill[pool!16,rounded corners=5pt] (-1.3,-1) rectangle (1.3,.35);
\node at (-1,-.7) {$U$};
\draw (-.6,0)--(-1.1,.75) (-.6,0)--(-.6,.8) (-.6,0)--(-.2,.7);
\path[face] (.6,0) .. controls (-.6,1.5) and (1.8,1.5) .. (.6,0);
\draw[rest] (.6,0) .. controls (-.6,1.5) and (1.8,1.5) .. (.6,0);
\ptv{-.6,0}{below}{y}\ptv{.6,0}{below}{v}
\node[facelabel] at (.63,.72) {$4^+$};
\compname{\cref{cfg:listfive}}{d(y)=3,\ d(v)=5}
\end{scope}
% listpair(a)
\begin{scope}[xshift=7.8cm]
\coordinate (u1) at (0,.7);\coordinate (u2) at (0,-.4);\coordinate (a) at (-1.1,.05);\coordinate (b) at (1.1,.05);
\coordinate (c) at (.7,-1.3);\coordinate (d) at (-.7,-1.3);
\draw[pool!16,line width=17pt] (u1)--(u2);
\path[face] (u1)--(a)--(u2)--(b)--cycle (a) to[bend right=80,looseness=1.6] (d)--(u2)--cycle;
\draw (u1)--(u2) (u2)--(b) (u2)--(c) (u2)--(d) (u2)--(a) (u1)--(b) (u1)--(a) (u1)--(-.7,1.2) (u1)--(0,1.35) (u1)--(.7,1.2);
\draw[rest] (a) to[bend right=80,looseness=1.6] (d);
\ptv{u1}{right,xshift=6pt,yshift=2pt}{u_1}\ptv{u2}{right,xshift=6pt,yshift=-4pt}{u_2}\ptv{a}{above left,xshift=3pt,yshift=-1pt}{w=a}\ptv{b}{right}{b}\ptv{c}{right}{c}\ptv{d}{below}{d}
\node[facelabel] at (-.82,-.68) {$4^+$};
\compname{\cfgp{listpair}{a}}{d(u_2)\in\{4,5\}}
\end{scope}
% listpair(b)
\begin{scope}[xshift=11.9cm]
\coordinate (u1) at (0,-.05);
\foreach \n/\w in {u2/270,a/210,p/150,q/90,r/30,b/330} \coordinate (\n) at ($(u1)+(\w:.95)$);
\draw[pool!16,line width=17pt] (p)--(u1)--(u2);
\path[face] (u1)--(a)--(u2)--(b)--cycle;
\draw (u2)--(a) (u2)--(b) (u2)--+(250:.55) (u2)--+(290:.55);
\foreach \n in {u2,a,p,q,r,b} \draw (u1)--(\n);
\ptv{u1}{right,xshift=6pt}{u_1}\ptv{u2}{below right,xshift=3pt,yshift=2pt}{u_2}\ptv{q}{above}{q}
\ptv{a}{left}{a}\ptv{p}{left,xshift=-3pt}{s=p}\ptv{r}{right}{r}\ptv{b}{right}{b}
\compname{\cfgp{listpair}{b}}{d(u_2)\in\{4,5\},\ d(s)\le5}
\end{scope}
\end{tikzpicture}
\caption{\Crefrange{cfg:commoncontact}{cfg:listpair}. The shaded areas are restorable sets or parts of them. In \cref{cfg:commoncontact} each $s_i$ may belong to $U_i$. 
In \cref{cfg:listpair} the case $d(u_2)=5$ is shown. If $d(u_2)=4$, then one of the lower edges at $u_2$ is missing, namely $u_2c$ in \cfgp{listpair}{a}. In \cfgp{listpair}{b} the vertex $s$ may also be $a$, $b$, or $r$ and, if $d(u_2)=4$, also $q$.}\label{fig:components}
\end{figure}

\begin{config}{lowedge}
Two adjacent facial vertices $x$ and $y$ such that one of the following statements holds.
\begin{enumerate}[label=\textup{(\alph*)}]
\item  $d(x)=d(y)=4$, and $xy$ lies on a 3-face.
\item  $d(x)\in\{4,5\}$ and $d(y)=5$, and $xy$ lies on a 3-face $xyw$ such that the faces across $xw$ and $yw$ are $4^-$-faces. If $d(x)=5$, then the face across $xy$ is a $4^-$-face as well.
\item  $d(x)=3$ and $d(y)=5$, and $xy$ lies on a $4^-$-face. Here $y$ need not be facial if $x$ is a center.
\item  $d(x)=d(y)=5$, and $xy$ lies on a 3-face $xyw$ and on a $4^+$-face. All other faces at $x$ and $y$ are 3-faces, and so are all faces at $z$, where $ywz$ is the face across $yw$.
\end{enumerate}
\end{config}

\begin{figure}[ht]
\centering
\newcommand{\lowname}[2]{\node[anchor=base] at (0,-1.8) {\footnotesize$#2$};\node[anchor=base] at (0,-2.6) {\cfgp{lowedge}{#1}};}
\begin{tikzpicture}[graph,x=.78cm,y=.78cm,rest/.style={line cap=butt,dash pattern=on 1.6pt off 2pt}]
% (a)
\begin{scope}
\path[face] (-.6,-.2)--(.6,-.2)--(0,.85)--cycle;
\draw (-.6,-.2)--(.6,-.2)--(0,.85)--cycle (-.6,-.2)--(-1.1,-.35) (-.6,-.2)--(-.85,-.8) (.6,-.2)--(1.1,-.35) (.6,-.2)--(.85,-.8);
\ptv{-.6,-.2}{above left}{x}\ptv{.6,-.2}{above right}{y}\ptv{0,.85}{above}{w}
\lowname{a}{d(x)=d(y)=4}
\end{scope}
% (b), d(x)=4
\begin{scope}[xshift=2.95cm]
\path[face] (-.7,-.2) to[bend left=80,looseness=2.2] (0,.85) to[bend left=80,looseness=2.2] (.7,-.2)--cycle;
\draw (-.7,-.2)--(.7,-.2)--(0,.85)--cycle (-.7,-.2)--(-1.05,-.8) (.7,-.2)--(1.2,-.65) (.7,-.2)--(.8,-.9);
\draw[rest] (-.7,-.2) to[bend left=80,looseness=2.2] (0,.85) to[bend left=80,looseness=2.2] (.7,-.2);
\ptv{-.7,-.2}{left,xshift=-1pt,yshift=-1pt}{x}\ptv{.7,-.2}{right,xshift=2pt,yshift=0pt}{y}\ptv{0,.85}{above}{w}
\node[facelabel] at (-.69,.55) {$4^-$};\node[facelabel] at (.73,.55) {$4^-$};
\lowname{b}{d(x)=4,\ d(y)=5}
\end{scope}
% (b), d(x)=5
\begin{scope}[xshift=6.1cm]
\path[face] (-.7,-.2) to[bend left=80,looseness=2.2] (0,.85) to[bend left=80,looseness=2.2] (.7,-.2) to[bend left=80,looseness=2] (-.7,-.2);
\draw (-.7,-.2)--(.7,-.2)--(0,.85)--cycle (-.7,-.2)--(-1.2,-.65) (.7,-.2)--(1.2,-.65);
\draw[rest] (-.7,-.2) to[bend left=80,looseness=2.2] (0,.85) to[bend left=80,looseness=2.2] (.7,-.2) to[bend left=80,looseness=2] (-.7,-.2);
\ptv{-.7,-.2}{left,xshift=-2pt,yshift=0pt}{x}\ptv{.7,-.2}{right,xshift=2pt,yshift=0pt}{y}\ptv{0,.85}{above}{w}
\node[facelabel] at (-.69,.55) {$4^-$};\node[facelabel] at (.73,.55) {$4^-$};\node[facelabel] at (.02,-.62) {$4^-$};
\lowname{b}{d(x)=d(y)=5}
\end{scope}
% (c)
\begin{scope}[xshift=9.15cm]
\path[face] (-.65,-.2) to[bend left=80,looseness=2.2] (.65,-.2)--cycle;
\draw (-.65,-.2)--(.65,-.2) (-.65,-.2)--(-1,-.85) (.65,-.2)--(1.2,.05) (.65,-.2)--(1.15,-.55) (.65,-.2)--(.7,-.9);
\draw[rest] (-.65,-.2) to[bend left=80,looseness=2.2] (.65,-.2);
\ptv{-.65,-.2}{left}{x}\ptv{.65,-.2}{below left,xshift=2pt}{y}
\node[facelabel] at (.02,.26) {$4^-$};
\lowname{c}{d(x)=3,\ d(y)=5}
\end{scope}
% (d)
\begin{scope}[xshift=12.35cm]
\path[face] (-.65,-.2)--(-1.1,-1.05)--(-1.55,-.2)--(-1.15,.7)--(0,.8)--(.7,1.45)--(1.15,.7)--(1.55,-.2)--(1.1,-1.05)--(.65,-.2)--cycle;
\draw (-.65,-.2)--(.65,-.2)--(0,.8)--cycle (0,.8)--(-1.15,.7)--(-1.55,-.2)--(-1.1,-1.05)--(-.65,-.2)--(-1.15,.7) (-.65,-.2)--(-1.55,-.2);
\draw (0,.8)--(1.15,.7)--(1.55,-.2)--(1.1,-1.05)--(.65,-.2)--(1.15,.7) (.65,-.2)--(1.55,-.2) (0,.8)--(.7,1.45)--(1.15,.7);
\ptv{-.65,-.2}{below right,xshift=-3pt}{x}\ptv{.65,-.2}{below left,xshift=3pt}{y}\ptv{0,.8}{above left,xshift=2pt}{w}\ptv{1.15,.7}{right}{z}
\foreach \p in {(-1.15,.7),(-1.55,-.2),(-1.1,-1.05),(1.55,-.2),(1.1,-1.05),(.7,1.45)} \node[dot] at \p {};
\lowname{d}{d(x)=d(y)=5}
\end{scope}
\end{tikzpicture}
\caption{The cases of \cref{cfg:lowedge}.}
\label{fig:lowedge}
\end{figure}
For \cref{cfg:units,cfg:fourpair} we need the following notions. 
For a vertex $v$ on a $4^+$-face let $M(v)=2i+3j-2$, where $i$ and $j$ are the numbers of 4-faces and $5^+$-faces, respectively, at $v$. 
If $v$ lies only on 3-faces, let $M(v)=0$.

A facial 4-vertex $z$ is \emph{close} to its neighbor $v$ if both faces at $zv$ are $4^-$-faces, or if there is a 3-face $zvt$ such that the faces across $zt$ and $vt$ from it are $4^-$-faces, see \cref{fig:close}.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[graph,x=.9cm,y=.9cm,rest/.style={line cap=butt,dash pattern=on 1.6pt off 2pt}]
% both faces at zv are 4^- -faces
\begin{scope}
\path[face] (-.8,.75) to[bend left=60,looseness=1.3] (.8,0) to[bend left=60,looseness=1.3] (-.8,-.75)--cycle;
\draw (-.8,0)--(.8,0) (-.8,0)--(-1.45,0) (-.8,0)--(-.8,.75) (-.8,0)--(-.8,-.75);
\draw[rest] (-.8,.75) to[bend left=60,looseness=1.3] (.8,0) to[bend left=60,looseness=1.3] (-.8,-.75);
\ptv{-.8,0}{above left}{z}\ptv{.8,0}{right}{v}
\node[dot] at (-.8,.75) {};\node[dot] at (-.8,-.75) {};
\node[facelabel] at (-.1,.45) {$4^-$};\node[facelabel] at (-.1,-.45) {$4^-$};
\end{scope}
% a 3-face zvt, and the faces across zt and vt are 4^- -faces
\begin{scope}[xshift=5cm]
\path[face] (-.8,-.5) to[bend left=80,looseness=2] (0,.65) to[bend left=80,looseness=2] (.8,-.5)--cycle;
\draw (-.8,-.5)--(.8,-.5)--(0,.65)--cycle (-.8,-.5)--(-1.2,-1.05);
\draw[rest] (-.8,-.5) to[bend left=80,looseness=2] (0,.65) to[bend left=80,looseness=2] (.8,-.5);
\ptv{-.8,-.5}{below right,xshift=-2pt}{z}\ptv{.8,-.5}{right}{v}\ptv{0,.65}{above}{t}
\node[facelabel] at (-.76,.36) {$4^-$};\node[facelabel] at (.82,.36) {$4^-$};
\end{scope}
\end{tikzpicture}
\caption{A facial 4-vertex $z$ close to its neighbor $v$. }\label{fig:close}
\end{figure}

For a facial 3- or 4-vertex $z$ with facial neighbors we define $\tau(z)$ as follows.
\begin{itemize}
\item If $d(z)=3$, then let $\tau(z)=M(z)+i+k+\sum_{v\in N(z)} M(v)$, where $i$ is the number of 3-faces at $z$. 
If $z$ lies on exactly one $5^+$-face $f$, then let $k=2$ if $f$ is a 6-face and $k=4$ if $f$ is a $7^+$-face. In all other cases let $k=0$.
\item If $d(z)=4$, then let $\tau(z)=M(z)+i-j+\sum_v\min\{2,M(v)\}$, where $i$ is the number of 3-faces at $z$, $j$ is the number of 3-faces $zvw$ such that $d(v)=5$ and the faces across $zv$ and $vw$ are $4^-$-faces, and the sum is over all 6-neighbors $v$ to which $z$ is close.
\end{itemize}

\begin{config}{units}
A facial vertex $z$ with one of the following properties.
\begin{enumerate}[label=\textup{(\alph*)}]
\item The vertex $z$ lies on a $4^+$-face, $d(z)\in\{3,4\}$, all neighbors of $z$ are facial, and $\tau(z)<3\df(z)$. If $d(z)=3$ and $z$ lies on a 4-face, then all neighbors of $z$ lie on $4^+$-faces.
\item We have $d(z)=4$, $z$ lies only on 3-faces, and some facial 6-neighbor $v$ of $z$ lies on one 4-face and otherwise only on 3-faces.
\item The vertex $z$ is a center, its rim $abc$ is the only separating 3-cycle through $a$, $b$, or $c$, at least two rim vertices lie on $4^+$-faces, and $M(a)+M(b)+M(c)+r\le7$, where $r$ is the number of rim edges $e$ such that the face across $e$ from $z$ is a $6^+$-face.
\end{enumerate}
\end{config}

\newcommand{\picname}[2]{\node[anchor=base] at (0cm,-1.55cm) {\footnotesize#2};\node[anchor=base] at (0cm,-2.17cm) {#1};}
\begin{figure}[ht]
\centering
\begin{tikzpicture}[graph,x=.8cm,y=.8cm,rest/.style={line cap=butt,dash pattern=on 1.6pt off 2pt}]
% units(a), d(z)=4
\begin{scope}
\coordinate (z) at (0,.1);\coordinate (a) at (-.65,-1);\coordinate (b) at (-.85,.9);\coordinate (c) at (.85,.9);\coordinate (d) at (.65,-1);
\path[face] (a)--(z)--(c) to[bend left=60,looseness=1.2] (d)--cycle;
\draw (z)--(a) (z)--(b) (z)--(c) (z)--(d) (a)--(d);
\draw[rest] (c) to[bend left=60,looseness=1.2] (d);
\ptv{z}{below,yshift=-5pt,inside}{z}
\foreach \p in {a,b,c,d} \node[dot] at (\p) {};
\node[facelabel] at (.85,0) {$4^+$};
\picname{\cfgp{units}{a}}{$d(z)=4,\ \tau(z)<6$}
\end{scope}
% units(a), d(z)=3
\begin{scope}[xshift=3.7cm]
\coordinate (z) at (0,.1);\coordinate (a) at (-.65,-1);\coordinate (b) at (0,1.25);\coordinate (c) at (.65,-1);
\path[face] (a) --(z)-- (b) to[bend left=70,looseness=1.3] (c)--cycle;
\draw (z)--(a) (z)--(b) (z)--(c) (a)--(c);
\draw[rest] (b) to[bend left=70,looseness=1.3] (c);
\ptv{z}{below,yshift=-5pt,inside}{z}
\foreach \p in {a,b,c} \node[dot] at (\p) {};
\node[facelabel] at (.7,.25) {$4^+$};
\picname{\cfgp{units}{a}}{$d(z)=3,\ \tau(z)<9$}
\end{scope}
% units(b)
\begin{scope}[xshift=7.4cm]
\coordinate (z) at (0,-.35);\coordinate (a) at (-1,-.35);\coordinate (v) at (0,.55);\coordinate (c) at (1,-.35);\coordinate (d) at (0,-1.25);
\path[face] (a)--(v)--(c)--(d)--cycle (v) .. controls (-1.15,1.75) and (1.15,1.75) .. (v);
\draw (a)--(z)--(c) (v)--(z)--(d) (a)--(v)--(c)--(d)--(a);
\draw[rest] (v) .. controls (-1.15,1.75) and (1.15,1.75) .. (v);
\ptv{z}{above left,xshift=1pt,yshift=-1pt,inside}{z}\ptv{v}{right,xshift=1pt}{v}
\foreach \p in {(a),(c),(d)} \node[dot] at \p {};
\node[facelabel] at (0,1.13) {$4$};
\picname{\cfgp{units}{b}}{$d(z)=4,\ d(v)=6$}
\end{scope}
% units(c)
\begin{scope}[xshift=11.4cm]
\coordinate (a) at (0,1.2);\coordinate (b) at (-1.1,-.5);\coordinate (c) at (1.1,-.5);\coordinate (z) at (0,.15);
\path[face] (a)--(b)--(c)--cycle (b) .. controls (-2.5,.45) and (-2.2,-1.8) .. (b) (c) .. controls (2.5,.45) and (2.2,-1.8) .. (c);
\draw (a)--(b)--(c)--cycle (z)--(a) (z)--(b) (z)--(c);
\draw[rest] (b) .. controls (-2.5,.45) and (-2.2,-1.8) .. (b) (c) .. controls (2.5,.45) and (2.2,-1.8) .. (c);
\ptv{a}{above}{a}\ptv{b}{below right,xshift=-1pt}{b}\ptv{c}{below left,xshift=1pt}{c}\ptv{z}{below,inside}{z}
\node[facelabel] at (-1.68,-.58) {$4^+$};\node[facelabel] at (1.74,-.58) {$4^+$};
\picname{\cfgp{units}{c}}{$M(a)+M(b)+M(c)+r\le7$}
\end{scope}
\end{tikzpicture}
\caption{The cases of \cref{cfg:units}. In \cfgp{units}{a} the vertex $z$ lies on a 3-face, since otherwise $\tau(z)\ge3\df(z)$. A dashed loop at a vertex means that this vertex lies on a face of the given length, which may be anywhere at the vertex.
The $4^+$-faces at $b$ and $c$ may be the same.}\label{fig:four}
\end{figure}

\begin{config}{fourpair}
Two facial 4-vertices $y$ and $z$ that are close to the same vertex $x$, such that $xy$ or $xz$ lies on a 3-face.
\end{config}

\begin{config}{threefive}
A 3-vertex $x$ with a neighbor $b$ that lies only on 3-faces and has a facial 5-neighbor, such that every separating 3-cycle through a neighbor of $x$ consists of the three neighbors of $x$.
\end{config}

\begin{figure}[ht]
\centering
\renewcommand{\picname}[2]{\node[anchor=base] at (0cm,-1.75cm) {\footnotesize#2};\node[anchor=base] at (0cm,-2.37cm) {#1};}
\begin{tikzpicture}[graph,x=.76cm,y=.76cm,rest/.style={line cap=butt,dash pattern=on 1.6pt off 2pt}]
% fourpair, both for the first reason
\begin{scope}
\coordinate (x) at (0,-1);\coordinate (y) at (-1.3,-.05);\coordinate (z) at (1.15,.25);\coordinate (y1) at (-1.3,-1.2);
\path[face] (x)--(y1)--(y) to[bend left=44,looseness=2] (x) (x) to[bend left=42,looseness=2] (z) to[bend left=60,looseness=1.6] (x);
\draw (x)--(y)--(y1)--cycle (x)--(z) (y)--(-1.75,.5) (z)--(1.55,.8);
\draw[rest] (y) to[bend left=44,looseness=2] (x) (x) to[bend left=42,looseness=2] (z) (z) to[bend left=60,looseness=1.6] (x);
\ptv{x}{below}{x}\ptv{y}{left}{y}\ptv{z}{right}{z}\ptv{y1}{below}{y_1}
\node[facelabel] at (-.46,-.22) {$4^-$};\node[facelabel] at (.45,-.06) {$4^-$};\node[facelabel] at (.86,-.6) {$4^-$};
\picname{\cref{cfg:fourpair}}{$d(y)=d(z)=4$}
\end{scope}
% fourpair, different reasons
\begin{scope}[xshift=3.1cm]
\coordinate (x) at (0,-1);\coordinate (y) at (-1.2,.1);\coordinate (z) at (.6,.65);\coordinate (z1) at (1.4,-.25);
\path[face] (y) to[bend left=52,looseness=1.6] (x) to[bend left=70,looseness=1.8] (y) (x)--(z) to[bend left=80,looseness=2] (z1) to[bend left=70,looseness=1.7] (x);
\draw (x)--(y) (x)--(z)--(z1)--cycle (y)--(-1.6,.7) (z)--(.55,1.25);
\draw[rest] (y) to[bend left=52,looseness=1.6] (x) (x) to[bend left=70,looseness=1.8] (y) (z) to[bend left=80,looseness=2] (z1) (z1) to[bend left=70,looseness=1.7] (x);
\ptv{x}{below}{x}\ptv{y}{left}{y}\ptv{z}{above left,xshift=2pt}{z}\ptv{z1}{right}{z_1}
\node[facelabel] at (-.45,-.2) {$4^-$};\node[facelabel] at (-.84,-.76) {$4^-$};
\node[facelabel] at (1.26,.46) {$4^-$};\node[facelabel] at (.86,-.94) {$4^-$};
\picname{\cref{cfg:fourpair}}{$d(y)=d(z)=4$}
\end{scope}
% fourpair, both for the second reason
\begin{scope}[xshift=6.2cm]
\coordinate (x) at (0,-1);\coordinate (y) at (-.55,.65);\coordinate (z) at (.55,.65);\coordinate (y1) at (-1.3,-.25);\coordinate (z1) at (1.3,-.25);
\path[face] (x)--(y) to[bend right=80,looseness=2] (y1) to[bend right=70,looseness=1.7] (x) (x)--(z) to[bend left=80,looseness=2] (z1) to[bend left=70,looseness=1.7] (x);
\draw (x)--(y)--(y1)--cycle (x)--(z)--(z1)--cycle (y)--(-.5,1.25) (z)--(.5,1.25);
\draw[rest] (y1) to[bend left=80,looseness=2] (y) (x) to[bend left=70,looseness=1.7] (y1) (z) to[bend left=80,looseness=2] (z1) (z1) to[bend left=70,looseness=1.7] (x);
\ptv{x}{below}{x}\ptv{y}{right}{y}\ptv{z}{left}{z}\ptv{y1}{left}{y_1}\ptv{z1}{right}{z_1}
\node[facelabel] at (-1.16,.46) {$4^-$};\node[facelabel] at (1.18,.46) {$4^-$};
\node[facelabel] at (-.8,-.94) {$4^-$};\node[facelabel] at (.83,-.94) {$4^-$};
\picname{\cref{cfg:fourpair}}{$d(y)=d(z)=4$}
\end{scope}
% threefive, d(s)=5
\begin{scope}[xshift=9.4cm]
\coordinate (b) at (0,0);\coordinate (x) at (90:1.1);\coordinate (a) at (150:1.1);\coordinate (r) at (210:1.1);
\coordinate (s) at (270:1.1);\coordinate (t) at (330:1.1);\coordinate (c) at (30:1.1);
\path[face] (x)--(a)--(r)--(s)--(t)--(c)--cycle;
\draw (x)--(a)--(r)--(s)--(t)--(c)--cycle (b)--(x) (b)--(a) (b)--(r) (b)--(s) (b)--(t) (b)--(c);
\draw (s)--+(250:.5) (s)--+(290:.5);
\node[dot] at (b) {};\node[inside] at (60:.56) {$b$};\ptv{x}{above}{x}\ptv{a}{left}{a}\ptv{c}{right}{c}
\ptv{r}{left}{r}\ptv{s}{right,xshift=3pt,yshift=-2pt}{s}\ptv{t}{right}{t}
\picname{\cref{cfg:threefive}}{$d(x)=3,\ d(s)=5$}
\end{scope}
% threefive, d(t)=5
\begin{scope}[xshift=12.5cm]
\coordinate (b) at (0,0);\coordinate (x) at (90:1.1);\coordinate (a) at (150:1.1);\coordinate (r) at (210:1.1);
\coordinate (s) at (270:1.1);\coordinate (t) at (330:1.1);\coordinate (c) at (30:1.1);
\path[face] (x)--(a)--(r)--(s)--(t)--(c)--cycle;
\draw (x)--(a)--(r)--(s)--(t)--(c)--cycle (b)--(x) (b)--(a) (b)--(r) (b)--(s) (b)--(t) (b)--(c);
\draw (t)--+(310:.5) (t)--+(350:.5);
\node[dot] at (b) {};\node[inside] at (60:.56) {$b$};\ptv{x}{above}{x}\ptv{a}{left}{a}\ptv{c}{right}{c}
\ptv{r}{left}{r}\ptv{s}{below}{s}\ptv{t}{below,yshift=-1pt}{t}
\picname{\cref{cfg:threefive}}{$d(x)=3,\ d(t)=5$}
\end{scope}
\end{tikzpicture}
\caption{The cases of \cref{cfg:fourpair,cfg:threefive}. 
In the last two figures all vertices except $x$ and the 5-vertex are 6-vertices  by \cref{lem:adjacency} and \cfgp{lowedge}{c}.}\label{fig:rims}
\end{figure}

We exclude the configurations in the given order, and each proof uses only the previous ones. So the figures also contain what follows from \cref{lem:adjacency} and from the exclusion of the previous configurations.

\Cref{thm:reducible} implies the following corollary, which we do not use in the proof of \Cref{thm:reducible}.

\begin{corollary}\label{cor:near}
\begin{enumerate}[label=\textup{(\alph*)}]
\item Let $x$ be a 2-vertex. Then $\dist(x,z)\ge4$ for every $4^-$-vertex $z\ne x$, and $\dist(x,z)\ge3$ for every 5-vertex and every rim vertex $z$. 
In particular, two distinct 2-vertices have distance at least $4$. 
\item Let $v$ be a rim vertex of a center $z$. Then $d(v)=6$, and $z$ is the only $4^-$-neighbor of $v$. 
In particular, two distinct rims are disjoint.
\end{enumerate}
\end{corollary}
\begin{proof}
Recall that a single $3^+$-vertex is restorable.

(a) 
Consider a vertex $z\neq x$.
If $d(z)\leq 5$, then $\dist(x,z)\geq 3$ by \cref{lem:adjacency}(b).
If $d(z)\in\{3,4\}$ and $\dist(x,z)=3$, then $z,x$ with $U=\{z\}$ form \cfgp{neartwo}{a}, a contradiction. 
If $d(z)=2$ and $\dist(x,z)=3$, then let $y$ be a neighbor of $x$ on a path of length $3$ between $x$ and $z$. 
Then $x,y,z$ with $U=\{y\}$ form  \cfgp{neartwo}{b}, a contradiction. 
A rim vertex $v$ has a 3-neighbor $w$, and $\dist(x,w)\geq 4$, so $\dist(x,v)\geq 3$. 

(b) By \cref{lem:adjacency}(a), $d(v)\geq 5$.  
If $d(v)=5$, then $v,z$ form \cfgp{lowedge}{c}, a contradiction, so $d(v)=6$.  

If $v$ has a $4^-$-neighbor $z'\neq z$, then $zvz'$ with $U=\{z\}$ forms \cref{cfg:listnear}, a contradiction. 
\end{proof}

\subsection{Switching}\label{sec:tools}

We now describe a finite test, which shows that a configuration is reducible.
Our method is analogous to the reducibility test in the proofs of the Four Color Theorem~\cite{AHK,RSST}.
%such tests.
% , first to replace $G$ by a graph $G'$ that precedes it in the order of \cref{sec:minimality}, and then for restorable sets.
In this subsection $\widehat G$ is always a multigraph in which every vertex has degree 6 or 1 and no edge joins two vertices of degree 1, such as $G^\times(U)$ for a set $U\subseteq V(G)$.
So in a coloring of $\widehat G$ every color occurs at every vertex of degree 6. The edges of $\widehat G$ that are not pendant are called \emph{ordinary}.

For distinct colors $\alpha$ and $\beta$, an \emph{$\alpha\beta$-chain}, or Kempe chain, is a component of the multigraph formed by the edges of color $\alpha$ or $\beta$. 
Since both colors occur at every vertex of degree $6$, it is either a cycle of ordinary edges or a path that joins two vertices of degree $1$. 
The path begins and ends with pendant edges.
A \emph{switch} interchanges $\alpha$ and $\beta$ on one $\alpha\beta$-chain. The result is again a coloring.

\paragraph{An example.} 
The following example shows the main ideas of the method, see \cref{fig:example}.
Let $x=(y,a,b,c)$ and $y=(x,c,d,a)$ be adjacent facial 4-vertices such that both faces at $xy$ are 3-faces. As $x$ is facial, $ac$ and $by$ are not edges of $G$, so $b\ne d$. Now $G'=G-x-y+ac$ is a simple planar graph, where $ac$ is drawn along $axc$. As $a$ and $c$ lose two edges each and gain one, $\Delta(G')\leq \Delta(G)\leq 6$.
Since $G'$ has fewer vertices than $G$, it has a coloring by the choice of $G$.

We color $\widehat G=G^\times(\{x,y\})$ such that the edges of $G-x-y$ have the same colors as in $G'$. 
Let $S_a$, $S_b$, $S_c$, $S_d$ be the sets of the colors of the two, one, two,  one halves in $\partial\{x,y\}$ at the vertices $a$, $b$, $c$, $d$. 
The color $\alpha$ of $ac$ in $G'$ is missing at $a$ and at $c$ in $G-x-y$, so we can choose the coloring of $\widehat G$ such that $\alpha\in S_a\cap S_c$. 
If the seven edges of $G$ at $x$ and $y$ have a coloring in which, for each $v\in\{a,b,c,d\}$, the edges that join $v$ to $x$ or $y$ have the colors in $S_v$, then $G$ has a coloring, a contradiction. 
% Here the edge $xy$ may have any color that does not occur on the six other edges.

\begin{figure}[ht]
\centering
\newcommand{\expoints}{%
 \fill[pool!16,rounded corners=6pt] (-1.1,-.25) rectangle (1.1,.25);
 \coordinate (a) at (0,.95);\coordinate (c) at (0,-.95);\coordinate (b) at (-2,0);\coordinate (d) at (2,0);
 \coordinate (x) at (-.75,0);\coordinate (y) at (.75,0);}
\newcommand{\expanel}[2]{\node[anchor=base] at (0,-1.7) {(#1) #2};}
\begin{tikzpicture}[graph,half/.style={line cap=butt,dash pattern=on 2.6pt off 1.5pt},
 free/.style={draw=pool,line cap=round,line width=1.7pt,dash pattern=on 0pt off 2.9pt},chain/.style={draw=pool,line width=1pt}]
% (a) the edges of G at x and y
\begin{scope}
\expoints
\draw (x)--(y) (a)--(x)--(c)--(y)--cycle (x)--(b) (y)--(d);
\ptv{x}{above left,xshift=3pt}{x}\ptv{y}{above right,xshift=-3pt}{y}
\ptv{a}{above}{a}\ptv{b}{above}{b}\ptv{c}{below}{c}\ptv{d}{above}{d}
\expanel{a}{$G$}
\end{scope}
% (b) the graph cut at {x,y}
\begin{scope}[xshift=6.4cm]
\expoints
\draw[chain] (b) to[out=75,in=180] (a) (b) to[out=-75,in=180] (c) (b)--(-2.8,0);
\foreach \p/\q in {x/y,x/a,x/b,x/c,y/a,y/c,y/d} \draw[half] (\p)--($(\p)!.36!(\q)$) (\q)--($(\q)!.36!(\p)$);
\draw[free] (x)--+(119:12.3pt) (x)--+(241:12.3pt) (y)--+(61:12.3pt) (y)--+(299:12.3pt);
\node[dot] at (x) {};\node[dot] at (y) {};\node[inner sep=0pt] at ($(x)+(210:.33)$) {$x$};\node[inner sep=0pt] at ($(y)+(330:.33)$) {$y$};
\ptv{a}{above}{a}\ptv{b}{above left}{b}\ptv{c}{below}{c}\ptv{d}{above right}{d}
\node at (-.41,.71) {$\alpha$};\node at (.44,.72) {$\beta$};
\node at (-.41,-.71) {$\alpha$};\node at (.44,-.74) {$\gamma$};
\node at (-1.68,.17) {$\alpha$};\node at (1.7,.2) {$\delta$};
\expanel{b}{$\widehat G=G^\times(\{x,y\})$}
\end{scope}
\end{tikzpicture}
\caption{(a) The example $G$.  (b) The graph $\widehat G$, where the halves are dashed and the free edges are dotted. 
The halves at $a$, $b$, $c$, $d$ are labeled with their colors. The curves show the three possible ways in which the $\alpha\varepsilon$-chain that contains the half at $b$ can continue.}\label{fig:example}
\end{figure}

Let $\alpha,\beta,\gamma,\delta,\varepsilon$ be different colors, and write $\alpha\beta$ for $\{\alpha,\beta\}$ and $\alpha$ for $\{\alpha\}$.
Suppose, for example, that $(S_a, S_b, S_c, S_d)=(\alpha\beta, \alpha, \alpha\gamma, \delta)$. 
Then the seven edges have no such coloring, since $xb$, $ya$, $yc$ would have the color $\alpha$. In this case we switch the $\alpha\varepsilon$-chain that contains the half at $b$. 
It is a path, since it contains a pendant edge.
We do not know whether its other pendant edge is the half of color $\alpha$ at $a$, the one at $c$, or some  edge that does not contribute to these sets. In these three cases, the new sets are $(\varepsilon\beta,\varepsilon,\alpha\gamma,\delta)$, $(\alpha\beta,\varepsilon,\varepsilon\gamma,\delta)$, $(\alpha\beta,\varepsilon,\alpha\gamma,\delta)$, and for all of them the seven edges have a coloring.
% in which $xy$ has the sixth color.
All other sets with $S_a\cap S_c\ne\emptyset$ allow such a coloring or can be treated in the same way, where $(\alpha\beta,\alpha,\alpha\beta,\beta)$ may require two switches. 
We have shown that \cfgp{lowedge}{a} with two 3-faces at $xy$ does not occur in $G$. 

\paragraph{The switching test.}
We now describe the method of  the example in general. 
Let $B_1,\dots,B_m$ be pairwise disjoint sets of pendant edges of $\widehat G$, which we call \emph{bundles}. 
A \emph{vertex bundle} consists of pendant edges at one vertex. 
If $\widehat G$ is colored, then all edges of a vertex bundle $B_i$ have different colors, and $\odd(B_i)$ is the set of these colors.
A vertex bundle need not contain all pendant edges at its vertex, so there may be several vertex bundles at the same vertex.

A \emph{state} is a family $\mathcal S=(S_1,\dots,S_m)$ of subsets of $\mathcal C$ such that $|S_i|=|B_i|$ if $B_i$ is a vertex bundle; there is no restriction on the size of $S_i$ if $B_i$ is not a vertex bundle. 
The state of a coloring of $\widehat G$ is $(\odd(B_1),\dots,\odd(B_m))$.
In the example there is one vertex bundle at each of the vertices $a$, $b$, $c$, $d$, which consists of the halves in $\partial\{x,y\}$ at the vertex, and $(S_a,S_b,S_c,S_d)$ is the state of the coloring.
For a state $\mathcal S=(S_1, \ldots, S_m)$ and distinct colors $\alpha$ and $\beta$, let $I_{\alpha\beta}(\mathcal S)$ be the set of indices $i$ for which $|S_i\cap\{\alpha,\beta\}|=1$. 
For $J\subseteq I_{\alpha\beta}(\mathcal S)$ let $\mathcal S^J$ arise from $\mathcal S$ by swapping $\alpha$ and $\beta$ in the sets $S_i$ with $i\in J$. 
We cannot obtain $\mathcal S^J$ by switches for every set $J$, since the two ends of a chain may belong to different bundles, and then a switch changes the sets of both.
The next lemma says that this is the only restriction.

\begin{lemma}\label{lem:rows}
Let $\mathcal S$ be the state of a coloring $\varphi$ of $\widehat G$ with respect to  bundles $B_1,\dots,B_m$, and let $\alpha$ and $\beta$ be distinct colors. Then $I_{\alpha\beta}(\mathcal S)$ has a partition into pairs and singletons such that, for every union $J$ of parts, switches turn $\varphi$ into a coloring with the state $\mathcal S^J$.
\end{lemma}
\begin{proof}
In every bundle $B_i$ we arrange the edges of color $\alpha$ or $\beta$ in disjoint pairs such that at most one edge remains. If an edge remains, then we denote it by $e_i$. This happens if and only if $i\in I_{\alpha\beta}(\mathcal S)$.

For $i\in I_{\alpha\beta}(\mathcal S)$ we start at $e_i$ and go along its $\alpha\beta$-chain to the pendant edge at the other end. If this edge belongs to a pair, then we continue with the chain of the other edge in the pair, and so on. We never return to a chain, so we finally reach an edge that belongs to no pair. 
If this is an edge $e_j$, then $j\ne i$, and from $e_j$ we would go the same way back. So $\{i,j\}$ is a part of the desired partition. Otherwise the edge belongs to no bundle, and $\{i\}$ is a part.

For a union $J$ of the parts we switch all chains that we use for the indices in $J$. In each pair, either both edges change their colors or none does. So the contribution of the pair to $\odd(B_i)$ does not change.
% , since it is empty if the two colors are equal and $\{\alpha,\beta\}$ otherwise. 
Hence $\odd(B_i)$ changes if and only if $e_i$ changes its color, that is, if $i\in J$, and then one of the colors $\alpha$ and $\beta$ is replaced by the other color.
\end{proof}

The partition in \cref{lem:rows} depends on the entire coloring of $\widehat G$, which is unknown. 
Yet, there are only finitely many partitions of $I_{\alpha\beta}(\mathcal S)$ into pairs and singletons. If each such partition has a union $J$ of parts for which $\mathcal S^J$ is a state that we want, then we can reach $\mathcal S^J$ in any case. 
This is a finite condition, which a computer program can check.
In the example, the set $I_{\alpha\varepsilon}(\mathcal S)$ consists of the indices of the vertex bundles at $a$, $b$, $c$, and $J$ is the part that contains the index of the vertex bundle at $b$.

A \emph{test} for $\widehat G$ consists of
\begin{itemize}
\item bundles $B_1,\dots,B_m$ in $\widehat G$,
\item a set of states, which we call \emph{start states},
\item a set of states, which we call \emph{good states}, and
\item finitely many \emph{splits}, possibly none, which we define below.
\end{itemize}
The aim is to modify every coloring of $\widehat G$ whose state is a start state into one whose state is good. In the example the start states are the states with $S_a\cap S_c\ne\emptyset$, the good states are those that allow a coloring of the seven edges, and there are no splits.

A \emph{split} is a set $E$ of ordinary edges of $\widehat G$ together with two vertex bundles for each edge $uv$ in $E$, one at $u$ and one at $v$. A vertex bundle may be empty.
We cut the edges in $E$ and add the two halves of each edge to its two vertex bundles. This gives a multigraph $\widehat G_E$ with bundles, to which the definitions above also apply. Later we glue the halves again. This is useful because the states of $\widehat G_E$ also contain the colors of the edges in $E$, so they can show switches that the states of $\widehat G$ do not show. 
Namely, if an edge $uv$ in $E$ has color $\beta$ and both of its vertex bundles contain an edge of color $\alpha$ in $\widehat G$, then $uv$ and these two pendant edges form an $\alpha\beta$-chain. So we can interchange $\alpha$ and $\beta$ in these two vertex bundles alone.

Let $E$ be a split. A state $\mathcal S$ of $\widehat G$ or of $\widehat G_E$ is \emph{settled} if the following holds: if this multigraph has a coloring with the state $\mathcal S$, then $\widehat G$ has a coloring whose state is good.

\begin{lemma}\label{lem:principle}
Let $E$ be a split. 
For a state $\mathcal S$ of $\widehat G$, let $\mathcal S+E$ be the set of all states of $\widehat G_E$ that arise from $\mathcal S$ by choosing a color for each edge in $E$ and adding it to the sets of the two vertex bundles of this edge.
\begin{enumerate}[label=\textup{(S\arabic*)}]
\item Every good state is settled.
\item A state $\mathcal S$ of $\widehat G$ or of $\widehat G_E$ is settled if there are distinct colors $\alpha$ and $\beta$ such that every partition of $I_{\alpha\beta}(\mathcal S)$ into pairs and singletons has a union $J$ of parts for which $\mathcal S^J$ is settled.
\item If a state $\mathcal S$ of $\widehat G$ is settled, then all states in $\mathcal S+E$ are settled.
\item If all states in $\mathcal S+E$ are settled, then $\mathcal S$ is settled.
\end{enumerate}
\end{lemma}

\begin{proof}
(S1) is clear, and (S2) follows from \cref{lem:rows}, which also holds for $\widehat G_E$. 

(S3) Let $\mathcal S=(S_1,\dots,S_m)$ be settled, and suppose that $\widehat G_E$ has a coloring with a state $\mathcal S'\in\mathcal S+E$. 
If the halves of $k$ edges in $E$ are added to a vertex bundle $B_i$, then its set $S'_i$ in $\mathcal S'$ has $|S_i|+k$ elements.
So the $k$ colors that were added to $S_i$ are different and do not belong to $S_i$, and we can permute the colors in this bundle such that the halves of these $k$ edges have the colors chosen for them. 
Then both halves of every edge in $E$ have the same color. We glue them and obtain a coloring of $\widehat G$ with the state $\mathcal S$. As $\mathcal S$ is settled, $\widehat G$ has a coloring whose state is good.

(S4) If $\widehat G$ has a coloring with the state $\mathcal S$, then cutting the edges in $E$ yields a coloring of $\widehat G_E$ whose state belongs to $\mathcal S+E$. This state is settled, and so $\widehat G$ has a coloring whose state is good.
\end{proof}

% In the example with the edge $e$, let $J$ consist of the indices of the two vertex bundles. For $E=\{e\}$ the same state of $\widehat G_E$ arises from $\mathcal S$ by adding $\beta$ to the sets of these vertex bundles and from $\mathcal S^J$ by adding $\alpha$. So it is settled by (S3) if $\mathcal S^J$ is settled, and $\mathcal S$ is settled by (S4) if this holds for all possible colors $\beta$.

The test \emph{passes} if there is a start state and if all start states are settled by the steps (S1)--(S4). 
In this case, if $\widehat G$ has a coloring whose state is a start state, then it also has one whose state is good. The steps only use the sizes of the vertex bundles, the pairs of vertex bundles of the edges in the splits, the start states, and the good states. 
So a computer program can decide whether a test passes, and the result holds for every multigraph with the same data. 
% The data of each test are listed under its name in the supplementary files, see \cref{app:programs}.
We consider all partitions, so our tests do not depend on an embedding.

\subsection{Schemes}\label{sec:schemes}

We use the tests of \cref{sec:tools} in two ways. In \cref{sec:directschemes} we use a coloring of a graph $G'$ that precedes $G$ in the order of \cref{sec:minimality} to find a coloring of $G$. 
In \cref{sec:reading} we show that $G^\times(U)$ has an admissible coloring for a set $U$, which is a contradiction if $U$ is restorable. 

\paragraph{Tests and schemes.} For \cref{cfg:heavycut,cfg:commoncontact} we can state the tests that we need explicitly. For most configurations this is not practical: two vertex names in a configuration may actually denote the same vertex, and this changes the test. So we need a test for each possible case, and there may be many cases. We leave this to a computer program. We only give it a \emph{scheme}, which describes what we know about certain vertices and which tests are allowed. The program distinguishes the cases, and for each of them it searches a given list of tests for one that fits.
For one configuration we may need several schemes.

More precisely, a \emph{picture} consists of the names of some vertices of $G$ and of facts about them, for example rotations, faces, edges, and bounds for vertex degrees and for lengths of faces. A scheme consists of a picture and of some further input that determines which tests we may use. 
A scheme \emph{passes} if in each possible case the computer program finds such a test that only uses what is known in this case and that passes. %, see \cref{app:programs}. 

There are three kinds of schemes. We use \emph{direct schemes} for \crefrange{cfg:lowedge}{cfg:threefive}, which have only a few vertices. The other two kinds are \emph{append schemes} and \emph{removal schemes}, which we call \emph{schemes for restorable sets}. We use them for \cref{cfg:neartwo,cfg:listnear}, where the restorable set can be arbitrarily large, and to show that certain sets, such as linked sets, are restorable.
\Cref{app:programs} describes in detail how the computer programs verify tests, schemes, and case lists, and \cref{tab:schemes} gives an overview.

\subsubsection{Direct schemes}\label{sec:directschemes}

Let $W\subseteq V(G)$, and let $G'$ be a graph of maximum degree at most $6$ that contains $G-W$.
Let $Q$ be the graph formed by the edges of $G$ with an end in $W$, and let $Q'$ be the graph formed by the edges of $G'$ that are not edges of $G-W$.
In the example in \cref{sec:tools}, $W=\{x,y\}$, $Q$ has seven edges, and $ac$ is the only edge of $Q'$.

We consider tests for $\widehat G=G^\times(W)$. 
All bundles of such a test are vertex bundles at different vertices of $G-W$. 
Together they contain all halves in $\partial W$ at the vertices of $G-W$, and they may also contain some free edges. 
There has to be a bundle at each vertex of $G-W$ that lies on an edge of $Q'$.

A state \emph{admits} $Q$ or $Q'$ if this graph has a coloring in which, for every vertex $v$ with a bundle, all edges at $v$ have colors in the set of this bundle.
The start states are the states that admit $Q'$, and the good states are the states that admit $Q$.
For a graph $G'$ that arises from $G$ by deleting an edge, and for tests without splits, the next lemma is similar to a statement of Cranston and Rabern~\cite{CR}.

\begin{lemma}\label{lem:tests}
If a test of this form passes and $G'$ has a coloring, then $G$ has a coloring.
\end{lemma}
\begin{proof}
Suppose $G'$ has a coloring. 
First, color $G-W$ as in $G'$. Then the pendant edges of $\widehat G$ at a vertex $v$ of $G-W$ receive the colors that are missing at $v$ in $G-W$, and these include the colors of the edges of $Q'$ at $v$. At each vertex in $W$ we color the six pendant edges with different colors. 
As there is a start state, the bundle at $v$ has at least as many edges as there are edges of $Q'$ at $v$. 
So we can choose the coloring of $\widehat G$ such that, for every $v$, the colors of these edges occur in the bundle at $v$. Then its state is a start state.

As the test passes, $\widehat G$ also has a coloring whose state admits $Q$. We take a coloring of $Q$ as in the definition and permute the colors in each vertex bundle and at each vertex in $W$ such that both halves of every edge of $Q$ have its color. Gluing these halves yields a coloring of $G$.
\end{proof}

\paragraph{Direct schemes.} A \emph{direct scheme} consists of a picture and of one or several constructions of a set $W$ and a graph $G'$ as above from the vertices in the picture. See \cref{fig:newgraphs} in the appendix for examples. 
We allow several constructions, since one of them may not be suitable in all cases. 
So a direct scheme passes if in each possible case at least one of its constructions yields a graph $G'$ with the following two properties.
\begin{enumerate}[label=\textup{(\roman*)}]
\item The graph $G'$ is a simple planar graph of maximum degree at most $6$ that precedes $G$ in the order of \cref{sec:minimality}.
\item There is a test for $G^\times(W)$ as in \cref{lem:tests} that passes.
\end{enumerate}

If a direct scheme passes, then its picture does not occur in $G$. 
Otherwise, one of the constructions yields a graph $G'$ with these two properties. By (i) and the choice of $G$, the graph $G'$ has a coloring, and so $G$ has a coloring by (ii) and \cref{lem:tests}, a contradiction. 
So to exclude a configuration by a direct scheme that passes, we only have to verify that the facts in its picture hold for the configuration.

\paragraph{Case lists.} Which graph $G'$ is suitable often depends on the lengths of the faces near the configuration. So we may need several direct schemes for one configuration, which together cover all possible lengths. A \emph{case list} consists of
\begin{itemize}
\item a \emph{common picture}, which contains the complete rotations at some vertices,
\item a \emph{hypothesis}, which is a (possibly empty) condition on the lengths of the faces at these vertices, and
\item finitely many direct schemes, whose pictures consist of the common picture and of further conditions, mostly bounds for these lengths.
\end{itemize}
Some  direct schemes may be taken from case lists for configurations that have been excluded before.

The case list \emph{passes} if all its direct schemes pass and if a computer program verifies that they cover all possible face lengths at these vertices that satisfy the hypothesis. Here all lengths of at least $7$ are treated alike. If a case list passes, then $G$ contains no vertices for which the common picture and the hypothesis hold. Otherwise, the picture of one of the direct schemes would occur in $G$, a contradiction.

% 
% \medskip
% \Cref{app:programs} describes in detail how the computer programs verify schemes and case lists.

\subsubsection{Schemes for restorable sets}\label{sec:reading}

In this subsection $U$ is a set of $3^+$-vertices of $G$. We describe tests that yield an admissible coloring of $G^\times(U)$, that is, one with $\odd(\partial U)=\emptyset$. 
 % This is a contradiction if $U$ is restorable.

\paragraph{Tests for restorable sets.} 
For such a test we either append a $3^+$-vertex $w\notin U$ to $U$ or remove an edge $e$ from $G$. This determines a set $E_0$ of edges of $G-U$, as described below. 
Let $\widehat G$ arise from $G^\times(U)$ by cutting the edges in $E_0$. All halves of these edges have to belong to vertex bundles. 
Exactly one bundle is not a vertex bundle. We call it the \emph{last bundle}, and it consists of the edges in $\partial U$ that belong to no vertex bundle. The test may also have splits.
If all six edges at a vertex form a vertex bundle, then its set is $\mathcal C$ in every state, so we omit it from the states.

An \emph{assignment} for a state $(S_1, \ldots, S_m)$ distributes the colors in $S_i$ among the edges in $B_i$, for every vertex bundle $B_i$. Together with the set of the last bundle it determines $\odd(T)$ for every set $T$ that consists of the last bundle and of edges in vertex bundles.

\emph{The good states} are the states that have an assignment for which the two halves of each edge in $E_0$ have the same color and $\odd(\partial U)=\emptyset$. If $\widehat G$ has a coloring whose state is good, then we can permute its colors in each vertex bundle such that these two conditions hold. If we glue the halves of the edges in $E_0$, then we obtain an admissible coloring of $G^\times(U)$.

The picture of a scheme for restorable sets may also say which of its vertices belong to $U$, or that at least one of several vertices belongs to $U$. We now describe the two kinds of these schemes and their tests.

\paragraph{Appending a vertex.} 
% Let $w\notin U$ be a $3^+$-vertex. 
Given an admissible coloring of $G^\times(U\cup\{w\})$, we want to obtain an admissible coloring of $G^\times(U)$.
\begin{itemize}
\item \emph{The set $E_0$} consists of the edges of $G$ between $w$ and vertices outside $U$. So $\widehat G=G^\times(U\cup\{w\})$.
\item \emph{The vertex bundles}: the six edges at $w$ form a vertex bundle. We may also choose a vertex $u_0\in U$, and then the six edges at $u_0$ form another one. The other vertex bundles are at vertices outside $U\cup\{w\}$.
\item \emph{The start states} are the states that have an assignment with $\odd(\partial(U\cup\{w\}))=\emptyset$.
\end{itemize}
The state of every admissible coloring of $\widehat G$ is a start state. So if there is such a coloring and the test passes, then $G^\times(U)$ has an admissible coloring as well. If all neighbors of $w$ belong to $U$, then $E_0=\emptyset$, all start states are good, and we need no test.

An \emph{append scheme} consists of a picture, which contains $w$ and all its neighbors, and of a number $k$. If $k=0$, then its tests use no vertex $u_0$, and otherwise they use one with $\df(u_0)=k$. Suppose that the scheme passes, that its picture holds for a set $U$, and that $k=0$ or $k=\df(u_0)$ for some $u_0\in U$. Then $G^\times(U)$ has an admissible coloring if $G^\times(U\cup\{w\})$ has one. In particular, if $U$ is restorable, then so is $U\cup\{w\}$.

\paragraph{Removing an edge.} Let $e$ be an edge of $G$. We want to obtain an admissible coloring of $G^\times(U)$ from a coloring of $G-e$, which exists by the choice of $G$.
\begin{itemize}
\item \emph{The set $E_0$} is $\{e\}$ if no end of $e$ belongs to $U$, and $\emptyset$ otherwise. In both cases the halves of $e$ are pendant edges of $\widehat G$.
\item \emph{The vertex bundles}: one of the halves of $e$ has to belong to a vertex bundle, and we denote it by $e'$.
\item \emph{The start states} are the states that have an assignment that satisfies the two conditions for good states after the color of $e'$ has been replaced by a suitable color.
\end{itemize}
The coloring of $G-e$ yields a coloring of $\widehat G$ in which the halves of $e$ and the free edges at each vertex of $G$ have the colors that are missing there in $G-e$. Its state is a start state. Indeed, if we replace the color of $e'$ by the color of the other half of $e$, then the two halves of every edge that is cut have the same color. 
So if the test passes, then $G^\times(U)$ has an admissible coloring. If $U$ is restorable, then $G$ has a coloring, which is a contradiction.

A \emph{removal scheme} consists of a picture and of one or several values of $\df(U)$. In its tests the six edges at each $5^-$-vertex in $U$ form a vertex bundle, and the other vertex bundles are at vertices outside $U$. The deficiencies of these $5^-$-vertices form a list with the sum $\df(U)$, and in each case we need a test for every possible list. The test determines the edge $e$, the vertex bundles, and the splits, so they may depend on the case and on this list.
Cases in which \cref{cfg:heavycut} occurs for $U$ are omitted, since we exclude this configuration without such schemes. If the scheme passes, then its picture does not hold for any restorable set $U$ with one of these values of $\df(U)$.
So to exclude a configuration, we only have to show that the picture of one of our schemes holds whenever the configuration occurs.

\subsection{Vertices near a restorable set}\label{sec:nearset}

% We exclude \crefrange{cfg:heavycut}{cfg:listnear}. In all cases we remove an edge near the restorable set $U$.

\begin{claim}\label{clm:heavycut}
\Cref{cfg:heavycut} is reducible.
\end{claim}
\begin{proof}
Suppose that a restorable set $U$ and a vertex $z\in N[U]$ form \cref{cfg:heavycut}.
Since $d(z)\geq 2$, we have $\df(z)\leq 4$.
There is a half $e'\in\partial U$ at $z$, and we remove the edge $e$ of $G$ of which $e'$ is a half. We use a test without splits as in \cref{sec:reading}. One vertex bundle consists of $e'$ and the $\df(z)$ free edges at $z$. The others are $5-\df(z)$ disjoint pairs of a half in $\partial U$ and a free edge at the same vertex $v\ne z$. They exist  by \cref{cfg:heavycut}, since there are $\mu_U(v)$ such pairs at each vertex $v$.

The test only depends on $\df(z)$, so there are five tests, one for each of the values $0,\dots,4$. All of them pass. So $G^\times(U)$ has an admissible coloring, a contradiction.
\end{proof}

\begin{corollary}\label{cor:heavycut}
Every restorable set $U$ satisfies $\sum_{v\in V(G)}\mu_U(v)\le4$ and hence $\df(U)\le4$, and every $v\in N(U)$ satisfies
\begin{equation}\label{eq:heavycut}
\df(v)+\df(U)\le4.
\end{equation}
\end{corollary}
\begin{proof}
Since $\mu_U(v)=\df(v)$ for every $v\in U$, \cref{clm:heavycut} for a vertex $z\in U$ yields $\sum_{v\in V(G)}\mu_U(v)\le4$, and so $\df(U)\le4$. For $z\in N(U)$ it yields $\df(z)+\df(U)\le\df(z)+\sum_{v\ne z}\mu_U(v)\le4$.
\end{proof}

For the next two claims we use removal schemes. Besides the paths, edges, and cycles that we name in the proofs, their pictures contain the vertex degrees and the facts that certain vertices are different and that they belong to $U$ or not. We denote vertices of $U$ by $u$, $u'$, $u''$, and they may coincide. By \cref{cor:heavycut} we have $\df(U)\le4$ for every restorable set $U$.

\begin{claim}\label{clm:neartwo}
\Cref{cfg:neartwo} is reducible.
\end{claim}
\begin{proof}
Suppose that a restorable set $U$ and a 2-vertex $x\notin U$ form \cref{cfg:neartwo}. We use six removal schemes.
\begin{itemize}
\item \emph{\cfgp{neartwo}{a}.} 
Consider a shortest path between $U$ and $x$, which has at most two edges if $\df(U)=1$, and at most three edges if $\df(U)\ge2$. 
Each of these two cases has one scheme, whose picture consists of the path.
\item \emph{\cfgp{neartwo}{b}.} By (a) we have $\df(U)=0$. Let $a$ and $b$ be the neighbors of $x$. There is a vertex $y\notin U\cup\{x\}$ with an edge $u'y$ and $d(y)\le5$, or with a path $u'py$ and $d(y)=2$, where $p\notin U$. 

If $x\in N(U)$, then the edge $u'y$ is impossible by \cref{clm:heavycut}, since $\df(x)+\mu_U(y)\ge4+1$. 
So there are an edge $ux$ and a path $u'py$, and they form the picture of one scheme. 

Otherwise $a$ and $b$ are adjacent and do not belong to $U$, and by symmetry we may assume that $a$ has a neighbor $u$ in $U$. There is one scheme for the path $u'py$ and one for the edge $u'y$. Its picture consists of this path or edge, the 3-cycle $xab$, and the edge $ua$.
\item \emph{\cfgp{neartwo}{c}.} By (a) we have $\df(U)=0$. There are edges $ua$ and $u'b$, and by (b) there is a path $u''pqy$ with $p,q,y\notin U$ to a 2-vertex $y\ne x$. The picture of the scheme consists of them and of the 3-cycle $xab$.
\end{itemize}
All six schemes pass, a contradiction.
\end{proof}

\begin{claim}\label{clm:listnear}
\Cref{cfg:listnear} is reducible.
\end{claim}
\begin{proof}
Suppose that a restorable set $U$ and a path $usy$ form \cref{cfg:listnear}. Then $\df(U)\in\{3,4\}$. Moreover, there is a 3-cycle $syt$ or a 4-cycle $syth$, or there are two 3-cycles $usa$ and $usb$. Here $t$, $h$, $a$, and $b$ may belong to $U$. There is one removal scheme for a cycle through $sy$ and one for the two cycles through $us$, and its picture consists of the path and of these cycles. Both schemes pass, a contradiction.
\end{proof}

\subsection{Linked sets}\label{sec:lists}

% We show that all linked sets are restorable, and we exclude \crefrange{cfg:commoncontact}{cfg:listpair}.

% \subsubsection{Linked sets are restorable}\label{sec:links}

\begin{theorem}\label{thm:lists}
Every linked set is restorable.
\end{theorem}

\begin{proof}
Let $U$ be linked. As we have seen in \cref{sec:defrestorable}, every single vertex of $U$ is restorable. We start with a vertex $v_1$ of the largest degree in $U$ and append the other vertices along links. So let $v_1,\dots,v_n$ be an ordering of $U$ such that every $v_i$ with $i\ge2$ is joined to an earlier vertex by a link, and let $U_i=\{v_1,\dots,v_i\}$. For $i\ge2$ we show by append schemes for $U_{i-1}$ and $w=v_i$ that $U_i$ is restorable if $U_{i-1}$ is restorable.

Let $v=v_i$, let $u\in U_{i-1}$ be a vertex such that $uv$ is a link, and let $a$ and $b$ be as in \cref{fig:link}(b). The picture consists of the faces of the link, of the rotation at $v$, and of the rotation at $u$. If $d(u)\ge5$, then it contains only a part of the rotation at $u$, namely $v$, the two neighbors before $v$, and the two neighbors after $v$. By symmetry we may assume that the exception in the definition of a link, if there is one, is the face across $va$ or the face across $ua$. About $U_{i-1}$ the picture says that it contains $u$ and, if $d(u)\le4<d(v)$, that it also contains another neighbor of $u$. This is true, since otherwise $U_{i-1}=\{u\}$, as links connect $U_{i-1}$, and hence $u=v_1$, contrary to the choice of $v_1$.

By \cref{lem:adjacency}(a) we have $d(u)+d(v)\ge8$. For each $d(v)\in\{3,4,5,6\}$ and each of the cases $d(u)=3$, $d(u)=4$, and $d(u)\ge5$ that this allows there are two schemes, one for each of these two faces.
All of them pass.
We have $k=\df(u)=2$ if $d(u)=d(v)=4$, and $k=0$ otherwise.
\end{proof}

For the next three configurations we also permute the colors at the vertices of $U$. Let $\partial^+U$ consist of the edges in $\partial U$ and of the free edges at the vertices of $U$. 

\begin{lemma}\label{lem:sigma}
Let $U$ be a set of $3^+$-vertices with $\df(U)\le4$, and let $O=\odd(\partial^+U)$ for a coloring of $G^\times(U)$. If $|O|\le\df(U)$, then $G^\times(U)$ has an admissible coloring, unless $|O|<\df(U)$ and $U$ contains only one $5^-$-vertex, or $O=\emptyset$ and $U$ contains a 3-vertex.
\end{lemma}

\begin{proof}
It suffices to find a set $A_u$ of $\df(u)$ colors for each $u\in U$ such that $O$ consists of the colors that appear in an odd number of these sets. Then we permute the colors at each $u\in U$ such that the free edges at $u$ have the colors in $A_u$. This does not change $O$, since all edges at $u$ are pendant and belong to $\partial^+U$. Now every color occurs an even number of times in $\partial U$, so the coloring is admissible.

As $|\partial U|$ is even, $|O|$ has the same parity as $\df(U)$. If $|O|=\df(U)$, then we choose disjoint subsets of $O$. If $|O|=\df(U)-2$, then we put one color outside $O$ into the sets of two $5^-$-vertices and use every color in $O$ once. Otherwise $O=\emptyset$ and $\df(U)=4$. Then the positive deficiencies in $U$ are $2,2$ or $2,1,1$ or $1,1,1,1$, and we use each of two colors twice.
\end{proof}

\begin{claim}\label{clm:commoncontact}
\Cref{cfg:commoncontact} is reducible.
\end{claim}
\begin{proof}
Suppose that $U_1$, $U_2$, $t$, $u_i$, and $s_i$ form \cref{cfg:commoncontact}. For $i=1,2$ let $\partial U_i$ and $\partial^+U_i$ consist of those pendant edges of $G^\times(U_1\cup U_2)$ that belong to the sets with these names in $G^\times(U_i)$, and for a coloring of $G^\times(U_1\cup U_2)$ let $k_i=|\odd(\partial^+U_i)|$.

\emph{There is no coloring with $k_1,k_2\in\{2,3,4\}$.} Suppose that there is one. By \cref{cor:heavycut} we have $\df(U_i)\in\{3,4\}$, and $k_i$ has the parity of $\df(U_i)$, since $|\partial U_i|$ is even. So $k_i=\df(U_i)$, or $k_i=2$ and $\df(U_i)=4$, and then $U_i$ contains at least two $5^-$-vertices. Hence we can permute the colors at the vertices of $U_1\cup U_2$ as in the proof of \cref{lem:sigma} and obtain a coloring with $\odd(\partial U_1)=\odd(\partial U_2)=\emptyset$. Now we put back the edges at $U_1$, while the edges at $U_2$ remain cut. Let $v_1,\dots,v_n$ be an ordering of $U_1$ as in the proof of \cref{thm:lists}, where we use only those links whose faces contain no vertex of $U_2$. All vertices with a name in the append schemes of that proof lie on the faces of the links or are neighbors of vertices in $U_1$, so none of them belongs to $U_2$. Hence the tests of these schemes still pass if we add $\partial U_2$ as a further bundle. Its set is always $\emptyset$, since switches never change an empty set. For $i=n,\dots,2$ they turn a coloring with $\odd(\partial\{v_1,\dots,v_i\})=\emptyset$ into one with $\odd(\partial\{v_1,\dots,v_{i-1}\})=\emptyset$, and finally we put back the edges at $v_1$ as in \cref{sec:defrestorable}. This yields an admissible coloring of $G^\times(U_2)$, contrary to \cref{thm:lists}.

\emph{There is a coloring with $k_1,k_2\in\{2,3,4\}$.} The graph $G-U_1-U_2$ has a coloring, and hence $\widehat G=G^\times(U_1\cup U_2)$ has one. We change it by a test that uses two edges of each set $\partial U_i$. The first one is the half of $tu_i$ at $t$. If $s_i\in U_i$, then the second one is the half of $ts_i$ at $t$. Otherwise it is the half of $s_iu_i$ at $s_i$, and $ts_i$ is an edge of $G-U_1-U_2$, since no edge joins $U_1$ and $U_2$. The test for $\widehat G$ consists of the following parts.
\begin{itemize}
\item \emph{The vertex bundles.} Those of the four edges that are at $t$ form a vertex bundle. For each $i$ with $s_i\notin U_i$ the edge at $s_i$ forms another vertex bundle.
\item \emph{The other bundles.} For $i=1,2$ the other edges in $\partial^+U_i$ form a bundle, which is not a vertex bundle.
\item \emph{The start states.} All states are start states.
\item \emph{The good states.} A state is good if it has an assignment with $k_1,k_2\in\{2,3,4\}$.
\item \emph{The splits.} For each $i$ with $s_i\notin U_i$ the edge $ts_i$ forms a split with the vertex bundles at $t$ and $s_i$.
\end{itemize}
As $U_1$ and $U_2$ play the same role, the test only depends on the number of indices $i$ with $s_i\in U_i$. So there are three tests, one for each of the numbers $0$, $1$, $2$. All of them pass. So $\widehat G$ has a coloring whose state is good, and we can permute the colors in its vertex bundles such that $k_1,k_2\in\{2,3,4\}$, a contradiction.
\end{proof}

By the next lemma we can often add a 4- or 5-vertex to a restorable set even if it lies on $5^+$-faces.

\begin{lemma}\label{lem:add}
Let $U$ be a restorable set that contains a $5^-$-vertex. Let $t\notin U$ be a 4- or 5-vertex with a neighbor $h\in U$ such that $d(h)\ge4$. Suppose that $hts$ is a 3-face and that the faces across $ht$, $hs$, and $ts$ are $4^-$-faces. Then $U\cup\{t\}$ is restorable.
\end{lemma}

\begin{proof}
Let $u_0\in U$ be a $5^-$-vertex, and let $k=\df(u_0)$. By \cref{eq:heavycut} we have $k+\df(t)\le4$. For $d\in\{4,5\}$ and $1\le k\le d-2$ there is an append scheme for $w=t$ and $k$. Its picture contains the rotation at the vertex $t$ of degree $d$, three consecutive neighbors $t$, $s$, and $g$ of $h$, the bound $d(h)\ge4$, the 3-face $hts$, and the three $4^-$-faces. Here $h\in U$. The five schemes pass.
\end{proof}

\subsubsection{Replacing vertices of a restorable set}\label{sec:replace}

For the next two claims we use the following method. Let $U$ be a restorable set. By \cref{cor:heavycut} we have $\df(U)\le4$. We choose a set $D\subseteq U$ of one or two facial vertices, delete it, and draw new edges without crossings in the face that arises. Each new edge joins two neighbors of a deleted vertex $v$ that are not consecutive at $v$ or between which there is a $4^+$-face at $v$. Such neighbors are not adjacent in $G$. So the new graph $G'$ is simple if the new edges are different from one another. We choose the new edges such that every vertex $z\notin U$ lies on at most as many new edges as it has neighbors in $D$ and every vertex in $U\setminus D$ has degree at most $6$ in $G'$. Then $G'$ has a coloring, since it has fewer vertices than $G$.

From this coloring we obtain a coloring of $G^\times(U)$. Every edge of $G-D$ keeps its color, and so do both halves if it is cut. At each vertex in $D$ the six edges receive different colors. At every other vertex $z$ of $G$ the remaining pendant edges receive the colors that are missing at $z$ in $G-D$. These include the colors of the new edges at $z$, and by the choice of the new edges we can give them to edges in $\partial^+U$. Let $T$ be the set of those edges in $\partial^+U$ at vertices $z$ of $G-D$ whose color does not occur in $G'$ at $z$. The other edges in $\partial^+U$ at vertices of $G-D$ form pairs of the same color, one for each edge of $G-D$ that is cut and one for each new edge. So we obtain $T$ if we take the halves at vertices of $G-D$ of the edges between $D$ and $V(G)\setminus D$ and the free edges at the vertices in $U\setminus D$ and omit two edges for each new edge, one at each of its ends. At each vertex in $D$ every color occurs once. Hence $\odd(\partial^+U)$ is $\mathcal C\setminus\odd(T)$ if $|D|=1$ and $\odd(T)$ if $|D|=2$. Since $U$ is restorable, we obtain a contradiction if we choose $D$ and the new edges such that \cref{lem:sigma} yields an admissible coloring.

\begin{claim}\label{clm:listfive}
\Cref{cfg:listfive} is reducible.
\end{claim}
\begin{proof}
Suppose that a restorable set $U$ forms \cref{cfg:listfive}. Let $y$ be a 3-vertex in $U$, and let $v=(a_0,a_1,a_2,a_3,a_4)$ be a facial 5-vertex in $U$, where the face at $v$ between $a_0$ and $a_1$ is a $4^+$-face. Since $\df(U)\le4$, all other vertices of $U$ have degree 6, and $\df(U)=4$. We take $D=\{v\}$ and add the edges $a_0a_1$ and $a_2a_4$, which have no common end. Before we omit edges there is one half at each $a_i$, and there are three free edges at $y$. So $T$ consists of an edge at $a_3$ and three other edges, which are edges at $y$ and so have different colors. Hence $|\odd(T)|$ is $2$ or $4$, and so is $|\odd(\partial^+U)|=6-|\odd(T)|$, contrary to \cref{lem:sigma}.
\end{proof}

\begin{claim}\label{clm:listpair}
\Cref{cfg:listpair} is reducible.
\end{claim}
\begin{proof}
Suppose that a restorable set $U$ and two vertices $u_1$ and $u_2$ form \cref{cfg:listpair}. We write $u_1=(u_2,a,p,q,r,b)$ and $u_2=(u_1,b,c,d,a)$, where $c$ is omitted if $d(u_2)=4$. As $u_2$ is facial, the vertices $p$, $q$, and $r$ are not neighbors of $u_2$. We take $D=\{u_1,u_2\}$. After the deletion the other vertices lie on the boundary of the new face in the cyclic order $a,p,q,r,b,c,d$. We add the following edges.
\begin{enumerate}[label=\textup{(\alph*)}]
\item By symmetry the face at $u_2$ between $d$ and $a$ is a $4^+$-face. We add $ad$, $bp$, $bq$, and, if $d(u_2)=5$, $ac$.
\item We add $ab$ and the two edges that join $s$ to the vertices that are neither equal nor consecutive to $s$ in the cyclic order $a,p,q,r,b$. If $d(u_2)=5$, then by symmetry $s\in\{a,p\}$, and we also add $bd$ if $s=a$ and $ac$ if $s=p$.
\end{enumerate}
Every vertex lies on at most as many new edges as it has neighbors in $\{u_1,u_2\}$, except that for $s$ in (b) the difference is $1$. But $s$ belongs to $U$, and its degree in $G'$ is at most $d(s)+1\le6$. There are $d(u_2)+4$ edges of $G$ between $\{u_1,u_2\}$ and other vertices, $\df(U)-\df(u_2)$ free edges at the vertices in $U\setminus\{u_1,u_2\}$, and $d(u_2)-1$ new edges. So $|\odd(T)|\le|T|=(d(u_2)+4)+(\df(U)-\df(u_2))-2(d(u_2)-1)=\df(U)$. This contradicts \cref{lem:sigma}. Indeed, $U$ contains at least two $5^-$-vertices, but no 3-vertex.
\end{proof}

\subsection{Edges between vertices of degree 3, 4, 5}\label{sec:lowedges}

\begin{claim}\label{clm:lowedge}
\Cref{cfg:lowedge} is reducible.
\end{claim}
\begin{proof}
Suppose that $x$ and $y$ form \cref{cfg:lowedge}. We use four case lists and two direct schemes.
\begin{itemize}
\item \emph{\cfgp{lowedge}{a}, \cfgp{lowedge}{b}, and \cfgp{lowedge}{c} if $x$ is not a center.} The degrees of $x$ and $y$ are $4,4$ in (a), $4,5$ or $5,5$ in (b), and $3,5$ in (c). Each of these four cases has one case list. Its common picture consists of the rotations at $x$ and $y$ and of the fact that $x$ and $y$ are facial. Its hypothesis is the condition on the lengths of the faces in (a), (b), or (c), and in (c) also that $x$ lies on a $4^+$-face. 

For example, let $x=(y,x_1,x_2,x_3)$ and $y=(x,y_1,y_2,y_3,y_4)$. Then the boundaries of the two faces at $xy$ contain the paths $x_3xyy_1$ and $x_1xyy_4$, and $x_3=y_1$ or $x_1=y_4$ if the face is a 3-face. So $w$ is $x_1$ or $x_3$ in (b). If $w=x_1$, then the faces across $xw$ and $yw$ are the faces at $x$ between $x_1$ and $x_2$ and at $y$ between $y_3$ and $y_4$.

In all schemes of these case lists $W=\{x,y\}$. In some of them we delete $x$ and possibly $y$, and join neighbors of the deleted vertices by new edges. In the others we replace one or two edges $xu$ by $yu$, which can be drawn along the path $uxy$. In these cases $G'$ has as many vertices and edges as $G$, and it has either more 2-vertices, or as many 2-vertices and more 3-vertices.
\item \emph{\cfgp{lowedge}{c} if $x$ is a center.} By \cref{lem:adjacency} the neighbors of $x$ different from $y$ are 6-vertices. This case has one scheme, whose picture consists of the rotations at $x$ and its neighbors. For all new graphs we delete $x$ and its neighbors. 
\item \emph{\cfgp{lowedge}{d}.} We write $x=(y,w,x_1,x_2,x_3)$ and $y=(x,w,z,y_1,y_2)$. There is a 3-face $wzg$ across $wz$ from $ywz$, and $g\ne y$, since otherwise both faces at $wz$ would have the same boundary. This case has one scheme, whose picture consists of the two rotations, the fact that $x$ and $y$ are facial, the 3-faces at $x$ and $y$, and the 3-face $wzg$ with $g\ne y$. We delete $x$ and $y$ and add $wx_2$, $wx_3$, and $zy_2$.
\end{itemize}
All four case lists and both schemes pass, a contradiction.
\end{proof}

\subsection{Facial 3- and 4-vertices}\label{sec:smallvertices}

\begin{claim}\label{clm:units}
\Cref{cfg:units} is reducible.
\end{claim}
\begin{proof}
Suppose that $z$ forms \cref{cfg:units}. We use nine case lists.
\begin{itemize}
\item \emph{\cfgp{units}{a}.} By \cref{lem:adjacency} at most one neighbor of a 3-vertex is a 5-vertex, and all others are 6-vertices. At least two neighbors of a 4-vertex are 6-vertices, and at least three if one of its neighbors is a 4-vertex. So up to symmetry there are seven possibilities for the degrees of $z$ and its neighbors, two for $d(z)=3$ and five for $d(z)=4$. Each of them has one case list. 

Its common picture consists of the fact that $z$ and its neighbors are facial, of the rotation $z=(a,b,c)$ or $z=(a,b,c,d)$, and of a rotation $v=(z,v_1,\dots,v_{d(v)-1})$ for every neighbor $v$ of $z$. Since the faces between different pairs of consecutive neighbors of a vertex are different, the lengths of the faces at $z$ and at its neighbors determine the number $\tau(z)$. The hypothesis consists of the conditions on these lengths in \cfgp{units}{a}. Some of these case lists also use schemes for \cref{cfg:lowedge}.
\item \emph{\cfgp{units}{b}.} This case has one case list. Its common picture consists of the rotations at $z$ and $v$ and of the facts that $z$ and $v$ are facial and that $z$ lies only on 3-faces. Its hypothesis says that $v$ lies on one 4-face and otherwise only on 3-faces.
\item \emph{\cfgp{units}{c}.} We write $x$ instead of $z$. By \cref{lem:adjacency}(a) and \cfgp{lowedge}{c} the rim vertices are 6-vertices, and we write
\begin{equation}\label{eq:rimnames}
x=(a,b,c),\quad a=(x,c,p,q,r,b),\quad b=(x,a,r',s,t,c),\quad c=(x,b,t',u,p',a).
\end{equation}
The faces across $ab$, $bc$, and $ca$ from $x$ contain the paths $rabr'$, $tbct'$ and $p'cap$, respectively. So $r=r'$, $t=t'$ or $p=p'$ if the corresponding face is a 3-face. 

This case has one case list. Its common picture consists of these rotations and of the facts that $x$ is a center and that $abc$ is the only separating 3-cycle through $a$, $b$, or $c$. Its hypothesis consists of the other conditions in \cfgp{units}{c}, and the lengths of the faces at these vertices determine the numbers in them. In all its schemes we delete $x$, $a$, $b$ and $c$.
\end{itemize}
All nine case lists pass, a contradiction.
\end{proof}

\begin{claim}\label{clm:fourpair}
\Cref{cfg:fourpair} is reducible.
\end{claim}
\begin{proof}
Suppose that $x$, $y$ and $z$ form \cref{cfg:fourpair}. The vertices $y$ and $z$ are not adjacent. Otherwise the 3-cycle $xyz$ bounds a face, and $yz$ is an edge as in \cfgp{lowedge}{a}. We write $y=(x,y_1,y_2,y_3)$ and $z=(x,z_1,z_2,z_3)$. We can interchange $y_1$ and $y_3$, $z_1$ and $z_3$, and $y$ and $z$ together with their neighbors. So by the definition of close vertices we have one of the following three cases.
\begin{itemize}
\item All faces at $xy$ and $xz$ are $4^-$-faces, and $xyy_1$ is a 3-face. 
\item Both faces at $xy$ are $4^-$-faces, $xzz_1$ is a 3-face, and the faces across $xz_1$ and $zz_1$ from it are $4^-$-faces. 
\item There are 3-faces $xyy_1$ and $xzz_1$, and the faces across $xy_1$, $yy_1$, $xz_1$ and $zz_1$ from them are $4^-$-faces.
\end{itemize}
Each of these cases has one direct scheme. Its picture consists of the rotations at $y$ and $z$, of these faces, and of the facts that $y$ and $z$ are different, facial and not adjacent. In the last two cases the face across $xz_1$ from $xzz_1$ contains a neighbor $g\ne x$ of $z_1$, and the picture also says that $g\ne z$. This is true, since otherwise both faces at $xz_1$ would contain the path $xz_1z$, and $z_1$ would be a 2-vertex, contrary to \cref{lem:adjacency}(a). In the last case the same applies to $y_1$ and $y$. We delete $y$ and $z$ and add either $xy_2$ and $z_1z_3$ or $xz_2$ and $y_1y_3$.

All three schemes pass, a contradiction.
\end{proof}

\begin{claim}\label{clm:threefive}
\Cref{cfg:threefive} is reducible.
\end{claim}
\begin{proof}
Suppose that $x$ and $b$ form \cref{cfg:threefive}, and let $x=(a,b,c)$. Since $b$ lies only on 3-faces, $xab$ and $xbc$ are 3-faces. A 3-cycle through $x$ contains only two of the neighbors of $x$, so it is not separating by the hypothesis. Hence $x$ is facial, and by \cfgp{lowedge}{c} the facial 5-neighbor of $b$ is neither $a$ nor $c$. It gives $k\ge1$ in \cref{lem:adjacency} for the edge $bx$, and so $a$, $b$ and $c$ are 6-vertices. As $b$ lies only on 3-faces, we can write
\[
a=(x,c',p,q,r,b),\quad b=(x,a,r,s,t,c),\quad c=(x,b,t,u,p',a'),
\]
where $c'=c$ and $a'=a$ if $x$ is a center. By symmetry $s$ or $t$ is a facial 5-vertex. We use two case lists and one direct scheme.
\begin{itemize}
\item \emph{The case $d(s)=5$.} This case has one case list. Its common picture consists of these rotations and of the facts that $d(s)=5$, that $x$ is facial, that no 3-cycle through $a$, $b$, or $c$ except possibly $abc$ is separating, and that $b$ lies only on 3-faces. Its hypothesis is empty. 
\item \emph{The case that $d(t)=5$ and that $a$, $c$ or $t$ lies on a $4^+$-face.} This case has one case list. In its common picture the condition $d(s)=5$ is replaced by the rotation $t=(c,b,s,m,n)$ and the fact that $t$ is facial. Its hypothesis says that $a$, $c$ or $t$ lies on a $4^+$-face. 
\item \emph{The case that $d(t)=5$ and that $a$, $c$ and $t$ lie only on 3-faces.} Then $x$ is a center, $p=p'$ and $n=u$. The vertex $t$ gives $k\ge1$ in \cref{lem:adjacency} for the edge $cx$, and so the other neighbors $p$ and $u$ of $c$ are 6-vertices. As $apq$, $cpu$ and $tum$ are faces, we can write $p=(a,c,u,j,i,q)$ and $u=(p,c,t,m,e,h)$. This case has one scheme, whose picture consists of the rotations at these seven vertices and of the facts that we have mentioned. For all new graphs we delete these seven vertices.
\end{itemize}
If $x$ is a center and the face across $ca$ is a $4^+$-face, then both case lists use schemes for \cfgp{units}{c}. The two case lists and the scheme pass, a contradiction.
\end{proof}

%%%%%%%%%%%%%%%%%%%%%
%%%%%%%%%%%%%%%%%%%%%
%%%%%%%%%%%%%%%%%%%%%
%%%%%%%%%%%%%%%%%%%%%
%%%%%%%%%%%%%%%%%%%%%
%%%%%%%%%%%%%%%%%%%%%

\section{Discharging}\label{sec:discharging}

As mentioned in the introduction, we do discharging on a certain region. 
We first reduce the graph $G$ into $\Gred$, and then find the region.

% In this section we prove \cref{thm:main} for maximum degree $6$. We use that the configurations in \cref{sec:reducible} do not occur in $G$. By \cref{thm:lists} every linked set is restorable, so those with a restorable set do not occur with a linked set either.

% \subsection{The reduced graph and the region}\label{sec:region}

\paragraph{The reduced graph.}
The \emph{reduced graph} $\Gred$ is obtained from $G$ by deleting every 2-vertex $x$ and, if its neighbors $y$ and $z$ are not adjacent, by adding the edge $yz$ in place of the path $yxz$. By \cref{lem:adjacency}(b) the neighbors of 2-vertices are 6-vertices, and different 2-vertices have no common neighbors. The graph $\Gred$ is simple, plane, and 2-connected. 

A $k$-vertex is always a vertex of degree $k$ in $G$, and $d(v)$, $\df(v)$, and the notions of facial vertices, centers, and rims also refer to $G$. 
We write $\dred(v)$ for the degree of $v$ in $\Gred$. 
% So $\dred(v)=5$ if $v$ is a neighbor of a 2-vertex whose neighbors are adjacent in $G$, and $\dred(v)=d(v)$ for all other vertices $v$ of $\Gred$.
% , since the neighbors of every 2-vertex that is deleted without adding an edge are adjacent.

% A $k$-vertex is always a vertex of degree $k$ in $G$, and $d(v)$, $\df(v)$, and the notions of facial vertices, centers, rims, and neighbors of 2-vertices also refer to $G$. We write $\dred(v)$ for the degree of $v$ in $\Gred$. This is $5$ if $v$ is a neighbor of a 2-vertex whose neighbors are adjacent in $G$, and $d(v)$ for all other vertices $v$ of $\Gred$.

\begin{lemma}\label{lem:reduced}
\begin{enumerate}[label=\textup{(\alph*)}]
\item Every face $f\in F(\Gred)$ obtained from a face $f'\in F(G)$ by replacing each path $yxz$ on the boundary of $f'$ by the edge $yz$ where $x$ is a 2-vertex, satisfies $|f'|\ge|f|$. 
Moreover, $f'=f$, unless $f$ contains an edge between two neighbors of a 2-vertex.

\item If $v$ is a $3^+$-vertex with $\dist(v,x)\ge3$ for every 2-vertex $x$, then $G$ and $\Gred$ have the same 3-faces and the same 4-faces at $v$, and the other faces at $v$ are $5^+$-faces in both graphs. 
In particular, this holds for every 3-, 4-, or 5-vertex, every rim vertex, and every neighbor of a 3- or 4-vertex.
\item Let $f$ be a face of $\Gred$ that is not a face of $G$. Then $|f|\ge7$ if $f$ contains a 3-vertex, and $|f|\ge6$ if $f$ contains a rim edge.
\end{enumerate}
\end{lemma}
\begin{proof}
(a) This follows from the definition of $\Gred$, since every 2-vertex $x$ with adjacent neighbors $y$ and $z$ lies on the 3-face $xyz$ by the choice of the embedding in \cref{sec:minimality}.

(b) Suppose that a $4^-$-face of $\Gred$ at $v$ is not a face of $G$. Then by (a) it contains both neighbors of a 2-vertex $x$. Every vertex of this face is equal or adjacent to one of them, and so $\dist(v,x)\le2$, a contradiction. Conversely, a $4^-$-face of $G$ at $v$ contains no 2-vertex, since its vertices have distance at most $2$ from $v$. So it is also a face of $\Gred$. The last statement follows from \cref{cor:near}(a).

(c) Let $q\ge1$ be the number of 2-vertices on the face $f'$ in (a). So $|f|=|f'|-q$.
By \cref{cor:near}(a), a 2-vertex has distance at least $4$ from every other 2-vertex and from every 3-vertex, and at least $3$ from every rim vertex. 
Hence $|f'|\ge4(q-1)+2\cdot4$ if $f$ contains a $3$-vertex , and $|f'|\ge4(q-1)+2\cdot3+1$ if $f$ contains a rim edge. 
So $|f|\ge7$ and $|f|\ge6$, respectively.
\end{proof}

\paragraph{The region.}
We choose a part of $\Gred$ in which almost every 3-cycle bounds a face. 
By \cref{lem:adjacency} every vertex with a 3-neighbor has at least four 6-neighbors. So if we delete all 3-vertices from $\Gred$, then every other vertex still has degree at least $4$. 
By Euler's formula, a plane graph with $n\ge3$ vertices and no 3-cycle has at most $2n-4$ edges. So $\Gred$ has a 3-cycle. Moreover, $G$ has a 6-vertex, which has at least five neighbors in $\Gred$. So $\Gred$ has at least six vertices, and every 3-cycle of $\Gred$ has at least two vertices on one of its sides.

Let $B=b_1b_2b_3$ be a 3-cycle of $\Gred$ with a side that contains at least two vertices and, subject to this, as few vertices as possible.
Without loss of generality, assume that this side is the interior of $B$.

The \emph{region} consists of $B$ and its interior, and $R$ is the subgraph of $\Gred$ formed by the vertices and edges in the region. So $R$ is connected, and its outer face is bounded by $B$. Its other faces are faces of $\Gred$, and we call them the faces of the region. A vertex of $R$ is \emph{off $B$} if it does not belong to $V(B)$. It has the same neighbors and the same incident faces in $R$ as in $\Gred$. By the choice of $B$ every 3-cycle $T\ne B$ of $R$ has the following property.
\begin{equation}\label{eq:threecycles}
\begin{minipage}{.84\linewidth}
The interior of $T$ is a 3-face, or it contains exactly one vertex, and this vertex is a center with the rim $T$.
\end{minipage}
\end{equation}
Indeed, $T$ contains a vertex off $B$. So the interior of $T$ contains fewer vertices than the interior of $B$, and hence at most one. If it contains one, then this vertex has degree at least $3$ in $\Gred$. So it is a 3-vertex that is joined to all vertices of $T$, and it is a center by \cref{lem:reduced}(b).

\begin{lemma}\label{lem:facial}
Let $v$ be a vertex of $R$ off $B$ with $\dist(x,v)\ge3$ for every 2-vertex $x$. Then every separating 3-cycle of $G$ through $v$ is a rim. In particular, a vertex of $R$ off $B$ is facial if it is a $5^-$-vertex, a neighbor of a 4-vertex, or a neighbor of a 3-vertex that is not a center.
\end{lemma}

\begin{proof}
Let $T$ be a 3-cycle of $G$ through $v$ that is not a rim. Then $T$ contains no 2-vertex. So $T$ is a 3-cycle of $R$, and $T\ne B$, since $v$ is off $B$. Hence $T$ bounds a 3-face of $\Gred$ by \cref{eq:threecycles}, and this is a face of $G$ by \cref{lem:reduced}(b). So $T$ is not separating. By \cref{cor:near} the vertices in the last sentence satisfy the hypothesis and belong to no rim.
\end{proof}

\subsection{Charges and rules}\label{sec:rules}

Every face $f$ of $R$ has  \emph{initial charge} $7|f|-20$, and every vertex $v$ of $R$ has  initial charge $3d_R(v)-20$. 
% So the initial charge of a 3-face, a 4-face, and a 5-face is $1$, $8$, and $15$, respectively, and a vertex off $B$ of degree 6, 5, 4, or 3 in $\Gred$ has the initial charge $-2$, $-5$, $-8$, or $-11$, respectively. 
Since $R$ is connected, Euler's formula yields
\begin{equation}\label{eq:forty}
\sum_{f\in F(R)}(7|f|-20)+\sum_{v\in V(R)}(3d_R(v)-20)=20\bigl(|E(R)|-|F(R)|-|V(R)|\bigr)=-40 .
\end{equation}
The discharging rules \crefrange{rule:faces}{rule:comp} are designed so faces and vertices give charge to vertices. 
The charge sum is preserved, yet we shall show that the sum of the final charge is at least $-39$, a contradiction. 
We do not show that every single face and vertex ends with charge at least $0$. Instead, we count some of them together, and we make sure that we count each of them exactly once.

\paragraph{The sets $X$ and $Z$.} 
We treat connected sets of vertices that lie only on 3-faces as a whole. 
For this purpose let $X$ be the set of the vertices off $B$ that lie only on 3-faces of $\Gred$ and are not neighbors of 2-vertices, except for the centers whose rim contains either a vertex of $B$ or at least two vertices on $4^+$-faces of $\Gred$. 
Let $Z$ be the set of all other vertices off $B$.
% and they have the same neighbors in $G$ and in $R$. At least two rim vertices of each center in $X$ belong to $X$ as well, since rim vertices are neither neighbors of 2-vertices nor centers by \cref{cor:near}.

\medskip
We apply the following four discharging rules one after the other, see \crefrange{fig:rulefaces}{fig:rulesmall}. 
By \cref{rule:faces,rule:cycle} the $4^+$-faces and $B$ give away charge. The other rules give charge to $5^-$-vertices in $Z$ and to 4-vertices in $X$. For a vertex $v$ off $B$, let $\ch(v)$ be its charge after \cref{rule:faces,rule:cycle}. Recall  $M(v)$, defined before \cref{cfg:units}.

\begin{payrule}{faces}{From  $4^+$-faces}
Every $4^+$-face $f$ of the region gives charge to every vertex $z$  off $B$ as follows.
\begin{enumerate}[label=\textup{(\alph*)}]
\item Vertex $v$ on $f$ receives charge $2$ if $|f|=4$, and charge $3$ if $|f|\ge5$. But a 3-vertex receives charge $4$ instead if an edge of $f$ joins it to a vertex of $B$.
\item If $|f|\ge6$, then for every rim edge on $f$ the center of this rim receives charge $1$. 
Moreover, every 3-vertex that lies on $f$ and on no other $5^+$-face also receives charge $2$ if $|f|=6$, and charge $4$ if $|f|\ge7$.
\end{enumerate}
\end{payrule}

\begin{payrule}{cycle}{From  $B$}
The vertices of $B$ and the outer face together give charge $k+2$ to every vertex off $B$ that has exactly $k\in\{1,2,3\}$ neighbors on $B$ in $R$.
\end{payrule}

\begin{figure}[ht]
\centering
\newcommand{\payname}[2]{\node[anchor=base] at (0cm,-1.4cm) {\footnotesize#2};\node[anchor=base] at (0cm,-1.9cm) {#1};}
\newcommand{\outerband}[1]{\fill[pool!16] (-#1,-1.35) rectangle (#1,-.8);\draw (-#1,-.8)--(#1,-.8);}
\begin{tikzpicture}[graph,x=.72cm,y=.72cm,rest/.style={line cap=butt,dash pattern=on 1.6pt off 2pt},
 amount/.style={font=\footnotesize,text=pool,inner sep=1pt}]
% faces (a), a 4-face; its sides are as long as those of the 5^+ -face, namely 2*1.08*sin(36)
\begin{scope}
\begin{scope}[yshift=.06cm]
\foreach \i in {0,...,3} \coordinate (v\i) at (45+90*\i:{1.08*sin(36)*sqrt(2)});
\path[face] (v0)--(v1)--(v2)--(v3)--cycle;
\draw (v0)--(v1)--(v2)--(v3)--cycle;
\node[facelabel] at (0,0) {$4$};
\foreach \i in {0,...,3} {\draw[pay] (45+90*\i:.24)--(45+90*\i:.75);\node[dot] at (v\i) {};
 \node[amount,inside,font=\scriptsize] at (12+90*\i:.46) {$2$};}
\end{scope}
\payname{\rulep{faces}{a}}{4-face}
\end{scope}
% faces (a), a 5^+ -face
\begin{scope}[xshift=1.9cm]
\foreach \i in {0,...,4} \coordinate (v\i) at (90+72*\i:1.08);
\path[face] (v0)--(v1)--(v2)--(v3)--(v4)--cycle;
\draw (v3)--(v4)--(v0)--(v1)--(v2);\draw[rest] (v2)--(v3);
\node[facelabel] at (0,0) {$5^+$};
\foreach \i in {0,...,4} {\draw[pay] (90+72*\i:.34)--(90+72*\i:.92);\node[dot] at (v\i) {};
 \node[amount,inside,font=\scriptsize] at (63+72*\i:.65) {$3$};}
\payname{\rulep{faces}{a}}{$5^+$-face}
\end{scope}
% faces (b), the center of a rim
\begin{scope}[xshift=4.15cm]
\coordinate (a) at (-.9,0);\coordinate (b) at (.9,0);\coordinate (c) at (0,-1.3);\coordinate (z) at (0,-.5);
\path[face] (a)--(-1.15,.75)--(-.5,1.25)--(.5,1.25)--(1.15,.75)--(b)--(c)--cycle;
\draw (a)--(b)--(c)--cycle (z)--(a) (z)--(b) (z)--(c) (a)--(-1.15,.75) (b)--(1.15,.75) (-.5,1.25)--(.5,1.25);
\draw[rest] (-1.15,.75)--(-.5,1.25) (.5,1.25)--(1.15,.75);
\foreach \p in {(a),(b),(c),(-1.15,.75),(-.5,1.25),(.5,1.25),(1.15,.75)} \node[dot] at \p {};
\node[facelabel] at (0,.92) {$6^+$};
\draw[pay] (0,.66)--(0,-.34);\node[amount,inside] at (.24,.36) {$1$};
\node[dot] at (z) {};\node[inside] at (.17,-.76) {$z$};
\payname{\rulep{faces}{b}}{$z$ is a center}
\end{scope}
% faces (b), a 3-vertex
\begin{scope}[xshift=6.5cm]
\coordinate (z) at (0,-.3);\coordinate (p) at (-1.1,0);\coordinate (q) at (1.1,0);\coordinate (t) at (0,-1.3);
\path[face] (z)--(p)--(-1.2,.8)--(0,1.3)--(1.2,.8)--(q)--cycle
 (z)--(p) to[bend right=55,looseness=1.2] (t) to[bend right=55,looseness=1.2] (q)--cycle;
\draw (p)--(z)--(q) (z)--(t) (p)--(-1.2,.8) (q)--(1.2,.8);
\draw[rest] (-1.2,.8)--(0,1.3)--(1.2,.8) (p) to[bend right=55,looseness=1.2] (t) (t) to[bend right=55,looseness=1.2] (q);
\foreach \p in {(p),(q),(t),(-1.2,.8),(0,1.3),(1.2,.8)} \node[dot] at \p {};
\node[facelabel] at (0,.92) {$6^+$};
\node[facelabel] at (-.58,-.72) {$4^-$};\node[facelabel] at (.66,-.72) {$4^-$};
\draw[pay] (0,.66)--(0,-.14);\node[amount,inside,font=\scriptsize] at (.57,.42) {$2$ or $4$};
\node[dot] at (z) {};\node[inside] at (.2,-.53) {$z$};
\payname{\rulep{faces}{b}}{$d(z)=3$}
\end{scope}
% cycle, one vertex for each k
\begin{scope}[xshift=12.73cm]
\outerband{2.15}\node at (-1.25,-1.08) {$B$};
\coordinate (b1) at (-1.8,-.8);\coordinate (b2) at (0,-.8);\coordinate (b3) at (1.8,-.8);
\coordinate (v) at (0,1.05);\coordinate (w) at (-.72,-.2);\coordinate (u) at (.72,-.2);
\draw (v)--(b1) (v)--(b2) (v)--(b3) (w)--(b1) (w)--(b2) (u)--(b3);
\foreach \a in {35,90,145} \draw (v)--+(\a:.35);
\foreach \a in {70,115} \draw (w)--+(\a:.27);
\foreach \a in {65,95,125} \draw (u)--+(\a:.27);
\draw[pay] (.2,-1.08)--(.07,.86);\draw[pay] (-.72,-1.08)--(-.72,-.36);\draw[pay] (.72,-1.08)--(.72,-.36);
\node[amount] at (.33,.3) {$5$};\node[amount] at (-.54,-.6) {$4$};\node[amount] at (.9,-.6) {$3$};
\foreach \n in {b1,b2,b3,u,v,w} \node[dot] at (\n) {};
\node[inner sep=0pt] at (.32,1.02) {$v$};\node[inner sep=0pt] at (-.38,-.11) {$w$};\node[inner sep=0pt] at (.46,-.18) {$u$};
\payname{\cref{rule:cycle}}{$k=1,2,3$ for $u,w,v$}
\end{scope}
% faces (a), a 3-vertex next to B
\begin{scope}[xshift=9.27cm]
\outerband{1.7}\node at (-1.3,-1.08) {$B$};
\coordinate (s) at (0,-.8);\coordinate (z) at (0,.8);\coordinate (p) at (-1.3,.8);\coordinate (q) at (-1.3,-.2);
\coordinate (r) at (1,1.1);\coordinate (t) at (1.3,-.2);
\path[face] (s)--(z)--(p)--(q)--cycle (s)--(z)--(r) to[bend left=65,looseness=1.3] (t)--cycle;
\draw (s)--(z)--(p)--(q)--(s) (z)--(r) (s)--(t);
\draw[rest] (r) to[bend left=65,looseness=1.3] (t);
\draw[pay] (-.78,.05)--(-.13,.64);\draw[pay] (.72,.05)--(.13,.64);
\node[amount,inside] at (-.28,.13) {$4$};\node[amount,inside] at (.26,.13) {$4$};
\node[facelabel] at (-.95,-.02) {$4$};\node[facelabel] at (.95,-.02) {$5^+$};
\foreach \p in {p,q,r,t} \node[dot] at (\p) {};
\node[dot] at (s) {};\node[inner sep=0pt] at (0,-1.08) {$b_i$};\ptv{z}{above}{z}
\payname{\rulep{faces}{a}}{$d(z)=3$}
\end{scope}
\end{tikzpicture}
\caption{
The vertices that receive charge are off $B$. In the second figure for \rulep{faces}{b} the vertex $z$ receives charge $2$ from a 6-face and charge $4$ from a $7^+$-face.}\label{fig:rulefaces}
\end{figure}

\begin{figure}[ht]
\centering
\newcommand{\payname}[2]{\node[anchor=base] at (0cm,-1.52cm) {\footnotesize#2};\node[anchor=base] at (0cm,-2.02cm) {#1};}
\newcommand{\edgefaces}{%
 \coordinate (z) at (-.75,0);\coordinate (v) at (.75,0);\coordinate (p) at (-.95,.85);\coordinate (q) at (-.95,-.85);
 \coordinate (r) at (.95,.85);\coordinate (s) at (.95,-.85);}
\begin{tikzpicture}[graph,x=.68cm,y=.68cm,rest/.style={line cap=butt,dash pattern=on 1.6pt off 2pt},
 amount/.style={font=\footnotesize,text=pool,inner sep=1pt}]
% small (a), a 4^- -face at zv
\begin{scope}[xshift=6.3cm]
\edgefaces
\path[face] (v)--(z)--(p) to[bend left=60,looseness=1.3] (v)--cycle;
\draw (v)--(z) (z)--(p) (z)--(q) (v)--(s) (v)--+(5:.55) (v)--+(-22:.55) (v)--+(-49:.55);
\draw[rest] (p) to[bend left=60,looseness=1.3] (v);
\draw[pay] (.58,0)--(-.55,0);\node[amount,below] at (.02,-.04) {$M(v)$};
\node[facelabel] at (-.15,.58) {$4^-$};
\foreach \n in {p,q,s} \node[dot] at (\n) {};
\node[dot] at (z) {};\node[inner sep=0pt] at (-1.05,0) {$z$};\node[dot] at (v) {};\node[inner sep=0pt] at (1.1,.26) {$v$};
\payname{\rulep{small}{a}}{$d(z)=3$}
\end{scope}
% small (a), two 5^+ -faces at zv
\begin{scope}[xshift=9cm]
\edgefaces
\path[face] (v)--(z)--(p) to[bend left=35] (r)--cycle (v)--(z)--(q) to[bend right=35] (s)--cycle;
\draw (v)--(z) (z)--(p) (z)--(q) (v)--(r) (v)--(s) (v)--+(5:.55) (v)--+(-22:.55) (v)--+(-49:.55);
\draw[rest] (p) to[bend left=35] (r) (q) to[bend right=35] (s);
\draw[pay] (.58,0)--(-.55,0);\node[amount,inside] at (.03,.27) {$2$};
\node[facelabel] at (0,.83) {$5^+$};\node[facelabel] at (0,-.6) {$5^+$};
\foreach \n in {p,q,r,s} \node[dot] at (\n) {};
\node[dot] at (z) {};\node[inner sep=0pt] at (-1.05,0) {$z$};\node[dot] at (v) {};\node[inner sep=0pt] at (1.1,.26) {$v$};
\payname{\rulep{small}{a}}{$d(z)=3$}
\end{scope}
% small (a), a neighbor in X
\begin{scope}[xshift=11.9cm]
\fill[pool!16] (-1.3,-1.3) rectangle (1.3,-.75);\draw (-1.3,-.75)--(1.3,-.75);\node at (-.9,-1.03) {$B$};
\coordinate (s) at (0,-.75);\coordinate (z) at (-.8,.5);\coordinate (u) at (.8,.5);
\path[face] (s)--(z)--(u)--cycle;
\draw (s)--(z)--(u)--cycle (z)--+(125:.55);
\foreach \a in {45,75,105,135} \draw (u)--+(\a:.55);
\draw[pay] (.63,.5)--(-.6,.5);\node[amount,above] at (-.1,.54) {$k{+}2$};
\node[dot] at (s) {};\node[inner sep=0pt] at (0,-1.04) {$b_i$};
\node[dot] at (z) {};\node[inner sep=0pt] at (-1.1,.5) {$z$};\node[open] at (u) {};\node[inner sep=0pt] at (1.1,.5) {$v$};
\payname{\rulep{small}{a}}{$d(z)=3$}
\end{scope}
\end{tikzpicture}
\caption{
In \rulep{small}{a} the vertices $z$ and $v$ are off $B$, and $z$ receives charge only until its charge is $0$. 
In the first figure $v$ has no neighbor on $B$. In the last figure $v$ belongs to $X$ and has $k$ neighbors on $B$.}\label{fig:ruletwo}
\end{figure}

\begin{payrule}{small}{To  $5^-$-vertices in $Z$}
The $5^-$-vertices $z\in Z$ receive charge, first all 3-vertices by (a), then all 5-vertices by (b), and then all 4-vertices by (c). Each of them receives charge only if its charge is negative, and only until its charge is $0$.
\begin{enumerate}[label=\textup{(\alph*)}]
\item Let $d(z)=3$. Every 3-face at $z$ gives charge $1$ to $z$. Every neighbor $v$ of $z$ off $B$ gives charge $2$ to $z$ if both faces at $zv$ are $5^+$-faces. Otherwise $v$ gives charge $M(v)$ to $z$, and also the charge that $v$ has received by \cref{rule:cycle}.
\item Let $d(z)=5$. Every 3-face $zuw$ such that the faces across $zu$ and $zw$ are $4^-$-faces gives charge $1$ to $z$.
\item Let $d(z)=4$. First every 6-neighbor $v$ of $z$ off $B$ to which $z$ is close gives charge $M(v)$ to $z$, but at most $2$. Then every 3-face at $z$ that gives no charge to a 5-vertex gives charge $1$ to $z$.
\end{enumerate}
\end{payrule}

\begin{payrule}{comp}{To 4-vertices in $X$}
Every 4-vertex $y\in X$ receives charge $1$ from each neighbor of $y$ in $Z$.
\end{payrule}

\begin{figure}[ht]
\centering
\newcommand{\payname}[2]{\node[anchor=base] at (0cm,-1.35cm) {\footnotesize#2};\node[anchor=base] at (0cm,-1.85cm) {#1};}
\newcommand{\edgefaces}{%
 \coordinate (z) at (-.75,0);\coordinate (v) at (.75,0);\coordinate (p) at (-.95,.85);\coordinate (q) at (-.95,-.85);
 \coordinate (r) at (.95,.85);\coordinate (s) at (.95,-.85);}
\begin{tikzpicture}[graph,x=.68cm,y=.68cm,rest/.style={line cap=butt,dash pattern=on 1.6pt off 2pt},
 amount/.style={font=\footnotesize,text=pool,inner sep=1pt}]
% small (c), both faces at zv are 4^- -faces
\begin{scope}[xshift=0cm]
\edgefaces
\path[face] (p) to[bend left=60,looseness=1.3] (v) to[bend left=60,looseness=1.3] (q)--(z)--cycle;
\draw (v)--(z) (z)--(p) (z)--(q) (z)--+(180:.5) (v)--+(5:.55) (v)--+(-20:.55) (v)--+(-45:.55);
\draw[rest] (p) to[bend left=60,looseness=1.3] (v) to[bend left=60,looseness=1.3] (q);
\draw[pay] (.58,0)--(-.55,0);\node[amount,inside] at (.03,.27) {${\le}2$};
\node[facelabel] at (-.2,.83) {$4^-$};\node[facelabel] at (-.15,-.55) {$4^-$};
\foreach \n in {p,q} \node[dot] at (\n) {};
\node[dot] at (z) {};\node[inner sep=0pt] at (-1.07,.2) {$z$};\node[dot] at (v) {};\node[inner sep=0pt] at (1.1,.26) {$v$};
\payname{\rulep{small}{c}}{$d(z)=4$}
\end{scope}
% small (c), a 3-face zvt
\begin{scope}[xshift=2.95cm]
\coordinate (z) at (-.72,-.45);\coordinate (v) at (.72,-.45);\coordinate (t) at (0,.75);\coordinate (p) at (-1.35,.1);\coordinate (r) at (1.35,.1);
\path[face] (v)--(z)--(p) to[bend left=50] (t) to[bend left=50] (r)--cycle;
\draw (z)--(v)--(t)--cycle (z)--(p) (z)--+(235:.55) (v)--(r);
\foreach \a in {-130,-90,-50} \draw (v)--+(\a:.55);
\draw[rest] (p) to[bend left=50] (t) to[bend left=50] (r);
\draw[pay] (.55,-.45)--(-.52,-.45);\node[amount,below] at (-.1,-.49) {${\le}2$};
\node[facelabel] at (-.74,.33) {$4^-$};\node[facelabel] at (.8,.33) {$4^-$};
\foreach \n in {p,r} \node[dot] at (\n) {};
\node[dot] at (z) {};\node[inner sep=0pt] at (-1.03,-.5) {$z$};\node[dot] at (v) {};\node[inner sep=0pt] at (1.05,-.48) {$v$};\ptv{t}{above}{t}
\payname{\rulep{small}{c}}{$d(z)=4$}
\end{scope}
% small (b), a 5-vertex
\begin{scope}[xshift=5.9cm]
\coordinate (z) at (0,-.55);\coordinate (u) at (-.65,.65);\coordinate (w) at (.65,.65);\coordinate (a) at (-1.2,-.55);\coordinate (e) at (1.2,-.55);
\path[face] (z)--(a) to[bend left=45] (u)--(w) to[bend left=45] (e)--cycle;
\draw (z)--(u)--(w)--cycle (z)--(a) (z)--(e) (z)--+(270:.55);
\draw[rest] (a) to[bend left=45] (u) (w) to[bend left=45] (e);
\draw[pay] (0,.52)--(0,-.37);\node[amount,inside] at (.18,.38) {$1$};
\node[facelabel] at (-.78,.02) {$4^-$};\node[facelabel] at (.84,.02) {$4^-$};
\node[dot] at (a) {};\node[dot] at (e) {};
\node[dot] at (z) {};\node[inner sep=0pt] at (-.25,-.82) {$z$};\ptv{u}{above}{u}\ptv{w}{above}{w}
\payname{\rulep{small}{b}}{$d(z)=5$}
\end{scope}
% small (a) and (c), a 3-face at a 3- or 4-vertex
\begin{scope}[xshift=8.7cm]
\coordinate (z) at (0,-.55);\coordinate (u) at (-.65,.65);\coordinate (w) at (.65,.65);
\path[face] (z)--(u)--(w)--cycle;
\draw (z)--(u)--(w)--cycle (z)--+(215:.6) (z)--+(325:.6);
\draw[pay] (0,.52)--(0,-.37);\node[amount,inside] at (.18,.38) {$1$};
\node[dot] at (z) {};\node[inner sep=0pt] at (0,-.87) {$z$};\ptv{u}{above}{u}\ptv{w}{above}{w}
\payname{\rulep{small}{a}, \rulep{small}{c}}{$d(z)\le4$}
\end{scope}
% rule comp
\begin{scope}[xshift=11.6cm]
\coordinate (y) at (0,0);
\foreach \n/\a in {a/90,b/0,c/270,d/180} \coordinate (\n) at (\a:1.15);
\path[face] (a)--(b)--(c)--(d)--cycle;
\draw (a)--(b)--(c)--(d)--cycle (a)--(c) (b)--(d);
\foreach \n in {b,c,d} {\draw[pay] ($(\n)!.13!(y)$)--($(\n)!.83!(y)$);\node[dot] at (\n) {};}
\node[amount,inside] at (.58,-.25) {$1$};\node[amount,inside] at (-.58,-.25) {$1$};\node[amount,inside] at (.18,-.6) {$1$};
\node[open] at (a) {};\node[open] at (y) {};\node[inside,inner sep=1pt] at (.28,.33) {$y$};
\payname{\cref{rule:comp}}{$d(y)=4$}
\end{scope}
\end{tikzpicture}
\caption{
In \cref{rule:small} $z$ receives charge only until its charge is $0$, and $z, v\in Z$, and $d(v)=6$. 
In the fourth figure $d(z)=4$ is shown, and $zuw$ gives no charge to a 5-vertex. 
In \cref{rule:comp} the hollow vertices are in $X$, and $y$ receives charge only from the other three neighbors, which belong to $Z$.}\label{fig:rulesmall}
\end{figure}

We consider the charge after \cref{rule:faces,rule:cycle} in \cref{sec:deficit}, the neighbors of 2-vertices in \cref{sec:two}, and the charge after each of the other two rules in \cref{sec:small,sec:components}, respectively. 
In \cref{sec:near} we study the vertices that lie only on 3-faces, and we define the heavy sets, whose charge is considered in \cref{sec:heavy}. 
In \cref{sec:once} we show that no vertex and no 3-face is counted twice or gives too much charge.

\subsection{\texorpdfstring{After \cref{rule:faces,rule:cycle}: the $4^+$-faces and $B$}{After (R1) and (R2): the 4+-faces and B}}\label{sec:deficit}

\begin{lemma}\label{lem:deficit}
After \cref{rule:faces,rule:cycle}, the vertices of $B$, the outer face, and the $4^+$-faces of the region together have charge at least $-39$.
\end{lemma}
\begin{proof}
\emph{The $4^+$-faces.} 
Let $f$ be a $4^+$-face of the region that contains exactly $b$ vertices of $B$. 
We show that the charge of $f$ after \cref{rule:faces} is at least $0$, and at least $2$ if $b\ge2$.

Let $|f|=4$. 
Two 3-vertices $w$ and $w'$ are not adjacent by \cref{lem:adjacency}. 
If $w,w'$ have a common neighbor $v$, then both faces at $vw'$ are $5^+$-faces. 
Otherwise $vw'$ lies on a $4^-$-face, which is also a face of $G$ by \cref{lem:reduced}(b), and the path $wtw'$ with $U=\{w\}$ forms \cref{cfg:listnear}, a contradiction.
Hence $f$ contains at most one 3-vertex. 
So if $|f|=4$, then $f$ gives charge $8$ if $b=0$, and at most $2(4-b)+2$ otherwise. The initial charge of $f$ is $8$, so the charge left is at least $0$ when $b=0$ and at least $2b-2$ when $b\neq 0$, respectively.

Now let $|f|\ge5$. Each vertex of $B$ on $f$ has only two neighbors on $f$, so at most $2b$ vertices receive charge $4$ by \rulep{faces}{a}. Hence after \rulep{faces}{a} the charge of $f$ is at least $7|f|-20-3(|f|-b)-2b=4|f|-20+b$. 
This suffices if $|f|=5$ since $f$ is not involved with \rulep{faces}{b}, so assume  $|f|\ge6$.
Let $r$ be the number of rim edges on $f$, and let $W$ be the set of 3-vertices on $f$ that receive charge from $f$ by \rulep{faces}{b}.
The vertices in $W$ and all centers lie on at most one $5^+$-face,  so no two of them have a common neighbor.
% Two rim edges on $f$ have no common end, since different rims are disjoint and a common end of two edges of the same rim would have degree $3$. 
So the vertices in $W$, their neighbors on $f$, and the ends of the rim edges on $f$ are distinct vertices, and $3|W|+2r\le|f|$. 
Thus $2|W|+r\le4$ if $|f|=6$, and $4|W|+r\le8$ if $|f|=7$, and $4|W|+r\le\frac43|f|\le4|f|-20$ if $|f|\ge8$. 
Thus $f$ gives charge at most $4|f|-20$ by \rulep{faces}{b}, so charge at least $b$ is left.

\emph{The cycle $B$.} Let $p$ be the number of edges of $R$ with exactly one end on $B$. 
The degrees of the three vertices of $B$ in $R$ have the sum $6+p$. So the vertices of $B$ and the outer face together have initial charge $3(6+p-20)+1=3p-41$. By \cref{rule:cycle} they give charge $k+2$ to each vertex off $B$ with $k\ge1$ neighbors on $B$. 
We have $\sum k=p$, where the sum is over all vertices off $B$ with $k\geq1$ neighbors on $B$.
So $B$ and the outer face have charge $3p-41-\sum(k+2)=-41+2\sum(k-1)$ left.

If $b_1b_2$ lies on a 3-face of the region, then the third vertex of this face is off $B$ and has at least two neighbors on $B$. So $\sum(k-1)\geq1$, and charge at least $-39$ is left. Otherwise $b_1b_2$ lies on a $4^+$-face of the region, which has charge at least $2$. In both cases the claim follows.
\end{proof}

In \cref{rule:small,rule:comp}, only vertices off $B$ and 3-faces of the region give charge, and only vertices off $B$ receive charge. 
So the charge in \cref{lem:deficit} is final, and it remains to show that all vertices off $B$ and all 3-faces of the region together have final charge at least $0$.

\paragraph{The charge of a vertex.} Let $v$ be a vertex off $B$, and let $M(v)$ be defined as in \cref{sec:reducible}, but with the faces of $\Gred$. For $5^-$-vertices, rim vertices, and neighbors of 3- and 4-vertices this makes no difference by \cref{lem:reduced}(b). If $v$ lies on a $4^+$-face of $\Gred$, then $v$ receives charge at least $M(v)+2$ by \rulep{faces}{a}. So if also $d_R(v)=d(v)$, then
\begin{equation}\label{eq:touch}
\ch(v)\ge M(v)-3\df(v),
\end{equation}
 and by \cref{rule:cycle} if $v$ has a neighbor in $B$, then $\ch(v)\geq M(v)-3\df(v)+3$.

\subsection{Vertices that lie only on 3-faces}\label{sec:near}

\paragraph{The graph $\Gamma$.}
We show that the vertex set of every component of $R[X]$ is linked, and that it remains linked if we add certain of its neighbors in $Z$.
Let $Y$ be the set of all vertices $v$ off $B$ that have neither a neighbor on $B$ nor a 2-neighbor and lie only on 3-faces of $\Gred$, except for exactly one 4-face, which is also a 4-face of $G$.
So the vertices in $Y$ receive only charge $2$ by \cref{rule:faces,rule:cycle}, and they have no charge left for their neighbors in $X$. Let $\Gamma$ be the graph on the vertices of $R$ in which every $u\in X$ is joined to its neighbors in $X\cup Y$ and to every 5-neighbor $v=(a,b,u,d,e)$ off $B$ such that the face between $e$ and $a$ is the only $4^+$-face of $\Gred$ at $v$, see \cref{fig:heavy}.

\begin{figure}[ht]
\centering
\newcommand{\rulename}[1]{\node[anchor=north] at (0,-1.5) {#1};}
\begin{tikzpicture}[graph,x=.8cm,y=.8cm]
% a 5-vertex
\begin{scope}
\coordinate (t) at (0,0);\coordinate (c) at (90:1.15);\coordinate (b) at (155:1.15);\coordinate (d) at (25:1.15);
\coordinate (a) at (215:1.2);\coordinate (e) at (325:1.2);
\path[face] (t)--(a)--(-.55,-1.35)--(.55,-1.35)--(e)--cycle;
\foreach \n in {a,b,d,e} \draw (t)--(\n);
\draw[line width=1.6pt] (t)--(c);
\draw (a)--(b)--(c)--(d)--(e);
\draw[line cap=butt,dash pattern=on 1.6pt off 2pt] (a)--(-.55,-1.35)--(.55,-1.35)--(e);
\ptv{t}{right,xshift=4pt,yshift=0pt}{v}\ptv{a}{left}{a}\ptv{b}{left}{b}\ptx{c}{above}{u}\ptv{d}{right}{d}\ptv{e}{right}{e}
\node[facelabel] at (0,-.82) {$4^+$};
\rulename{$d(v)=5$}
\end{scope}
% a 6-vertex in Y
\begin{scope}[xshift=5cm]
\coordinate (f) at (0,0);
\foreach \n/\a in {a/120,c/180,p/240,q/300,d/0,b/60} \coordinate (\n) at (\a:1.1);
\path[face] (f)--(a)--(0,1.6)--(b)--cycle;
\draw[draw=none,fill=pool!16] (-1.6,0) ellipse [x radius=.85,y radius=.42] (1.6,0) ellipse [x radius=.85,y radius=.42];
\node at (-1.95,0) {$C$};\node at (2,0) {$C'$};
\foreach \n in {a,p,q,b} \draw (f)--(\n);
\draw (d)--(q)--(p)--(c)--(a)--(0,1.6)--(b)--(d);
\draw[line width=1.6pt] (c)--(f)--(d);
\ptv{f}{below,yshift=-1pt}{v}
\foreach \n in {a,b,p,q} \node[dot] at (\n) {};\node[dot] at (0,1.6) {};
\node[open] at (c) {};\node[open] at (d) {};
\rulename{$d(v)=6$, $v\in Y$}
\end{scope}
% heavy
\begin{scope}[xshift=10cm]
\coordinate (h) at (0,-.25);\coordinate (y) at (0,.75);\coordinate (a) at (-1.1,.3);\coordinate (b) at (1.1,.3);
\coordinate (p) at (-1,-.85);\coordinate (r) at (1,-.85);\coordinate (q) at (0,-1.35);\coordinate (g) at (0,1.65);
\fill[pool!16] (a)--(y)--(b)--(r)--(q)--(p)--cycle;
\path[face] (a)--(y)--(b)--(g)--cycle;
\foreach \n in {a,p,q,r,b} \draw (h)--(\n);
\draw[line width=1.6pt] (h)--(y);
\draw (a)--(y)--(b)--(r)--(q)--(p)--(a)--(g)--(b);
\foreach \n in {a,b,p,q,r} \draw[pay] ($(\n)!.1!(h)$)--($(\n)!.52!(h)$);
\ptx{h}{right,xshift=3pt}{h}\node[dot] at (y) {};\node[above,inside,outer sep=3.5pt] at (y) {$y$};\node[dot] at (g) {};
\foreach \n in {a,b,p,q,r} \node[dot] at (\n) {};
\rulename{$d(y)=3$, $y\in Y$}
\end{scope}
\end{tikzpicture}
\caption{The edges of $\Gamma$ are thick, and the hollow vertices are in $X$. In the second figure $\Gamma$ joins $v$ to two components of $R[X]$.
In the third figure $\{h,y\}$ is a heavy set as defined below. If $h$ has no neighbor on $B$, then $\ch(h)+\ch(y)=-2-9$, the six shaded 3-faces have charge $6$, and each of the other five neighbors of $h$ has charge at least $1$, which the arrows indicate.}\label{fig:heavy}
\end{figure}

\begin{lemma}\label{lem:hlist}
\begin{enumerate}[label=\textup{(\alph*)}]
\item Let $uv$ be an edge with $u\in X$ that lies on two 3-faces $uva$ and $uvb$ of $G$. If the faces across $va$ and $vb$ from $u$ are $4^-$-faces and, with at most one exception, each 4-face among these two contains a 2-vertex that is not adjacent to $v$, then $uv$ is a link.
\item Every edge of $\Gamma$ is a link. So the vertex set of every connected subgraph of $\Gamma$ is linked, and hence restorable by \cref{thm:lists}.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Since $u\in X$, no neighbor of $u$ is a 2-vertex, and all faces of $\Gred$ at $u$ are 3-faces. So $a$ and $b$ are $3^+$-vertices, the 2-vertices in the hypothesis are not adjacent to $u$, and by \cref{lem:reduced}(a) every $4^+$-face of $G$ at $u$ is a 4-face $xa'ub'$, where $x$ is a 2-vertex with the neighbors $a'$ and $b'$.
Suppose that such a face lies across $ua$ or $ub$ from $v$. It does not contain $uv$, since $uv$ lies only on 3-faces. Hence $v\notin\{a',b'\}$, and $x$ is adjacent to neither $u$ nor $v$. So $uv$ is a link.

(b) Let $uv$ be an edge of $\Gamma$ with $u\in X$.
First let $v=(a,b,u,d,e)$ be a 5-vertex in $Z$ as in the definition of $\Gamma$. By \cref{lem:reduced}(b) the four 3-faces of $\Gred$ at $v$ are faces of $G$. So $uv$ lies on the 3-faces $uvb$ and $uvd$, the faces across $vb$ and $vd$ from $u$ are the 3-faces $vab$ and $vde$, and (a) applies.

Now let $v\in X\cup Y$. Then $v$ has no 2-neighbor. So $uv$ lies on no 4-face $xa'ub'$ as in (a), and both faces of $G$ at $uv$ are 3-faces.
All faces of $\Gred$ at $v$ are 3-faces, except for one 4-face if $v\in Y$, and this is also a face of $G$. So by \cref{lem:reduced}(a) all faces of $G$ at $v$ are $4^-$-faces, and, with at most one exception, each 4-face among them contains a 2-vertex that is not adjacent to $v$. Hence (a) applies again.
\end{proof}

\paragraph{Heavy sets.} 
For a component $C$ of $R[X]$, let $K_C$ consist of $V(C)$ and of all $5^-$-vertices in $Z$ that $\Gamma$ joins to a vertex of $C$.
If $\df(K_C)\ge3$, then the vertex set of the component of $\Gamma$ that contains $C$ is called a \emph{heavy set}. It may contain several components of $R[X]$, which $\Gamma$ joins by vertices in $Y$.
If $C$ is contained in no heavy set, then $\df(K_C)\le2$. Moreover,
\begin{equation}\label{eq:Rclosed}
\text{a heavy set contains all neighbors in $X$ of its vertices.}
\end{equation}
This is clear for its vertices in $X\cup Y$. Every other vertex is a 5-vertex $v=(a,b,u,d,e)$ as in the definition of $\Gamma$, and $u$ also belongs to the heavy set. Then $a,e\notin X$, and $b$ and $d$ are adjacent to $u$. So $\Gamma$ joins them to $u$ if they belong to $X$.

\paragraph{The charge of a connected set.} For a set $U$ of vertices off $B$, the \emph{3-faces at $U$} are the 3-faces of the region with a vertex in $U$.

\begin{lemma}\label{lem:count}
Let $C$ be a connected induced subgraph of $R-V(B)$ that contains every center whose rim is contained in $C$. 
Let $C$ have $n$ vertices, $m$ edges, and $h$ faces that are not 3-faces of the region, and let $c=3n-m+2-h$.
\begin{enumerate}[label=\textup{(\alph*)}]
\item If $C$ is a complete graph, then $h=1$ and $n\le4$, and $c$ is $4$, $6$, or $7$ if $C$ has one, two, or more vertices, respectively. If $n=4$, then $C$ consists of a center and its rim. If $C$ is not a complete graph, then $c\ge8$.
\item After \cref{rule:faces}, the vertices in $C$ and the 3-faces at $V(C)$ together have charge at least $c+j-4\sum_{v\in V(C)}{(6-\dred(v))}$, where $j$ is the number of pairs of a vertex in $C$ and a $4^+$-face at this vertex.
\end{enumerate}
\end{lemma}

\begin{proof}
By Euler's formula, $C$ has $m-n+2$ faces, and $m-n+2-h$ of them are 3-faces of the region.

(a) If $n\le2$, then $C$ is a complete graph with only one face. So let $n\ge3$.
First suppose that a face $\Phi$ of $C$ is bounded by a 3-cycle $T$ but is not a 3-face of the region. Since $T\ne B$, the interior of $T$ is a 3-face or contains only a center with the rim $T$ by \cref{eq:threecycles}, and this center belongs to $C$. So $\Phi$ is the exterior of $T$, and $C$ consists of $T$ or of $T$ and its center. Hence $C$ is a complete graph with $n\le4$, and $h=1$ and $c=3n-m+1=7$.

Now suppose that there is no such face $\Phi$. Then $C$ is not a complete graph. Otherwise $n\le4$ since $C$ is planar, and the outer face of $C$ would be such a face, since it contains $B$. The boundary walks of the $h$ faces that are not 3-faces of the region have length at least $4$. So $2m\ge3(m-n+2-h)+4h$, and hence $3n-m\ge6+h$ and $c\ge8$.

(b) For $i\in\{1,2,3\}$, let $t_i$ be the number of 3-faces with exactly $i$ vertices in $C$. Then $t_1+2t_2+3t_3=\sum_{v\in V(C)}\dred(v)-j$ is the number of pairs of a vertex in $C$ and a 3-face at this vertex. 
Since $C$ is an induced subgraph, we have $t_3=m-n+2-h$, and $t_2+3t_3\le2m$, since every edge lies on at most two 3-faces. 
So the number of 3-faces at $V(C)$ is
$(t_1+2t_2+3t_3)-(t_2+3t_3)+t_3\ge\sum_{v\in V(C)}\dred(v)-j-2m+(m-n+2-h)=\sum_{v\in V(C)}\dred(v)-j+c-4n$, and each 3-face has initial charge $1$.
The vertices in $C$ together have initial charge $3\sum_{v\in V(C)}\dred(v)-20n$. 
By \rulep{faces}{a}, the vertices in $C$ receive charge at least $2j$. 
Thus, the total charge is at least 
$4\sum_{v\in V(C)}\dred(v)-24n+j+c=c+j-4\sum_{v\in V(C)}(6-\dred(v))$ after \rulep{faces}{}. 
% Since $4\sum_{v\in V(C)}\dred(v)=24n-4\sum_{v\in V(C)}(6-\dred(v))$, we obtain the claimed charge.
\end{proof}

For a component $C$ of $R[X]$, let $\sigma(C)$ be the charge of the vertices in $C$ and the 3-faces at $V(C)$ together after \cref{rule:faces}, so before \cref{rule:cycle}.
By definition of $X$, the component $C$ contains every center whose rim is contained in $C$, and its vertices lie only on 3-faces of $\Gred$ and have no 2-neighbor. So $j=0$, and $\sigma(C)\ge c-4\df(C)$ with $c$ as in \cref{lem:count}.

\subsection{Neighbors of 2-vertices}\label{sec:two}

Let $x$ be a 2-vertex with neighbors $a$ and $b$ where $ab\notin E(B)$. 
Since $a$ and $b$ are adjacent in $\Gred$, both of them belong to $R$.
As $x$ is the only 2-neighbor of $a$ and of $b$, all edges of $\Gred$ at $a$ and $b$ except possibly $ab$ are edges of $G$.
% We count $a$ and $b$ together with the vertices near them. For this purpose 
We define a set $A_x$ of vertices off $B$ and choose some of the 3-faces at $A_x$.
\begin{itemize}
\item If $a$ and $b$ are adjacent in $G$, then let $T_x$ be the set of the vertices $t$ such that $abt$ is a 3-face of $\Gred$. So $|T_x|\le2$. Let $A_x=(\{a,b\}\setminus V(B))\cup (T_x\cap Y)$. 
Choose all 3-faces at $A_x$.
\item Otherwise, let $T_x=\emptyset$, and let $A_x$ consist of those vertices of $\{a,b\}$ that are off $B$ and lie only on 3-faces of $\Gred$. 
If $a=(x,c_1,\dots,c_5)$ belongs to $A_x$, then by \cref{cor:near}(a) and \cref{lem:reduced}(a), the faces at $a$ in $G$ are the 4-faces $axbc_1$ and $axbc_5$ and four 3-faces. 
Choose the 3-faces $ac_2c_3$ and $ac_3c_4$, and the same applies with $a$ and $b$ interchanged.
\end{itemize}
Let $P_x$ consist of $A_x$ and of the vertices of all components of $R[X]$ that have a vertex on a chosen 3-face. Let $L_x$ consist of the chosen 3-faces, the 3-faces at $P_x\cap X$, and the vertices in $P_x\cup T_x$ off $B$. 

Let $U$ be a linked set, which is restorable by \cref{thm:lists}.
If $x\in N(U)$, or if $a$ and $b$ are adjacent in $G$ and $\dist(x,U)\le2$, then by \cfgp{neartwo}{a} and \cfgp{neartwo}{b}
\begin{equation}\label{eq:nearU}
\begin{minipage}{.84\linewidth}
all vertices in $U$ are 6-vertices, no $5^-$-vertex except $x$ has a neighbor in $U$, and ${\dist(y,U)\ge3}$ for every 2-vertex $y\ne x$.
\end{minipage}
\end{equation}
We claim that every vertex $p$ in $L_x$ belongs to a linked set $U$ for which \cref{eq:nearU} holds. 
In all cases we define $U$ that is linked and the hypothesis of \eqref{eq:nearU} follows. 
If $p\notin X$, then $p\in\{a,b\}\cup T_x$, so let $U=\{p\}$. 
Otherwise $p$ belongs to a component $C$ of $R[X]$ that contains a vertex $w$ on a chosen 3-face at a vertex $v\in A_x$.
\begin{itemize}
\item If $a$ and $b$ are adjacent in $G$, then let $U=V(C)$ if $v\in\{a,b\}$, and $U=V(C)\cup\{v\}$ if $v\in T_x\cap Y$. This set is linked by \cref{lem:hlist}(b).
\item Otherwise let $U=V(C)\cup\{v\}$. By symmetry let $v=a$, and so $w\in\{c_2,c_3,c_4\}$. Then both faces at $aw$ are 3-faces, and at most one of the two faces next to them at $a$ is a 4-face. Hence $aw$ is a link by \cref{lem:hlist}(a), and $U$ is linked.
\end{itemize}

\begin{lemma}\label{lem:two}
The vertices and faces in $L_x$ together have charge at least $0$ in the end.
\end{lemma}

\begin{proof}
By \cref{rule:small,rule:comp} only $5^-$-vertices receive charge, namely from their neighbors and from 3-faces that contain them. So by \cref{eq:nearU} the vertices and the 3-faces in $L_x$ give no charge by these rules, and it suffices to consider the charge after \cref{rule:faces,rule:cycle}.

\emph{When $a$ and $b$ are not adjacent in $G$.} 
Recall that $T_x=\emptyset$. 
Then every vertex in $A_x$ has degree $6$ in $R$,  so it has initial charge $-2$. Every component $C$ of $R[X]$ in $P_x$ satisfies $\df(C)=0$ by \cref{eq:nearU}, and hence $\sigma(C)\ge4$ by \cref{lem:count}. So if there is such a component, then $L_x$ has charge at least $4-2-2=0$. Otherwise every vertex in $A_x$ and the two 3-faces that we have chosen at it together have charge at least $0$, and these 3-faces contain only one of $a$ and $b$.

\emph{When $a$ and $b$ are adjacent in $G$.} Then $\dred(a)=\dred(b)=5$, and $L_x$ contains all 3-faces at $P_x$. By \cref{eq:nearU} all vertices in $P_x$ are 6-vertices without a 3-neighbor. So $P_x$ contains neither a center nor a rim vertex, and we can apply \cref{lem:count} to the graph $F=R[P_x]$. This graph is connected, since $a$ and $b$ are adjacent to each other and to all vertices in $T_x$.
Let $c$ and $j$ be as in \cref{lem:count}. All vertices in $P_x\setminus\{a,b\}$ belong to $X\cup Y$, so they have no 2-neighbor, and $\dred(v)=6$ for each of them. So if only one of $a$ and $b$ is off $B$, then after \cref{rule:faces} the vertices in $P_x$ and the 3-faces at $P_x$ together have charge at least $c-4\ge0$.

Otherwise they have charge at least $c+j-8$. Since $F$ contains $a$, $b$, and the vertices in $T_x\cap P_x$, but no center, \cref{lem:count}(a) yields $c\ge6+|T_x\cap P_x|$. Moreover, the edge $ab$ lies on exactly $2-|T_x|$ faces of length at least $4$, and $j$ counts each of them twice. So
$c+j-8\ge6+|T_x\cap P_x|+2(2-|T_x|)-8=2-|T_x|-|T_x\setminus P_x|$.
As $|T_x|\le2$, it remains to show in both cases that each $t\in T_x\setminus P_x$ contributes additional charge at least $1$.

\emph{The vertices in $T_x\setminus P_x$.} If such a vertex $t$ belongs to $B$, then we count $1$ for it of the charge that $a$ or $b$ receives by \cref{rule:cycle}. So let $t$ be off $B$. By \cref{cor:near}(a) it is a 6-vertex without a 2-neighbor. It belongs neither to $Y$, since $T_x\cap Y\subseteq P_x$, nor to $X$, since it lies on the chosen 3-face $abt$. So $t$ lies on a $4^+$-face.

Suppose that $\ch(t)<1$. By \cref{eq:touch} the vertex $t$ has no neighbor on $B$, and $M(t)=0$. So the only $4^+$-face of $\Gred$ at $t$ is a 4-face $f$, which is not a face of $G$, since $t\notin Y$. So by \cref{lem:reduced}(a) an edge of $f$ joins the two neighbors of a 2-vertex $y$. We have $y\ne x$, since otherwise $f$ and the 3-face $abt$ have two common edges, and $a$ or $b$ has degree $2$ in $\Gred$. One of the two neighbors of $y$ is adjacent to $t$, and so $\dist(y,t)\le2$, contrary to \cref{eq:nearU} for $U=\{t\}$.
\end{proof}

\subsection{\texorpdfstring{After \cref{rule:small}: vertices of degree 3, 4, and 5}{After (R3): vertices of degree 3, 4, and 5}}\label{sec:small}

By \cref{lem:facial}, all $5^-$-vertices off $B$ are facial. So by \cfgp{lowedge}{c}
\begin{equation}\label{eq:nothreefive}
\text{no 3-face contains a 3-vertex and a 5-vertex that are both off $B$.}
\end{equation}
If a vertex in $Z$ is a 4- or 5-vertex or a neighbor of a 3- or 4-vertex, then it lies on a $4^+$-face, since by \cref{lem:adjacency} and \cref{cor:near}(a) it is neither a center nor a neighbor of a 2-vertex.

Now let $uvb$ be a 3-face such that $u\in X$, $v$ is off $B$, and $d(u),d(v)\in\{4,5\}$. All faces at $u$ are 3-faces. So by \cfgp{lowedge}{a} and \cfgp{lowedge}{b}
\begin{equation}\label{eq:lowX}
\text{the face across $vb$ from $u$ is a $5^+$-face.}
\end{equation}

\begin{lemma}\label{lem:five}
Let $z\in Z$ be a 5-vertex. 
By \cref{rule:small}, $z$ receives charge at most $3$ from 3-faces, and after \cref{rule:small}, $z$ has charge at least $0$. 
In particular, if $z$ receives charge from a 3-face, then $z$ has no neighbor on $B$, and if $z$ receives charge from at least two 3-faces, then $z$ lies on only one $4^+$-face.
\end{lemma}

\begin{proof}
By \cref{eq:touch} we have $\ch(z)\ge M(z)-3$, and $\ch(z)\ge M(z)$ if $z$ has a neighbor on $B$.

First suppose that $z$ has a 3-neighbor $e$ off $B$. By \cref{lem:adjacency} there is only one. Let $z=(a,b,c,d,e)$. Both faces at $ze$ are $5^+$-faces, since otherwise $e$ and $z$ form \cfgp{lowedge}{c}, a contradiction. So $M(z)\ge4$.
By \rulep{small}{a}, $z$ gives charge $2$ to $e$.
If the charge of $z$ is now negative, then it is $-1$, and $z$ has no neighbor on $B$ and lies on three 3-faces. 
Thus $z$ receives charge $1$ from $zbc$, so the charge of $z$ after \cref{rule:small} is $0$.

Now suppose $z$ has no 3-neighbor off $B$, so $z$ sends no charge by \rulep{small}{a}. Let $\ch(z)<0$. 
Then $z$ has no neighbor on $B$, and $M(z)\le2$. So $z$ lies on only $3$-faces except one 4-face, two 4-faces, or one $5^+$-face, and $\ch(z)$ is at least $-3$, $-1$, or $-2$, respectively.
By \rulep{small}{b}, the vertex $z$ can take charge from all and two 3-faces at $z$ in the first two cases and the last case, respectively. 
Note that in the second case one 3-face suffices.
Thus the charge of $z$ after \cref{rule:small} is at least $0$. 
\end{proof}

\begin{lemma}\label{lem:small}
If $z\in Z$ is a 3- or 4-vertex that belongs to no heavy set, then $z$ has charge at least $0$ after \cref{rule:small}.
\end{lemma}

\begin{proof}
In \cref{rule:small} the vertex $z$ stops taking charge only if its charge is $0$, so we may ignore this limit.

\emph{Case 1: $z$ has no neighbor on $B$ and is not a center.} Then $z$ lies on a $4^+$-face, and $z$ and all its neighbors are facial by \cref{lem:facial}. Let $\tau(z)$ be the number defined before \cref{cfg:units}. We show that $\tau(z)\ge3\df(z)$. Otherwise $d(z)=3$, $z$ lies on a 4-face, and a neighbor $u$ of $z$ lies on no $4^+$-face, since $z$ does not form \cfgp{units}{a}. So $u\in X$ by the remark before \cref{lem:five}, and both faces at $zu$ are 3-faces. Hence the 4-face is the only $4^+$-face at $z$. So $z\in Y$, and $\Gamma$ joins $u$ to $z$. As $\df(z)=3$, the vertex $z$ belongs to a heavy set, a contradiction.

After \rulep{faces}{a} the vertex $z$ has charge $M(z)-3\df(z)\ge M(z)-\tau(z)$. So it suffices that $z$ receives charge at least $\tau(z)-M(z)$ by \cref{rule:small} and, if $d(z)=3$, by \rulep{faces}{b}.

First let $d(z)=3$. By \rulep{small}{a} a neighbor $v$ of $z$ gives charge $2$ if both faces at $zv$ are $5^+$-faces, and at least $M(v)$ otherwise.
If $z$ lies on at least two $5^+$-faces, then all its neighbors lie on $5^+$-faces, and $M(v)\ge1$ for each of them. So $z$ receives charge at least $3+3+1$ from its faces and at least $2+1+1$ from its neighbors. This suffices, since the initial charge of $z$ is $-11$.

Otherwise every edge at $z$ lies on a $4^-$-face. So the neighbors of $z$ give charge at least $\sum_vM(v)$, and each of the $i$ 3-faces at $z$ gives charge $1$. If $k>0$, then $z$ lies on exactly one $5^+$-face $f$. By \cref{lem:reduced}(a),(c) this face has the same length in $\Gred$ and in $G$, or it is a $7^+$-face in both graphs. So $f$ gives charge $k$ by \rulep{faces}{b}. Hence $z$ receives charge at least $i+k+\sum_vM(v)=\tau(z)-M(z)$.

Now let $d(z)=4$. Then $\tau(z)-M(z)=i-j+\sum_v\min\{2,M(v)\}$. By \rulep{small}{c} every 6-neighbor $v$ to which $z$ is close gives charge $\min\{2,M(v)\}$. If one of the $i$ 3-faces at $z$ gives charge to a 5-vertex, then it is one of the $j$ 3-faces in the definition of $\tau(z)$. Each of the others gives charge $1$ to $z$.

\emph{Case 2: $z$ is a 4-vertex with a neighbor on $B$.} Let $z=(a,b,c,d)$ with $a\in V(B)$. The initial charge of $z$ is $-8$, and $z$ receives charge at least $3$ by \cref{rule:cycle}. So it suffices that $z$ receives charge at least $5$ from the four faces at $z$. A 4-face gives $2$, a $5^+$-face gives $3$, and a 3-face gives $1$ if it gives no charge to a 5-vertex. As $z$ lies on a $4^+$-face, we may assume that a 3-face $zvw$ gives charge to a 5-vertex $v$.
By \cref{lem:five} the vertex $v$ has no neighbor on $B$. So $zvw$ is $zbc$ or $zcd$. The face across $vw$ is a $4^-$-face by \rulep{small}{b}, and so the face across $zw$ is a $5^+$-face, since otherwise $z$ and $v$ form \cfgp{lowedge}{b}, a contradiction.
If only one of $zbc$ and $zcd$ gives charge to a 5-vertex, then $z$ receives at least $3+1+1$ from the other three faces. If both of them do, then these $5^+$-faces are the two faces at $za$, and $z$ receives $3+3$ from them.

\emph{Case 3: $z$ is a 3-vertex with $k\ge1$ neighbors on $B$.} The initial charge of $z$ is $-11$, and $z$ receives charge $k+2\ge3$ by \cref{rule:cycle}.
We have $k\le2$. Otherwise the three 3-cycles $zb_ib_j$ bound 3-faces by \cref{eq:threecycles}, since $z$ belongs to no rim. So $z$ is the only vertex off $B$, a contradiction.
So there are two faces $f$ at $z$ that contain an edge $zb_i$ with $b_i\in V(B)$ and an edge $zu$ with a vertex $u$ off $B$. For each of them $z$ receives charge at least $4$.
\begin{itemize}
\item If $f$ is a $4^+$-face, then $f$ gives $4$ by \rulep{faces}{a}.
\item If $f$ is the 3-face $zb_iu$, then $f$ gives $1$, and by \rulep{small}{a} the vertex $u$ gives at least the charge that it has received by \cref{rule:cycle}, which is at least $3$.
\end{itemize}
So $z$ receives charge at least $3+4+4=11$, unless both faces are 3-faces with the same vertex $u$, whose charge we have counted twice. Then $z$ and $u$ have two common neighbors on $B$, and $z$ lies only on 3-faces, again by \cref{eq:threecycles}. So $z$ receives $4$ by \cref{rule:cycle}, at least $4$ from $u$, and $3$ from its 3-faces.

\emph{Case 4: $z$ is a center whose rim $abc$ is disjoint from $B$.} The initial charge of $z$ is $-11$, and $z$ receives $3$ from its 3-faces. So it suffices that $z$ receives charge at least $8$ from its neighbors and by \rulep{faces}{b}.
Since $z\in Z$, at least two rim vertices lie on $4^+$-faces. By \cref{lem:facial,cor:near} the rim $abc$ is the only separating 3-cycle through $a$, $b$, or $c$. So $M(a)+M(b)+M(c)+r\ge8$, where $r$ is the number of rim edges $e$ such that the face of $G$ across $e$ from $z$ is a $6^+$-face, since otherwise $z$ forms \cfgp{units}{c}, a contradiction.

By \rulep{small}{a} each rim vertex $v$ gives charge at least $M(v)$ to $z$, since both faces at $zv$ are 3-faces.
Moreover, $z$ receives charge $r$ by \rulep{faces}{b}, since each of the $r$ faces of $G$ corresponds to a $6^+$-face of $\Gred$ by \cref{lem:reduced}(a),(c).
\end{proof}

\subsection{\texorpdfstring{After \cref{rule:comp}: components outside the heavy sets}{After (R4): components outside the heavy sets}}\label{sec:components}

In this subsection we count the vertices in a component $C$ of $R[X]$ and the 3-faces at $V(C)$ together, if $C$ is contained in no heavy set and in no set $P_x$ from \cref{sec:two}. Their charge after \cref{rule:faces} is $\sigma(C)$. The next lemma concerns the 4- and 5-vertices near $C$.

\begin{lemma}\label{lem:beside}
Let $U$ be a linked set, let $w\in U\cap X$, and let $v\in Z$ be a 4- or 5-neighbor of $w$. If $U$ contains a $5^-$-vertex different from $v$, then one of the following statements holds.
\begin{enumerate}[label=\textup{(\alph*)}]
\item We have $M(v)\ge4$, and $v$ receives no charge from 3-faces by \cref{rule:small}.
\item We have $v=(a,b,w,d,e)$, where the face between $e$ and $a$ is the only $4^+$-face at $v$. So $\Gamma$ joins $v$ to $w$.
\end{enumerate}
\end{lemma}

\begin{proof}
Let $vwb$ and $vwd$ be the 3-faces at $vw$, and let $f_b$ and $f_d$ be the faces across $vb$ and $vd$ from $w$. The vertex $v$ lies on a $4^+$-face, it is facial, and it is not a rim vertex by \cref{cor:near}(b). So $w$ is not a center, and hence $d(w)\ge4$.
Moreover, all faces of $G$ at $w$ are $4^-$-faces, as we have seen in the proof of \cref{lem:hlist}(a).

First suppose that $f_b$ or $f_d$ is a $4^-$-face. We show that (b) holds. By symmetry we may assume that $f_b$ is a $4^-$-face. Then $U'=U\cup\{v\}$ is restorable, by \cref{thm:lists} if $v\in U$, and by \cref{lem:add} for $t=v$, $h=w$, and $s=b$ otherwise. We check the hypotheses of \cfgp{listpair}{a} for $U'$, $u_1=w$, and $u_2=v$.
\begin{itemize}
\item The set $U'$ contains no 3-vertex, by \cref{cfg:listfive} if $d(v)=5$ and by \cref{cor:heavycut} if $d(v)=4$.
\item We have $d(w)=6$ by \cref{eq:lowX} for $u=w$, since $f_b$ is a $4^-$-face.
\item The vertex $w$ is facial. Indeed, $\dist(x,w)\ge3$ for every 2-vertex $x$, since otherwise $x$ and $U'$ form \cfgp{neartwo}{a}, a contradiction. So by \cref{lem:facial} it suffices that $w$ has no 3-neighbor. This follows from \cref{eq:heavycut}, since $U'$ contains $v$ and another $5^-$-vertex, but no 3-vertex.
\end{itemize}
So $f_b$ and $f_d$ are 3-faces, since otherwise $U'$ forms \cfgp{listpair}{a}, a contradiction. Hence $v$ lies on four 3-faces. As $v$ also lies on a $4^+$-face, we have $d(v)=5$, and (b) holds.

Now suppose that $f_b$ and $f_d$ are $5^+$-faces. Then $M(v)\ge4$. If $d(v)=5$, then every 3-face at $v$ has a common edge at $v$ with $f_b$ or $f_d$, and so it gives no charge to $v$ by \rulep{small}{b}.
Let $d(v)=4$. By \cref{eq:touch} we have $\ch(v)\ge4-6=-2$, and we may assume that $v$ has no neighbor on $B$, since otherwise $\ch(v)>0$.
The faces across $vw$ and $bw$ from $vwb$ contain $w$, so they are $4^-$-faces. Hence $v$ is close to $b$. Moreover, $d(b)=6$, since otherwise $d(b)\in\{4,5\}$ by \cref{lem:adjacency}(a), and $v$ and $b$ form \cfgp{lowedge}{a} or \cfgp{lowedge}{b}, a contradiction. Since $b$ lies on the $5^+$-face $f_b$, we have $M(b)\ge1$. The same holds for $d$. So $v$ receives the missing charge from $b$ and $d$ by \rulep{small}{c}, and it receives nothing from 3-faces.
\end{proof}

\begin{lemma}\label{lem:components}
If a component $C$ of $R[X]$ is contained in no heavy set and in no set $P_x$, then the vertices in $C$ and the 3-faces at $V(C)$ together have charge at least $0$ in the end.
\end{lemma}

\begin{proof}

\emph{The charge that is given.} A vertex $u$ in $C$ gives charge only by \rulep{small}{a}, since $u\notin Z$ and $M(u)=0$.
It gives the charge that it has received by \cref{rule:cycle}, which does not belong to $\sigma(C)$, to a 3-neighbor $z$. If $u$ has another 3-neighbor $z'$, then $zuz'$ with $U=\{z\}$ forms \cref{cfg:listnear}, a contradiction.

So we only have to consider the charge that the 3-faces at $V(C)$ give by \cref{rule:small}. We show that it is at most $\sigma(C)$, or, in Case 3, that a 4-vertex in $C$ receives the missing charge. Recall that $\sigma(C)\ge c-4\df(C)$ with $c$ as in \cref{lem:count}. As $C$ is contained in no heavy set, we have $\df(C)\le\df(K_C)\le2$, and so $C$ contains no center. So if $C$ is a complete graph with $n$ vertices, then $n\le3$ and $c\ge n+3$ by \cref{lem:count}(a).

Let $S$ be the set of the vertices that receive charge from these 3-faces. We say that they receive it \emph{from} $C$. They are $5^-$-vertices in $Z$ with a neighbor in $C$. For $v\in S$ let $\mu(v)=\mu_{V(C)}(v)=\min\{\df(v),|N(v)\cap V(C)|\}$. So $\mu(v)\ge1$. The set $V(C)$ is linked by \cref{lem:hlist}(b). So by \cref{cor:heavycut} and \cref{cfg:heavycut}
\begin{equation}\label{eq:requests}
\df(C)+\sum_{v\in S}\mu(v)\le4\qquad\text{and}\qquad\df(C)+\df(z)+\sum_{v\in S\setminus\{z\}}\mu(v)\le4\quad\text{for every $z\in S$.}
\end{equation}

\emph{Every $v\in S$ receives charge at most $3$ from $C$, and at most $2$ if $v$ has only one neighbor in $C$.} For a 5-vertex the first bound is part of \cref{lem:five}, and a 3- or 4-vertex in $Z$ lies on at most three 3-faces, since a 4-vertex in $Z$ lies on a $4^+$-face. If $v$ has only one neighbor in $C$, then only two 3-faces at $v$ have a vertex in $C$.

\emph{If $S$ contains a 3-vertex or $\df(K_C)>0$, then $|S|\le2-\df(C)$.} If $S$ contains a 3-vertex $z$, then this follows from the second inequality in \cref{eq:requests}, since $\mu(v)\ge1$ for every $v\in S$.
Now let $S$ contain no 3-vertex, and let $\df(K_C)>0$. If $v\in S\setminus K_C$, then $\Gamma$ joins $v$ to no vertex of $C$, and so $v$ receives no charge from 3-faces by \cref{lem:beside} for $U=K_C$, a contradiction. So $S\subseteq K_C$, and $|S|\le\df(K_C)-\df(C)\le2-\df(C)$.

\emph{Case 1: $\df(C)=0$.} If $|S|\le2$, then the given charge is at most $3+3$, and at most $2+2$ if $C$ has only one vertex. This suffices, since $\sigma(C)\ge6$ and $\sigma(C)\ge4$, respectively.

Now let $|S|\ge3$. Then $S$ contains no 3-vertex, and $\df(K_C)=0$. So $S$ is disjoint from $K_C$. Let $v\in S$ be a 5-vertex that receives charge at least $2$ from 3-faces. By \cref{lem:five} it has no neighbor on $B$ and lies on only one $4^+$-face. This is a $5^+$-face, since otherwise $v\in Y$ and hence $v\in K_C$. Let $v=(a,b,c,d,e)$, where this face lies between $e$ and $a$. By \rulep{small}{b} only $vbc$ and $vcd$ give charge to $v$. As $v\notin K_C$, we have $c\notin V(C)$. So if both of them have a vertex in $C$, then $C$ contains $b$ and $d$, which are not adjacent, since $v$ is facial.
So every 5-vertex in $S$ receives charge at most $2$ from $C$, and at most $1$ if $C$ is a complete graph.

If $C$ is not a complete graph, then every $v\in S$ receives charge at most $2\mu(v)$, and by \cref{eq:requests} the given charge is at most $8\le\sigma(C)$.
Now let $C$ be a complete graph with $n$ vertices, so $\sigma(C)\ge n+3$. If $S$ contains only 5-vertices, then the given charge is at most $|S|\le4$ by \cref{eq:requests}.
Otherwise $|S|\le3$ by \cref{eq:requests}. The 4-vertices in $S$ are facial by \cref{lem:facial}, and they are close to their neighbors in $C$, since these lie only on 3-faces. So no two of them have a common neighbor $u$ in $C$, since otherwise they and $u$ form \cref{cfg:fourpair}, a contradiction. A 4-vertex in $S$ with $k$ neighbors in $C$ receives charge at most $k+1$ from $C$. So the given charge is at most $n+|S|\le n+3$.

\emph{Case 2: $\df(C)=1$.} Then $|S|\le1$ and $\sigma(C)\ge0$, and so we may assume that $S=\{v\}$. Let $u$ be the 5-vertex of $C$.

Suppose that $u$ and $v$ are adjacent. Then $d(v)\ne3$ by \cref{eq:nothreefive}, since $u$ lies only on 3-faces. So \cref{lem:beside}(b) holds for $U=V(C)$ and $w=u$, contrary to \cref{eq:lowX}.
Hence $v$ has a neighbor in $C$ different from $u$. If $C$ has only two vertices, then this is the only neighbor of $v$ in $C$, and $v$ receives charge at most $2=6-4\le\sigma(C)$. Otherwise it receives charge at most $3=7-4\le\sigma(C)$.

\emph{Case 3: $\df(C)=2$.} Then $S=\emptyset$. So no vertex receives charge from $C$, and we may assume that $\sigma(C)<0$. Then $C$ is a complete graph. Let $C$ have $n$ vertices. So $\sigma(C)\ge n+3-8=n-5$.
By \cref{eq:lowX} no two 5-vertices in $C$ are adjacent. So $C$ contains a 4-vertex $y$, which has $5-n$ neighbors outside $C$. It gives no charge, since it has no 3-neighbor by \cref{lem:adjacency}(a). By \cref{rule:comp} it receives charge $1$ from each of them that is off $B$, and if $k\ge1$ of them belong to $B$, then it has received charge $k+2$ by \cref{rule:cycle}. So $y$ receives charge at least $5-n$, and this is enough.
\end{proof}

\subsection{Heavy sets}\label{sec:heavy}

In this subsection $D$ is a heavy set, and $Z_D=N(D\cap X)$.
By \cref{eq:Rclosed} the set $D\cap X$ consists of the vertices of certain components $C_1,\dots,C_\ell$ of $R[X]$, and so $Z_D\cap X=\emptyset$.
By the definition of $\Gamma$ every vertex in $D\cap Z$ belongs to $Z_D$ and lies on exactly one $4^+$-face.
So the centers in $D$ belong to $X$, and the other 3-vertices in $D$ belong to $Y$.
Let $L_D$ consist of the vertices in $D\cup Z_D$ off $B$ and of the 3-faces at $D$.
By \cref{lem:heavy} these vertices and faces together have charge at least $0$ in the end. In its proof the vertices in $Z_D$ contribute charge, and \cref{lem:around} gives a lower bound for it.

\begin{lemma}\label{lem:near}
\begin{enumerate}[label=\textup{(\alph*)}]
\item We have $\df(D)\in\{3,4\}$, and $\dist(x,D)\ge4$ for every 2-vertex $x$.
\item No $4^-$-vertex outside $D$ has a neighbor in $D$.
\item All neighbors of the 3-vertices in $D$ are 6-vertices off $B$. Every center in $D$ has at least two neighbors in $D\cap X$.
\item Every vertex in $Z_D$ off $B$ lies on a $4^+$-face.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) The set $D$ is linked by \cref{lem:hlist}(b), and $\df(D)\ge\df(K_C)\ge3$ for some component $C$ of $R[X]$. So $\df(D)\le4$ by \cref{cor:heavycut}.
If $\dist(x,D)\le3$ for a 2-vertex $x$, then $x$ with $U=D$ forms \cfgp{neartwo}{a}, a contradiction.

(b) Every $v\in N(D)$ satisfies $\df(v)\le4-\df(D)\le1$ by \cref{eq:heavycut}.

(c) Let $z$ be a center in $D$. By \cref{cor:near} its neighbors are 6-vertices without 2-neighbors. As $z\in X$, none of them belongs to $B$, and at most one of them lies on a $4^+$-face. So at least two of them belong to $X$, and hence to $D$ by \cref{eq:Rclosed}.
Every other 3-vertex $z$ in $D$ belongs to $Y$. So its neighbors are off $B$, and each of them lies on a 3-face with $z$. Hence they are 6-vertices by \cref{lem:adjacency}(a) and \cref{eq:nothreefive}.

(d) Let $v\in Z_D$ be off $B$. By (a) it is not a neighbor of a 2-vertex. If it is a center, then $v\in D$ by (b), and so $v\in X$, a contradiction. As $v\notin X$, it lies on a $4^+$-face.
\end{proof}

By \cref{lem:near}(a) and \cref{lem:reduced}(b) we need not distinguish between the faces of $G$ and $\Gred$ at the vertices of $D\cup N(D)$.

\begin{lemma}\label{lem:hub}
Let $h\in D\cap X$, and let $w\in D$ be a $5^-$-vertex that $\Gamma$ joins to $h$. Then $d(h)=6$. If $\Gamma$ joins $h$ to another $5^-$-vertex $w'\in D$, then $d(w)=d(w')=5$, and $\Gamma$ joins $h$ to no third $5^-$-vertex in $D$.
\end{lemma}

\begin{proof}
By \cref{lem:near}(c) we have $d(h)\ne3$, and $d(h)=6$ if $d(w)=3$.
If $d(w)\ge4$, then $hw$ is a link by \cref{lem:hlist}(b), and all faces of a link are $4^-$-faces. So $d(h)=6$ by \cref{eq:lowX}.

Now let $w'$ be as in the lemma, and let $d(w)\le d(w')$.
First suppose that $d(w)=3$. Then $d(w')=5$, since $\df(D)\le4$. The vertex $h$ lies only on 3-faces, and $w'$ is facial by \cref{lem:facial}. The neighbors of $w$ are off $B$ by \cref{lem:near}(c). So by \cref{lem:facial,cor:near} every separating 3-cycle through one of them consists of the three neighbors of $w$. Hence $w$, $h$, and $w'$ form \cref{cfg:threefive}, a contradiction.

So $d(w)\ge4$, and $D$ contains no 3-vertex, since $\df(D)\le4$. Hence $h$ has no 3-neighbor by \cref{lem:near}(b), and $h$ is facial by \cref{lem:near}(a) and \cref{lem:facial}.
If $d(w)=4$, or if $w'$ is not opposite to $w$ in the rotation at $h$, then $h$, $w$, and $w'$ with $U=D$ form \cfgp{listpair}{b}, a contradiction. So $d(w)=d(w')=5$, and $w'$ is opposite to $w$. Hence there is no third such vertex.
\end{proof}

To bound $|Z_D|$ from below, we count the 3-faces at the vertices in $D\cap X$. For a subgraph $F$ of $R$ with $n$ vertices and $m$ edges let $p(F)=3n-m+1-\df(V(F))$. In the proof of \cref{lem:around} every $C_i$ contributes the number $p(C_i)$.

\begin{lemma}\label{lem:perimeter}
Suppose that every $C_i$ has only one face that is not a 3-face of the region. Then $\sum_ip(C_i)$ is at least $6$ if $D$ contains at least two $5^-$-vertices, and at least $4$ otherwise.
\end{lemma}

\begin{proof}
All edges of $C_i$ belong to $\Gamma$. So by \cref{lem:hub}
\begin{equation}\label{eq:apart}
\begin{minipage}{.84\linewidth}
the $5^-$-vertices in $C_i$ are pairwise nonadjacent, and if two of them have a common neighbor in $C_i$, then both of them are 5-vertices.
\end{minipage}
\end{equation}
By \cref{lem:count}(a) with $h=1$ the number $p(C_i)+\df(C_i)$ is $4$, $6$, or $7$ if $C_i$ is a complete graph with one, two, or more vertices, respectively, and it is at least $8$ otherwise. A complete graph $C_i$ contains at most one $5^-$-vertex by \cref{eq:apart}, and if this is a 3-vertex, then $C_i$ has at least three vertices by \cref{lem:near}(c). So $p(C_i)\ge4$, unless $C_i$ consists of a single 4- or 5-vertex, and $p(C_i)\ge2$ in all cases.

Since $D$ is a heavy set, we may assume that $\df(K_{C_1})\ge3$. Then $C_1$ does not consist of a single 4- or 5-vertex, since otherwise $K_{C_1}$ would contain no other vertex by \cref{lem:hub}. So $p(C_1)\ge4$, and the sum is at least $4+2$ if $\ell\ge2$. Hence we may assume that $\ell=1$ and that $D$ contains at least two $5^-$-vertices.

Let $C=C_1$, and let $W$ be the set of the $5^-$-vertices in $D$. By \cref{lem:near}(a) we have $\df(W)\ge3$, and by \cref{lem:hub} the graph $\Gamma$ joins every vertex in $W\setminus V(C)$ to a 6-vertex of $C$.

\emph{Case 1: $C$ is a complete graph.} Then $C$ has at least two 6-vertices. Otherwise $\Gamma$ joins its only 6-vertex to all vertices in $W$, contrary to \cref{lem:hub}, since $\df(W)\ge3$. So $p(C)\ge6$ if $C$ contains no vertex in $W$. Otherwise $\Gamma$ joins the vertex $u$ of $C$ in $W$ and another vertex in $W$ to the same 6-vertex of $C$. So $d(u)=5$ by \cref{lem:hub}, and $p(C)\ge7-1$.

\emph{Case 2: $C$ is not a complete graph.} Suppose that $p(C)\le5$. Then $\df(C)\ge3$, and so $C$ contains at least two vertices in $W$. Otherwise it contains a 3-vertex, and $D$ contains a 5-vertex in $Z$, which lies on a $4^+$-face. So $D$ forms \cref{cfg:listfive}, a contradiction.
Let $F$ be a connected induced subgraph of $C$ with as few vertices as possible such that $F$ contains at least two vertices in $W$, only one face $\Phi$ of $F$ is not a 3-face of the region, and $p(F)\le5$.
If $F$ contained a rim without its center, then the interior of the rim would be another such face, since $B$ lies in $\Phi$. So we can apply \cref{lem:count}(a) to $F$, and for the same reason to $F-v$ below.
By \cref{eq:apart} the graph $F$ is not complete, and so $p(F)\ge8-\df(V(F))$. Hence $\df(V(F))\ge3$.

Let $F$ have $n$ vertices and $m$ edges, and let $q$ be the length of the boundary walk of $\Phi$. For a vertex $v$ of $F$ let $d_F(v)$ be its degree in $F$, and let $s(v)$ be the number of times that $v$ occurs on this walk. By Euler's formula $F$ has $m-n+1$ other faces, and so $2m=3(m-n+1)+q$. It follows that
\[
\sum_{v\in V(F)}\bigl(d(v)-d_F(v)-2s(v)\bigr)=6n-\df(V(F))-2m-2q=6-\df(V(F))\ge2.
\]
If $s(v)=0$, then all faces of $F$ at $v$ are 3-faces of the region. So $F$ contains all neighbors of $v$, and the term of $v$ in this sum is $0$.
If $s(v)\ge2$, then $d_F(v)\ge s(v)$, and the term of $v$ is at most $6-3s(v)\le0$.

Let $v$ be a vertex with a positive term $t$. Then $s(v)=1$ and $d(v)-d_F(v)=t+2$. So $F-v$ is connected, only one of its faces is not a 3-face of the region, and $p(F-v)=p(F)-3+d_F(v)+\df(v)=p(F)+1-t\le6-t\le5$. By the choice of $F$ the graph $F-v$ contains only one vertex $w\in W$, and $v\in W$.
As $\df(v)+\df(w)\ge3$, the vertices $v$ and $w$ are not both 5-vertices. So by \cref{eq:apart} they are not adjacent and have no common neighbor in $F$. Hence $F-v$ is not a complete graph, and $6-t\ge p(F-v)\ge8-\df(w)\ge5$ by \cref{lem:count}(a). So $t=1$ and $\df(w)=3$.
As the sum is at least $2$, there is another vertex with a positive term. It also belongs to $W$, so it is $w$, and by the same argument $\df(v)=3$, contrary to $\df(D)\le4$.
\end{proof}

Let $J_0$ be the subgraph of $R$ formed by the vertices and edges of the 3-faces at $D\cap X$. Its vertices are those in $(D\cap X)\cup Z_D$, and it is connected, since $D$ is connected in $\Gamma$.
For every 3-face of the region with exactly two edges in $J_0$ we add its third edge, which only cuts off 3-faces from the faces of $J_0$. Let $J$ be the resulting graph, see \cref{fig:around}, and let $\mathcal F$ be the set of the faces of $J$ that contain a $4^+$-face of the region or the outer face of $R$. So every face of $J_0$ contains at most one face in $\mathcal F$.

For $f\in\mathcal F$ let $V_f$ be the set of the vertices on $f$. They belong to $Z_D$, since the vertices in $D\cap X$ lie only on 3-faces. Every vertex in $Z_D$ belongs to a set $V_f$, since it lies on a $4^+$-face by \cref{lem:near}(d) or on the outer face of $R$.

Every edge of $J_0$ lies on a 3-face at $D\cap X$. If $w\in Z_D$ is adjacent to $u\in D\cap X$, then both faces at $wu$ are such 3-faces. So if $w$ lies on two other faces of $J_0$, then on both sides between them there are at least two 3-faces at $D\cap X$. As $w$ lies on at most six faces of $R$, there is no third face of this kind, and each of the two contains only one face of $R$ at $w$. If this is a 3-face of the region, then it has at least two edges in $J_0$, and so it is a face of $J$ that does not belong to $\mathcal F$. Hence we obtain the following.
\begin{equation}\label{eq:twofaces}
\begin{minipage}{.84\linewidth}
A vertex $w\in Z_D$ belongs to at most two sets $V_f$. If it belongs to two, then $d(w)=6$, $w$ has at least two neighbors in $D\cap X$, and $w$ lies on two faces of $R$ that are $4^+$-faces or the outer face.
\end{minipage}
\end{equation}

\begin{lemma}\label{lem:around}
We have $\sum_{f\in\mathcal F}|V_f|\ge6$. If $D$ contains at least two $5^-$-vertices and $V(B)\not\subseteq Z_D$, then this sum is at least $8$.
\end{lemma}

\begin{figure}[ht]
\centering
\begin{tikzpicture}[graph,x=.8cm,y=.8cm]
% one closed walk around C
\begin{scope}
\fill[pool!16] (0,0) circle [radius=.58];\node at (0,0) {$C$};
\foreach \i in {0,...,7} {\coordinate (n\i) at (45*\i:1.2);\draw (n\i)--(45*\i:.58);}
\draw (n0)--(n1)--(n2)--(n3)--(n4)--(n5)--(n6)--(n7)--cycle;
\foreach \i in {0,...,7} \node[dot] at (n\i) {};
\node at (1.85,0) {$f$};
\end{scope}
% two 4-cycles, one inside the other
\begin{scope}[xshift=6.6cm]
\draw[draw=pool!16,line width=13pt] (-1.42,.27)--(-1.2,-.4)--(0,-.85)--(1.2,-.4)--(1.42,.27);
\node at (0,-.85) {$C$};
\coordinate (w) at (0,1.4);\coordinate (r1) at (-.78,.4);\coordinate (r2) at (0,-.2);\coordinate (r3) at (.78,.4);
\coordinate (l1) at (-2.7,0);\coordinate (l2) at (0,-1.55);\coordinate (l3) at (2.7,0);
\draw (w)--(l1)--(l2)--(l3)--cycle (w)--(r1)--(r2)--(r3)--cycle;
\draw (w)--(-1.25,.45) (w)--(1.25,.45) (r1)--(-1.15,.27) (r3)--(1.15,.27) (r2)--(0,-.57);
\draw (l1)--(-1.6,0) (l3)--(1.6,0) (l2)--(0,-1.13);
\foreach \n in {l1,l2,l3,r1,r2,r3} \node[dot] at (\n) {};
\ptv{w}{above}{w}\node at (0,.45) {$f$};\node at (-2.05,-1.05) {$f'$};
\end{scope}
\end{tikzpicture}
\caption{The graph $J$ if $D\cap X$ is the vertex set of one component $C$. In the first figure $\mathcal F=\{f\}$ and $|V_f|=8$. In the second figure $\mathcal F=\{f,f'\}$ and $|V_f|=|V_{f'}|=4$, and $w$ belongs to both sets.}\label{fig:around}
\end{figure}

\begin{proof}
\emph{Step 1: every $f\in\mathcal F$ satisfies $|V_f|\ge4$ or $V_f=V(B)$.} Suppose that $|V_f|\le3$. Then $f$ is bounded by a 3-cycle $T$, since $J$ is connected and contains a 3-cycle. If $T\ne B$, then by \cref{eq:threecycles} the interior of $T$ contains only 3-faces and at most one vertex, which is a center. So $f$ is the exterior of $T$, and this center is the only vertex in $D\cap X$, contrary to \cref{lem:near}(c).

\emph{Step 2: conclusion.} If $\mathcal F$ contains at least two faces, then the lemma follows from Step 1. So let $\mathcal F=\{f\}$. Then $V_f=Z_D$.

Let $\Phi$ be a face of $C_i$ that is not a 3-face of the region. It is not a face of $R$, since the vertices of $C_i$ lie only on 3-faces. As $R$ is connected and $C_i$ is an induced subgraph, $\Phi$ contains a neighbor of $C_i$. This neighbor lies on $f$, and so $f$ is contained in $\Phi$. Hence $C_i$ has only one such face, and \cref{lem:perimeter} applies.

Let $C_i$ have $n_i$ vertices and $m_i$ edges. By the proof of \cref{lem:count}(b) the number of 3-faces at $V(C_i)$ is at least $6n_i-\df(C_i)-2m_i+(m_i-n_i+1)=2n_i+p(C_i)$. They are faces of $J$, and no 3-face has vertices in two of the graphs $C_i$.
As $J$ is connected, Euler's formula yields $2|V(J)|=4+\sum_g(|g|-2)$, where $|g|\ge3$ is the length of the boundary walk of a face $g$ of $J$. All vertices in $Z_D$ lie on $f$, and so $|f|\ge|Z_D|$. Hence
\[
2|Z_D|+2\sum_in_i=2|V(J)|\ge4+(|Z_D|-2)+\sum_i\bigl(2n_i+p(C_i)\bigr).
\]
So $|V_f|=|Z_D|\ge2+\sum_ip(C_i)$, and the lemma follows from \cref{lem:perimeter}.
\end{proof}

\begin{lemma}\label{lem:heavy}
The vertices and faces in $L_D$ together have charge at least $0$ in the end.
\end{lemma}

\begin{proof}
\emph{The vertices in $D$ and the 3-faces at $D$.} We apply \cref{lem:count} to the graph $R[D]$. It is connected, since $D$ is connected in $\Gamma$, and by \cref{lem:near}(b) it contains every center whose rim it contains.
We have $\dred(v)=d(v)$ for every $v\in D$ by \cref{lem:near}(a), and $j=|D\cap Z|$, since every vertex in $D\cap Z$ lies on exactly one $4^+$-face. So the charge after \cref{rule:faces} is at least $c+|D\cap Z|-4\df(D)$ with $c$ as in \cref{lem:count}.

\emph{Each vertex $w\in Z_D\setminus D$ contributes additional charge at least $1$, and at least $2$ if it belongs to two sets $V_f$.}
\begin{itemize}
\item Let $w\in V(B)$. A vertex in $D\cap X$ with $k\ge1$ neighbors on $B$ receives charge $k+2$ by \cref{rule:cycle}, and we count $1$ of it for each of these neighbors. So we count at least $1$ for $w$, and at least $2$ if $w$ belongs to two sets $V_f$, by \cref{eq:twofaces}.
\item Let $w$ be a 6-vertex off $B$. By \cref{lem:near}(a),(d) it lies on a $4^+$-face and has no 2-neighbor. If $w$ belongs to two sets $V_f$, then it lies on two $4^+$-faces by \cref{eq:twofaces}, and $\ch(w)\ge M(w)\ge2$ by \cref{eq:touch}. If $\ch(w)<1$, then again by \cref{eq:touch} the vertex $w$ has no neighbor on $B$ and lies on one 4-face and otherwise on 3-faces. So $w\in Y$, and $\Gamma$ joins $w$ to a vertex in $D\cap X$, contrary to $w\notin D$.
\item Let $w$ be a 5-vertex off $B$. By \cref{eq:twofaces} it belongs to only one set $V_f$. As $w\notin D$, the graph $\Gamma$ does not join $w$ to its neighbors in $D\cap X$. So $M(w)\ge4$ by \cref{lem:beside} for $U=D$, and $\ch(w)\ge4-3$ by \cref{eq:touch}.
\end{itemize}
By \cref{lem:near}(b) there are no other vertices in $Z_D\setminus D$.

\emph{The charge of $L_D$.} No vertex belongs to three sets $V_f$ by \cref{eq:twofaces}, and the vertices in $D\cap Z$ belong to only one, since they are off $B$ and lie on only one $4^+$-face. So after \cref{rule:faces,rule:cycle} this charge is at least $c-4\df(D)+\sum_{f\in\mathcal F}|V_f|$.

First suppose that $D$ contains only one $5^-$-vertex. This is a 3-vertex, and $\df(D)=3$. By \cref{lem:near}(c) and the definition of $\Gamma$ it has a neighbor in $D$. So $c\ge6$, and by \cref{lem:around} the charge is at least $6-12+6=0$.

Now suppose that $D$ contains at least two $5^-$-vertices. We show that $R[D]$ is not a complete graph. Otherwise let $h\in D\cap X$. Then $\Gamma$ joins $h$ to every other vertex $v$ in $D$. This is clear if $v\in X\cup Y$. Otherwise $v$ is a 5-vertex in $Z$ on only one $4^+$-face, and it follows from \cref{lem:beside} for $U=D$. So by \cref{lem:hub} the only $5^-$-vertices in $D$ are two 5-vertices, contrary to $\df(D)\ge3$.

Hence $c\ge8$. If $V(B)\not\subseteq Z_D$, then by \cref{lem:around} the charge is at least $8-4\df(D)+8$. Otherwise a vertex in $D\cap X$ has a neighbor on $B$, and we have counted only $k$ of its charge $k+2$. So the charge is at least $8-4\df(D)+6+2$. In both cases it is at least $4$ if $\df(D)=3$, and at least $0$ if $\df(D)=4$.

\emph{The charge that $L_D$ gives by the other rules.} We only have to consider charge that a $5^-$-vertex $z$ outside $L_D$ receives from a vertex in $L_D$ or from a 3-face at $D$.

If $d(z)\le4$, then no neighbor of $z$ belongs to $D$ by \cref{lem:near}(b). So $z$ receives the charge from a neighbor $v\in Z_D$, and $v$ has a neighbor $u\in D\cap X$. As $uv$ lies on two 3-faces, $uvz$ with $U=D$ forms \cref{cfg:listnear}, a contradiction.

So $d(z)=5$, and $z$ receives charge only from 3-faces at $D$. This charge is at most $3$ by \cref{lem:five}. As $z$ has a neighbor in $D$, \cref{cor:heavycut} for $U=D$ yields $\df(D)=3$, and $z$ is the only such vertex. If $D$ contains at least two $5^-$-vertices, then this suffices, since we have found charge at least $4$ above.

Otherwise the only $5^-$-vertex in $D$ is a 3-vertex, and it is not adjacent to $z$ by \cref{lem:near}(c). So $z$ receives charge from a 3-face $zhs$ with a 6-vertex $h\in D$. All faces at $h$ are $4^-$-faces, since $h\in X\cup Y$, and the faces across $zh$ and $zs$ are $4^-$-faces by \rulep{small}{b}. So $D\cup\{z\}$ is restorable by \cref{lem:add} for $t=z$. As $z\in Z$ lies on a $4^+$-face, this set forms \cref{cfg:listfive}, a contradiction.
\end{proof}
\subsection{Every vertex and every face is counted once}\label{sec:once}

We show that the sets of vertices and 3-faces that we have counted together are disjoint, and that no other vertex and no other 3-face gives too much charge.

\begin{lemma}\label{lem:classes}
Let $D$ and $D'$ be two different heavy sets. Then $L_D$ and $L_{D'}$ are disjoint.
\end{lemma}

\begin{proof}
As $L_D$ consists of vertices in $D\cup N(D)$ and of 3-faces at $D$, it suffices to show that $\dist(D,D')\ge3$.

Suppose that $\dist(D,D')\le2$. Let $U_1\subseteq D$ and $U_2\subseteq D'$ be sets with $\dist(U_1,U_2)\le2$ such that each $U_i$ is connected in $\Gamma$ and contains a set $W_i$ that consists of a single 3-vertex or is a set $K_C$ without 3-vertices and with $\df(K_C)\ge3$. For example, $D$ and $D'$ are such sets. We choose $U_1$ and $U_2$ such that $|U_1|+|U_2|$ is as small as possible.
The edges of $\Gamma$ are links by \cref{lem:hlist}(b). We show that, possibly after we interchange $U_1$ and $U_2$, no vertex in $U_2$ is adjacent to a vertex in $U_1$ or lies on a face of a link of $\Gamma$ with both ends in $U_1$.

\emph{Case 1: $U_1\ne W_1$ or $U_2\ne W_2$.} By symmetry let $U_1\ne W_1$. As $W_1$ and $U_1$ are connected in $\Gamma$, there is a vertex $v\in U_1\setminus W_1$ such that $U_1\setminus\{v\}$ is still connected in $\Gamma$. So $\dist(U_1\setminus\{v\},U_2)\ge3$ by the choice of $U_1$ and $U_2$. Hence every link of $\Gamma$ with both ends in $U_1$ has an end whose distance from $U_2$ is at least $3$. But a vertex that is adjacent to an end of a link or lies on one of its faces has distance at most $2$ from both ends. So no such vertex belongs to $U_2$.

\emph{Case 2: $U_1=W_1$ and $U_2=W_2$.} If $U_i$ has more than one vertex, then it is a set $K_C$ without 3-vertices. As $\df(K_C)\ge3$, it contains at least two $5^-$-vertices, and every vertex in $U_i\cap Z$ lies on only one $4^+$-face. So \cref{lem:beside}(b) holds for $U_i$ and each of these vertices, and all faces of the links of $\Gamma$ with both ends in $U_i$ are 3-faces. Hence it suffices to show that no edge joins $U_1$ and $U_2$.

Suppose that $x_1\in U_1$ and $x_2\in U_2$ are adjacent. By \cref{eq:Rclosed} they do not belong to $X$, and by \cref{lem:near}(b) they are not 3-vertices. So they are 5-vertices as in \cref{lem:beside}(b). Let $x_1=(a,b,c,d,e)$ with $c\in U_1\cap X$, where the $4^+$-face at $x_1$ lies between $e$ and $a$. By \cref{eq:Rclosed} the vertex $x_2$ is not adjacent to $c$, and so by symmetry we may assume that $x_2=a$. Then $x_1x_2$ lies on the 3-face $x_1x_2b$ and on the $4^+$-face at $x_1$, which is also the one at $x_2$. So $x_2=(x_1,b,c',d',e')$ with $c'\in X$. As $c'$ lies only on 3-faces, $x=x_1$ and $y=x_2$ with $w=b$ and $z=c'$ form \cfgp{lowedge}{d}, a contradiction.

\emph{Conclusion.} Now $U_1$ and $U_2$ have a common neighbor $t\notin U_1\cup U_2$. Every vertex in $U_1\cup U_2$ lies on at most one $4^+$-face. So $t$ lies on 3-faces $tu_1s_1$ and $tu_2s_2$ with $u_1\in U_1$ and $u_2\in U_2$, and $U_1$, $U_2$, and $t$ form \cref{cfg:commoncontact}, a contradiction.
\end{proof}

\begin{lemma}\label{lem:twoonce}
Let $x$ be a 2-vertex with a neighbor off $B$. Then $L_x$ is disjoint from every set $L_D$ and from every set $L_{x'}$ with $x'\ne x$.
\end{lemma}

\begin{proof}
\emph{The set $L_D$.} By \cref{lem:near}(a) we have $\dist(x,D)\ge4$. So no vertex in $A_x\cup T_x$ belongs to $D\cup N(D)$. If a vertex in $P_x\cap X$ belonged to $D\cup N(D)$, then $D$ would contain its component of $R[X]$ by \cref{eq:Rclosed}, and hence a neighbor of a vertex in $A_x$, a contradiction. So no vertex and no 3-face in $L_x$ belongs to $L_D$.

\emph{The set $L_{x'}$.} Suppose that a vertex or a 3-face belongs to $L_x$ and to $L_{x'}$.
If it is or contains a vertex in $X$, then both $P_x$ and $P_{x'}$ contain the component $C$ of $R[X]$ with this vertex. So as in \cref{sec:two} the set $V(C)$ is contained in a linked set for which \cref{eq:nearU} holds, and in one for which it holds with $x'$ instead of $x$. Their union $U$ is also linked, and so \cref{eq:nearU} holds for it as well, but $\dist(x',U)\le2$, a contradiction.
Otherwise there are vertices $v\in A_x\cup T_x$ and $v'\in A_{x'}\cup T_{x'}$ that are equal or adjacent. If $v'$ is a neighbor of $x'$, then $\dist(x',v)\le2$, contrary to \cref{eq:nearU} for $U=\{v\}$. Hence $v'\in T_{x'}$, and $v\in T_x$ by symmetry. So $a$ and $b$ are neighbors of $v$, and $\dist(x',v)\le3$. Hence $x$ and $x'$ with $U=\{v\}$ form \cfgp{neartwo}{c}, a contradiction.
\end{proof}

\begin{lemma}\label{lem:once}
\begin{enumerate}[label=\textup{(\alph*)}]
\item Every 3-face of the region gives charge to at most one vertex.
\item Every vertex in $Z$ that belongs to no set $L_D$ and to no set $L_x$ has charge at least $0$ in the end.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) By \cref{lem:adjacency} and \cfgp{lowedge}{a} no 3-face contains two $4^-$-vertices off $B$. By \cref{eq:nothreefive} and \rulep{small}{c} a 3-face that gives charge to a 5-vertex gives no charge to a $4^-$-vertex.
If a 3-face gives charge to two 5-vertices, then the faces across all its edges are $4^-$-faces. So these two 5-vertices form \cfgp{lowedge}{b}, a contradiction.

(b) Let $v$ be such a vertex. Then $v$ has charge at least $0$ after \cref{rule:small} by \cref{lem:five,lem:small}, or it is a 6-vertex. In the second case $v$ lies on a $4^+$-face and $\dred(v)=6$, since otherwise $v$ is a neighbor of a 2-vertex $x$ and belongs to $A_x\subseteq L_x$, and so $\ch(v)\ge M(v)\ge0$ by \cref{eq:touch}. Hence we only have to consider the charge that $v$ gives.

A 5-vertex gives charge to at most one 3-neighbor, and we have considered this in \cref{lem:five}. Apart from this, $v$ gives at most $\ch(v)$ to a single neighbor. For \cref{rule:small} this holds since then $d(v)=6$, and $\ch(v)$ is the sum of $M(v)$ and the charge that $v$ has received by \cref{rule:cycle}, and $M(v)\ge4$ if $v$ lies on two $5^+$-faces.
If $v$ gives charge $1$ to a 4-vertex $y\in X$ by \cref{rule:comp}, then $y$ and $v$ are facial by \cref{lem:facial}, and $v$ lies on a $4^+$-face. By \cref{lem:adjacency}(a) and \cfgp{lowedge}{a} we have $d(v)\ge5$. If $d(v)=5$, then $M(v)\ge4$ by \cref{eq:lowX} for the two 3-faces at $yv$. If $d(v)=6$, then $M(v)\ge1$, since otherwise $y$ and $v$ form \cfgp{units}{b}, a contradiction. Hence $\ch(v)\ge1$ by \cref{eq:touch}.

So let $v$ give charge to at least two neighbors. Every 4-vertex that receives charge from $v$ is close to $v$, by \rulep{small}{c} or since it lies only on 3-faces.

Suppose that $v$ gives charge to a 3-vertex $z$ and to another vertex $u$. By \cref{lem:adjacency} we have $d(v)=6$, and $z$ and $u$ are the only $4^-$-neighbors of $v$.
If $uv$ lies on a $4^-$-face, then $zvu$ with $U=\{z\}$ forms \cref{cfg:listnear}, a contradiction. So both faces at $uv$ are $5^+$-faces, and $u$ is not close to $v$. Hence $u$ is a 3-vertex, and by symmetry both faces at $zv$ are $5^+$-faces as well.
So $v$ gives charge at most $2$ to each of $z$ and $u$ by \rulep{small}{a}. This suffices, since $\ch(v)\ge M(v)\ge4$.

Now suppose that $v$ gives charge to $i\ge2$ of its 4-neighbors and to no 3-neighbor. If an edge between $v$ and one of them lies on a 3-face, then $v$ and two of them form \cref{cfg:fourpair}, a contradiction. So each of these edges lies on two 4-faces, and the 4-neighbors belong to $Z$.
Hence $d(v)=6$ by \rulep{small}{c}, and $i\le3$ by \cref{lem:adjacency}. At least $i+1$ faces at $v$ are 4-faces, and so $\ch(v)\ge M(v)\ge2(i+1)-2=2i$. This suffices, since $v$ gives charge at most $2$ to each of the 4-neighbors.
\end{proof}

\subsection{Concluding the proof}\label{sec:end}

Suppose that the theorem is false. Then the graph $G$ of \cref{sec:minimality} exists. We divide the vertices and faces of $R$ into the following sets and consider their final charge.
\begin{itemize}
\item The vertices of $B$, the outer face, and the $4^+$-faces of the region together have charge at least $-39$ by \cref{lem:deficit}.
\item For every set $L_D$ and for every set $L_x$ the vertices and faces in it together have charge at least $0$ by \cref{lem:heavy,lem:two}.
\item For every component $C$ as in \cref{sec:components} the vertices in $C$ and the 3-faces at $V(C)$ together have charge at least $0$ by \cref{lem:components}.
\item The other vertices belong to $Z$. Each of them and each of the other 3-faces alone has charge at least $0$ by \cref{lem:once}.
\end{itemize}
We show that these sets are disjoint. For the sets $L_D$ and $L_x$ this is \cref{lem:classes,lem:twoonce}.
Let $C$ be a component as in \cref{sec:components}. If a set $L_D$ or $L_x$ contained a vertex in $C$ or a 3-face at $V(C)$, then $C$ would be contained in $D$ by \cref{eq:Rclosed} or in $P_x$ by the definition of $L_x$, a contradiction. Moreover, no 3-face has vertices in two components of $R[X]$.
So we have counted every vertex and every face exactly once, and the sum of all charges is at least $-39$ in the end. But it is $-40$ by \cref{eq:forty}, a contradiction.

\subsection*{Acknowledgements}

%We thank Alexandr V. Kostochka for feedback on the manuscript.
Ilkyoo Choi was supported by the Hankuk University of Foreign Studies Research Fund, the National Research Foundation of Korea (NRF) grant funded by the Korea government (MSIT) (RS-2025-23324220), Institute for Basic Science (IBS-R029-C1), and the Korea Institute for Advanced Study (KIAS) grant funded by the Korea government.

\subsection*{Declaration of LLM use}
The authors used models from OpenAI and Anthropic to assist with mathematical exploration and argument refinement. 
The authors themselves verified all mathematical arguments, revised the exposition, and take full responsibility for the contents of the article.
The authors are revising the manuscript to simplify the arguments and improve the exposition.

\appendix\crefalias{section}{appendix}
\section{The computer programs}\label{app:programs}

The computations in \cref{sec:reducible} are carried out by three computer programs: \texttt{cases.py} verifies that the schemes of each case list cover all possible face lengths, \texttt{certify.py} with its module \texttt{plane.py} finds the tests for the schemes, and \texttt{switch.cpp} verifies that the tests pass. They accompany this paper as supplementary files, together with all tests, schemes, and case lists. \Cref{tab:schemes} contains the names that we use in these files. The file \texttt{README.md}, which belongs to them, describes the input format, shows it for the example in \cref{sec:tools}, and explains why the computer programs verify what we state here.

\paragraph{What is proved by computer.} The computer programs verify that all tests, schemes, and case lists in \cref{tab:schemes} pass. This is used in the proofs of \cref{thm:lists}, of \cref{lem:add}, and of \cref{clm:heavycut,clm:neartwo,clm:listnear,clm:commoncontact,clm:lowedge,clm:units,clm:fourpair,clm:threefive}. The proofs of \cref{clm:listfive,clm:listpair} use the computer only through \cref{cor:heavycut}.

\begin{table}[p]
\centering\small
\begin{tabular}{@{}lllll@{}}
\toprule
Statement & Case & Name & Kind & Schemes\\
\midrule
\cref{cfg:heavycut} & $\df(z)=i$, where $0\le i\le4$ & \test{heavycut/i} & test & \\
\midrule
\cfgp{neartwo}{a} & $\df(U)=1$ & \test{neartwo/a2} & removal scheme & 1\\
 & $\df(U)\in\{2,3,4\}$ & \test{neartwo/a3} & removal scheme & 1\\
\cfgp{neartwo}{b} & edge $ux$ and path $u'py$ & \test{neartwo/b1} & removal scheme & 1\\
 & 3-cycle $xab$ and path $u'py$ & \test{neartwo/b2} & removal scheme & 1\\
 & 3-cycle $xab$ and edge $u'y$ & \test{neartwo/b3} & removal scheme & 1\\
\cfgp{neartwo}{c} & & \test{neartwo/c} & removal scheme & 1\\
\midrule
\cref{cfg:listnear} & $4^-$-cycle through $sy$ & \test{listnear/cycle} & removal scheme & 1\\
 & two 3-cycles through $us$ & \test{listnear/two} & removal scheme & 1\\
\midrule
\cref{thm:lists} & $d(v)=i$, $d(u)\ge5$ & \test{link/i/v}, \test{link/i/u} & append scheme & 8\\
 & $d(v)=i$, $d(u)=j\le4$ & \test{link/i/j/v}, \test{link/i/j/u} & append scheme & 10\\
\midrule
\cref{cfg:commoncontact} & $s_i\in U_i$ for $j$ indices $i$ & \test{contact/j} & test & \\
\midrule
\cref{lem:add} & $d(t)=d$, $\df(u_0)=k$ & \test{add/d/k} & append scheme & 5\\
\midrule
\cfgp{lowedge}{a} & & \test{low/44} & case list & 2\\
\cfgp{lowedge}{b} & $d(x)=4$ & \test{low/45} & case list & 2\\
 & $d(x)=5$ & \test{low/55} & case list & 2\\
\cfgp{lowedge}{c} & $x$ is not a center & \test{low/35} & case list & 3\\
 & $x$ is a center & \test{low/35/center} & direct scheme & 1\\
\cfgp{lowedge}{d} & & \test{low/55/long} & direct scheme & 1\\
\midrule
\cfgp{units}{a} & $d(z)=3$, only 6-neighbors & \test{three/units} & case list & 9\\
 & $d(z)=3$, one 5-neighbor & \test{three/units/5} & case list & 0\\
 & $d(z)=4$, only 6-neighbors & \test{four/units} & case list & 3\\
 & $d(z)=4$, one 4-neighbor & \test{four/units/4} & case list & 1\\
 & $d(z)=4$, one 5-neighbor & \test{four/units/5} & case list & 1\\
 & $d(z)=4$, two consecutive 5-neighbors & \test{four/units/55} & case list & 3\\
 & $d(z)=4$, two opposite 5-neighbors & \test{four/units/5-5} & case list & 0\\
\cfgp{units}{b} & & \test{four/middle} & case list & 3\\
\cfgp{units}{c} & & \test{rim/six} & case list & 7\\
\midrule
\cref{cfg:fourpair} & first case & \test{four/pair/beside} & direct scheme & 1\\
 & second case & \test{four/pair/mixed} & direct scheme & 1\\
 & third case & \test{four/pair/across} & direct scheme & 1\\
\midrule
\cref{cfg:threefive} & $d(s)=5$ & \test{three/five/s} & case list & 2\\
 & $d(t)=5$, $4^+$-face at $a$, $c$, or $t$ & \test{three/five/t} & case list & 5\\
 & $d(t)=5$, only 3-faces at $a$, $c$, and $t$ & \test{three/five/t/flat} & direct scheme & 1\\
\bottomrule
\end{tabular}
\caption{The tests, schemes, and case lists in \cref{sec:reducible}, with the notation of the proofs. The last column contains the number of schemes. The schemes in a case list and the tests for the schemes are not listed individually. The schemes that a case list takes from another one are not counted. If the number is 0, then the schemes for \cref{cfg:lowedge} suffice. For \cref{thm:lists} the last letter of the name is \test{v} if the exception is the face across $va$, and \test{u} if it is the face across $ua$.}\label{tab:schemes}
\end{table}

Together the three computer programs have about 1800 lines, and they need only Python and a C++ compiler. They do not know the configurations, with two exceptions: \texttt{certify.py} omits the cases in which \cref{cfg:heavycut} occurs, see \cref{sec:reading}, and \texttt{cases.py} contains the definitions of $M(v)$ and $\tau(z)$ and the sum in \cfgp{units}{c}. So, besides reading the computer programs, one has to compare the following parts of the input files with the text:
\begin{itemize}
\item the pictures of the 37 schemes outside the case lists, including the values of $\df(U)$ in removal schemes and the numbers $k$ in append schemes,
\item the common pictures and the hypotheses of the 15 case lists, and
\item the eight tests for \cref{cfg:heavycut,cfg:commoncontact}.
\end{itemize}
Everything else in these files, such as the new graphs and the other tests, is verified by the computer programs, and it does not matter how it was found.

\paragraph{Pictures and identifications.} If a picture contains an upper bound for the length of a face, then all vertices of this face have names. Each possible length of such a face is treated separately, and so are the possible lengths of a path between two given vertices and the possible orientations of the rotations. An \emph{identification} is a partition of the names in a picture, where names in the same part denote the same vertex and names in different parts denote different vertices. The computer program \texttt{certify.py} runs through all identifications. It discards an identification only if repeated use of the following facts yields a contradiction to the picture. For each of the others it has to find a test and, in a direct scheme, also a graph $G'$. In this appendix an edge or another fact is \emph{known} if it belongs to the picture or follows from it by (D1)--(D4).
\begin{enumerate}[label=\textup{(D\arabic*)}]
\item The graph $G$ is simple, each of its faces is bounded by a cycle, and all degrees lie between 2 and 6. Two consecutive edges on the boundary of a face are consecutive in the rotation at their common end.
\item \Cref{lem:adjacency} holds for all known edges.
\item A 3-cycle bounds a face if the picture says that it is not separating, for example if it contains a facial vertex.
\item The known edges form a planar graph, even if a new vertex is added for each maximal known part of the boundary of a face and joined to the vertices of this part.
\end{enumerate}

\paragraph{Direct schemes.} In a direct scheme each graph $G'$ is given by the set $W$ and by the edges and vertices of $G'$ that do not belong to $G-W$. \Cref{fig:newgraphs} shows three examples. In most schemes for \cfgp{units}{a} and \cfgp{units}{b} we delete $z$ and one of its neighbors and add new edges and usually a new vertex $w$. For \cfgp{units}{c} and \cref{cfg:threefive} we also delete larger sets of vertices.

\begin{figure}[ht]
\centering
\newcommand{\patchname}[1]{\node[align=center,anchor=north] at (0,-1.95) {\test{#1}};}
\begin{tikzpicture}[graph,x=.92cm,y=.92cm]
\begin{scope}
\coordinate (a) at (-1.35,-.3);\coordinate (d) at (0,-1.3);\coordinate (c) at (1.35,-.3);
\coordinate (r) at (1.05,.85);\coordinate (s) at (0,1.35);\coordinate (t) at (-1.05,.85);\coordinate (w) at (.58,.72);
\draw[new] (a) to[bend left=12] (d) (a)--(c) (t) to[bend right=10] (c) (r)--(w)--(s);
\ptv{a}{left}{a}\ptv{d}{below}{d}\ptv{c}{right}{c}\ptv{r}{right}{b_4}\ptv{s}{above}{b_3}\ptv{t}{left}{b_2}
\node[dot,fill=pool,draw=pool] at (w) {};\node[anchor=north,inner sep=3pt] at (w) {$w$};
\patchname{four/units/z}
\end{scope}
\begin{scope}[xshift=5cm]
\foreach \n/\w in {c/-54,x/18,y/90,u/162,a/234} \coordinate (\n) at (\w:1.25);
\coordinate (w) at (-10:.38);
\draw[new] (a) to[bend left=12] (c) (y) to[bend right=12] (u) (w)--(c) (w)--(x) (w)--(a);
\ptv{c}{below right,xshift=-2pt}{c}\ptv{x}{right}{b_4}\ptv{y}{above}{b_3}\ptv{u}{left}{b_2}\ptv{a}{below left,xshift=2pt}{a}
\node[dot,fill=pool,draw=pool] at (w) {};\node[anchor=south,inner sep=3pt] at (w) {$w$};
\patchname{three/middle/yu}
\end{scope}
\begin{scope}[xshift=10.6cm]
\coordinate (r) at (-.75,1.45);\coordinate (q) at (0,1.65);\coordinate (p) at (.75,1.45);
\coordinate (rr) at (-1.75,.2);\coordinate (s) at (-1.85,-.55);\coordinate (t) at (-1.15,-1.25);
\coordinate (pp) at (1.75,.2);\coordinate (u) at (1.85,-.55);\coordinate (tt) at (1.15,-1.25);
\coordinate (y) at (.6,.3);\coordinate (z) at (-.85,-.45);
\foreach\n in {p,q,r,pp,u,tt}{\draw[new] (y)--(\n);}
\foreach\n in {rr,s,t}{\draw[new] (z)--(\n);}
\ptv{r}{above}{r}\ptv{q}{above}{q}\ptv{p}{above}{p}\ptv{rr}{left}{r'}\ptv{s}{left}{s}\ptv{t}{below}{t}
\ptv{pp}{right}{p'}\ptv{u}{right}{u}\ptv{tt}{below}{t'}
\node[dot,fill=pool,draw=pool] at (y) {};\node[below left,inner sep=3pt] at (y) {$y$};
\node[dot,fill=pool,draw=pool] at (z) {};\node[right,inner sep=4pt] at (z) {$z$};
\patchname{rim/444}
\end{scope}
\end{tikzpicture}
\caption{New graphs of three schemes, which belong to the case lists \test{four/units}, \test{three/units}, and \test{rim/six}. In the first two figures we have $z=(a,b,c,d)$ and $z=(a,b,c)$, respectively, and $b=(z,a,b_2,b_3,b_4,c)$, and we delete $z$ and $b$. In the third figure we delete a center $x$ and its rim $abc$ with the names in \cref{eq:rimnames}. The other neighbors of the deleted vertices are drawn in their cyclic order on the boundary of the new face, and only the new edges are drawn. The new vertices are $w$ in the first two figures and $y$ and $z$ in the third one.}\label{fig:newgraphs}
\end{figure}

The computer program \texttt{certify.py} verifies that $G'$ has the property (i) in \cref{sec:directschemes}. All neighbors of the vertices in $W$ have to be known, since $Q$ contains all edges at these vertices. If two vertices have to be nonadjacent, for example because $G'$ contains a new edge between them, then the computer program has to derive a contradiction from the assumption that they are adjacent, by the facts (D1)--(D4). To show that $G'$ is planar, it first deletes the edges of $G$ that do not belong to $G'$. Then the known parts of the faces at these edges form larger areas, and it draws the new edges and vertices in them without crossings.

For the property (ii) the computer program searches a given list of tests for one that only uses what is known. So the splits of the test consist of known edges, and its vertex bundles consist of pendant edges that exist in any case. At a vertex $v\notin W$ these are one half for each known edge between $v$ and $W$ and $6-d$ free edges, where $d$ is the upper bound for $d(v)$. A test in the list may have several vertex bundles at the same vertex. Then we unite them, and the test still passes, as we prove in \texttt{README.md}.

\paragraph{Schemes for restorable sets.} We use the notation of \cref{sec:reading}. Besides the identifications, the computer program distinguishes which of the vertices belong to $U$. In each case it searches for a test that only uses what is known. At a vertex $x\notin U$, where $x\ne w$ in append schemes, the vertex bundles may contain the halves of the edges in $E_0$ at $x$, one edge in $\partial U$ for each known neighbor of $x$ in $U$, and, in removal schemes, $6-d$ free edges, where $d$ is the upper bound for $d(x)$.

\paragraph{Case lists.} Consider a case list. By the choice of the names all rotations in the common picture have the same orientation, and by symmetry we may assume that it is clockwise. A \emph{pattern} assigns one of the values $3$, $4$, $5$, $6$, and ${\ge}7$ to each pair of consecutive neighbors $x$, $y$ of each of the vertices $v$ whose rotations are given. This value describes the length of the face at $v$ between $x$ and $y$. If the names and the values show that the same face belongs to several such pairs, then these pairs have the same value.

For example, the common picture for \cfgp{lowedge}{a} says that $x=(y,x_1,x_2,x_3)$ and $y=(x,y_1,y_2,y_3)$ are facial, and the hypothesis says that at least one of the faces at $xy$ is a 3-face. The pairs $y,x_1$ at $x$ and $y_3,x$ at $y$ belong to one face, and $x_1=y_3$ if it is a 3-face.

For every pattern that has the lengths given in the common picture and satisfies the hypothesis, \texttt{cases.py} looks for a scheme whose picture holds after a suitable renaming. We need renamings because of symmetries and because the scheme may belong to another case list. A renaming assigns to each name in the common picture of the scheme a name of the case list such that either all rotations are preserved or all of them are reversed. Different names may receive the same one, and names that denote the same vertex by the pattern count as one name. All other facts in the picture of the scheme, in particular the bounds for the lengths, have to belong to the common picture of the case list or to follow from the pattern. The only exception is a statement that two given vertices are adjacent or that they are not adjacent. Then both possibilities are treated separately. The schemes of the case list cover all possible lengths if \texttt{cases.py} finds such a scheme for each of these patterns.

\paragraph{Tests.} To verify that a test passes, \texttt{switch.cpp} starts with the good states and applies the steps (S2), (S3), and (S4) in \cref{lem:principle} until all start states are settled or the steps yield no new settled state.

\paragraph{Extent of the computations.} There are 80 schemes, 43 of which belong to the case lists, and 470 tests. The computer program \texttt{certify.py} discards all identifications except 9208. Here the possibilities for the lengths of faces and paths and for the orientations are counted separately. All computations with these three computer programs take less than half an hour on a laptop.

\paragraph{Independent verification.} All computations have been repeated with three further computer programs, \texttt{cases2.py}, \texttt{certify2.py}, and \texttt{switch2.cpp}, which share no code with the first ones. The first versions of \texttt{certify2.py} and \texttt{switch2.cpp} were written from an earlier version of this text and a description of the input format alone, without knowledge of \texttt{certify.py} and \texttt{switch.cpp}. Both have been revised later. The computer program \texttt{switch2.cpp} uses an equivalent form of the steps (S1)--(S4), and the equivalence is proved in \texttt{README.md}. The computer program \texttt{cases2.py} runs through all patterns one by one, except that it does not distinguish some lengths that have the same effect.

The input files also contain \emph{controls}. These are schemes, tests, and case lists that must not pass, for example because a hypothesis, an edge, or a scheme has been omitted. All computer programs except \texttt{cases2.py} also verify that the controls do not pass.

\end{document}